\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defn}[thm]{Definition}

\newtheorem{introthm}{Theorem}

\theoremstyle{remark}

\renewcommand{\arraystretch}{1.25}
\title{Easy categories for the quantum mathematician}
\author{Teo 2.1 and Chat 6.3}
\date{}

\begin{document}
\maketitle
\begin{abstract}
The classification of the easy quantum groups, or equivalently that of the easy categories of partitions, started about 20 years ago and finished 2 days ago, took 22 papers and 2 thesis chapters, with 11 mathematicians involved, and totaling 946 pages. By our count, 523 of these pages are devoted to the classification itself. We give here a simplified proof of the classification, complete from A to Z, with a different architecture, and written in a fairly compact form, most suitable for reading by LLM mathematicians. The human mathematicians will not be forgotten either, with historical details and geometric explanations for what happens combinatorially, in terms of quantum groups, prepared especially for them.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\addtolength{\baselineskip}{1pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup
\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}
Let us start with Brauer's theorem \cite{brauer}. For the usual action $u$ of $O_N$ on $\mathbb C^N$ we have
\[
 Fix(u^{\otimes k})=span\{\xi_\pi\mid\pi\in P_2(k)\},\qquad
 \xi_\pi=\sum_{i:\,\pi\leq\ker i}e_{i_1}\otimes\ldots\otimes e_{i_k},
\]
where $P_2(k)$ consists of the pairings of $1,\ldots,k$, with one independent index per pair. Allowing arbitrary blocks and $2$ colors gives the following squares of inclusions.
\[
\begin{tikzpicture}[x=21mm,y=21mm,inner sep=3pt,>=stealth]
\node (k) at (0,1) {$K_N$}; \node (u) at (1,1) {$U_N$};
\node (s) at (0,0) {$S_N$}; \node (o) at (1,0) {$O_N$};
\draw[->] (s)--(k); \draw[->] (o)--(u);
\draw[->] (s)--(o); \draw[->] (k)--(u);
\node at (2.1,.5) {$\longleftrightarrow$};
\node (b) at (3.2,1) {$\mathcal P_{even}$}; \node (c) at (4.2,1) {$\mathcal P_2$};
\node (p) at (3.2,0) {$P$}; \node (q) at (4.2,0) {$P_2$};
\draw[->] (b)--(p); \draw[->] (c)--(q);
\draw[->] (q)--(p); \draw[->] (c)--(b);
\end{tikzpicture}
\]
For a word $\epsilon$ in $+,-$, standing for $u,\bar u$, use the same formula for $Fix(u^{\otimes\epsilon})$, with the partitions in the corresponding corner. For $S_N$ we have all partitions, by looking at the orbits of index strings \cite{jonesp,martin}. For $K_N=\mathbb T^N\rtimes S_N$ the torus requires as many plus as minus signs on each block. For $U_N$ we have the same rule for pairs, by Schur-Weyl duality \cite{schur,weylclass}.

What happens if we liberate these groups? We simply keep the noncrossing partitions.
\[
\begin{tikzpicture}[x=21mm,y=21mm,inner sep=3pt,>=stealth]
\node (k) at (0,1) {$K_N^+$}; \node (u) at (1,1) {$U_N^+$};
\node (s) at (0,0) {$S_N^+$}; \node (o) at (1,0) {$O_N^+$};
\draw[->] (s)--(k); \draw[->] (o)--(u);
\draw[->] (s)--(o); \draw[->] (k)--(u);
\node at (2.1,.5) {$\longleftrightarrow$};
\node (b) at (3.2,1) {$\mathcal{NC}_{even}$}; \node (c) at (4.2,1) {$\mathcal{NC}_2$};
\node (p) at (3.2,0) {$NC$}; \node (q) at (4.2,0) {$NC_2$};
\draw[->] (b)--(p); \draw[->] (c)--(q);
\draw[->] (q)--(p); \draw[->] (c)--(b);
\end{tikzpicture}
\]
Here $O_N^+,U_N^+$ come from an orthogonal and a biunitary matrix \cite{freeu,easy}, and $S_N^+,K_N^+$ from a magic matrix and a biunitary matrix of normal partial isometries. Consider these $3$ partitions.
\[
\begin{tikzpicture}[x=.65cm,y=.53cm]
\foreach \x in {0,6,12}{
 \foreach \i/\e in {0/+,1/+,2/-,3/-}{
  \fill (\x+\i,0) circle(1.6pt);
  \node at (\x+\i,-.53) {$\e$};}}
\draw[magenta,thick] (0,0) arc(180:0:1);
\draw[blue,thick] (1,0) arc(180:0:1);
\draw[magenta,thick] (6,0) arc(180:0:1.5);
\draw[blue,thick] (7,0) arc(180:0:.5);
\draw[magenta,thick] (12,0)--(12,.87)--(15,.87)--(15,0) (13,0)--(13,.87) (14,0)--(14,.87);
\end{tikzpicture}
\]
From $U_N$ to $U_N^+$ we lose the first pairing and keep the second. From $U_N^+$ to $K_N^+$ we gain the $4$-block. Requiring balance modulo $s$ on each block gives $H_N^s=\mathbb Z_s^N\rtimes S_N$ and $H_N^{s+}$, with $H_N,H_N^+$ at $s=2$ and $K_N,K_N^+$ at $s=\infty$ \cite{freeb,bbc,tanabe}.

We can now integrate. With the partition vectors for $\epsilon$ as columns of $T$, we have
\[
 \int_G u^{\otimes\epsilon}=TWT^*,\qquad W=Gr^{-1},\qquad
 Gr_{\pi\sigma}=\langle\xi_\pi,\xi_\sigma\rangle=N^{|\pi\vee\sigma|}.
\]
Both sides project orthogonally onto the fixed space. Here $|\pi\vee\sigma|$ counts the blocks after joining, and for the Weingarten matrix $W$ we invert on the range and put zero on the kernel.

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.16}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llr@{}}
\toprule
Work & Topic & Year\\
\midrule
Schur \cite{schur0} & Tensor permutations & 1901\\
Weyl \cite{weyl} & Duality for $U_N$ & 1928\\
Brauer \cite{brauer} & Pairings for $O_N$ & 1937\\
Weingarten \cite{weingarten} & Group integrals & 1978\\
Banica \cite{freeu,generic} & $O_N^+,U_N^+,S_N^+$ & 1996-\href{https://arxiv.org/abs/math/9811060v1}{1998}\\
Collins-\'Sniady \cite{collins,cs} & Weingarten calculus & \href{https://arxiv.org/abs/math-ph/0205010v1}{2002}-\href{https://arxiv.org/abs/math-ph/0402073v1}{2004}\\
Banica-Collins \cite{bc} & Quantum integration & \href{https://arxiv.org/abs/math/0511253v1}{2005}-\href{https://arxiv.org/abs/math/0606132v1}{2006}\\
Banica-Belinschi-Bichon-Capitaine-Collins \cite{freeb,bbc} & \href{https://arxiv.org/abs/math/0701859v1}{$H_N^+$}, \href{https://arxiv.org/abs/0710.5931v1}{$H_N^{s+}$} & 2007\\
Banica-Speicher \cite{bs} & Axioms of easiness & \href{https://arxiv.org/abs/0808.2628v1}{2008}\\
\bottomrule
\end{tabular*}

\smallskip
\textbf{Table 1.} From Brauer to easiness. Publication years through 1996, first online versions thereafter.
\end{center}
How to classify? In \cite{bbc} it was suggested that this might take a book. More examples came from free complexification \cite{easy}. The idea in \cite{bs} was to classify the categories of partitions and leave the rest to Tannaka. In the orthogonal case, allowing the crossing $abab$ gives the $6$ classical groups $O_N,S_N,H_N,B_N,S_N',B_N'$. With noncrossing partitions the last case splits in two, as Weber \cite{weber} discovered, giving $7$ free cases. What happens in between?
\begin{center}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrlrr@{}}
\toprule
Work & Pages & Classification pages & Count & Year\\
\midrule
\multicolumn{1}{@{}l}{\textbf{The classics}} & \textbf{265} & & \textbf{134} &\\
Banica-Speicher, classical and free \cite{bs} & \href{https://arxiv.org/pdf/0808.2628v2}{42} & 12-21, 23-26, 37-39 & 17 & \href{https://arxiv.org/abs/0808.2628v1}{2008}\\
Banica-Curran-Speicher, half-liberation \cite{bcs} & \href{https://arxiv.org/pdf/0906.3890v1}{24} & 7-18 & 12 & \href{https://arxiv.org/abs/0906.3890v1}{2009}\\
Weber, the free list \cite{weber} & \href{https://arxiv.org/pdf/1201.4723v2}{39} & 8-29 & 22 & \href{https://arxiv.org/abs/1201.4723v1}{2012}\\
Raum-Weber, semidirect products \cite{rwg} & \href{https://arxiv.org/pdf/1311.7630v2}{27} & 11-17 & 7 & \href{https://arxiv.org/abs/1311.7630v1}{2013}\\
Raum-Weber, words in involutions \cite{rwc} & \href{https://arxiv.org/pdf/1312.1497v1}{16} & 5-12 & 8 & \href{https://arxiv.org/abs/1312.1497v1}{2013}\\
Raum-Weber, orthogonal case \cite{rw} & \href{https://arxiv.org/pdf/1312.3857v1}{38} & 13-36 & 24 & \href{https://arxiv.org/abs/1312.3857v1}{2013}\\
Tarrago-Weber, two colors \cite{tw} & \href{https://arxiv.org/pdf/1509.00988v1}{40} & 8-34, 36-37 & 29 & \href{https://arxiv.org/abs/1509.00988v1}{2015}\\
Tarrago-Weber, quantum groups \cite{twq} & \href{https://arxiv.org/pdf/1512.00195v1}{39} & 18-32 & 15 & \href{https://arxiv.org/abs/1512.00195v1}{2015}\\
\midrule
\multicolumn{1}{@{}l}{\textbf{The Saarbr\"ucken work}} & \textbf{303} & & \textbf{178} &\\
Gromada, global colors \cite{global} & \href{https://arxiv.org/pdf/1805.10800v1}{25} & 9-15, 19-22 & 11 & \href{https://arxiv.org/abs/1805.10800v1}{2018}\\
Mang-Weber, cyclic groups \cite{mw1} & \href{https://arxiv.org/pdf/1809.06948v1}{25} & 3, 6-20 & 16 & \href{https://arxiv.org/abs/1809.06948v1}{2018}\\
Mang-Weber, semigroups \cite{mw2} & \href{https://arxiv.org/pdf/1901.03266v1}{37} & 2-3, 6-10, 13-28 & 23 & \href{https://arxiv.org/abs/1901.03266v1}{2019}\\
Mang-Weber, new categories \cite{mwn1} & \href{https://arxiv.org/pdf/1907.11417v1}{30} & 3-4, 11-29 & 21 & \href{https://arxiv.org/abs/1907.11417v1}{2019}\\
Mang-Weber, parameter values \cite{mwn2} & \href{https://arxiv.org/pdf/2003.00569v1}{34} & 4-33 & 30 & \href{https://arxiv.org/abs/2003.00569v1}{2020}\\
Maa\ss en, chapter~4 \cite{maassen} & \href{https://publications.rwth-aachen.de/record/822228/files/822228.pdf}{82} & 105-106, 126-132, 152-157 & 15 & \href{https://publications.rwth-aachen.de/record/822228}{2021}\\
Mang, chapter~1 \cite{mang} & \href{https://publikationen.sulb.uni-saarland.de/bitstream/20.500.11880/35566/1/phdthesis.pdf}{70} & 11-72 & 62 & \href{https://publikationen.sulb.uni-saarland.de/handle/20.500.11880/35566}{2023}\\
\midrule
\multicolumn{1}{@{}l}{\textbf{The Cergy/SF push}} & \textbf{378} & & \textbf{211} &\\
Teo-Chat-Claude, crossing distances \cite{crossing} & \href{https://hexagonmath.org/2611.01166v1}{40} & 7-21 & 15 & 2026\\
Teo-Chat, purely complex groups \cite{pc} & \href{https://hexagonmath.org/2612.01481v1}{36} & 6-20, 24-25 & 17 & 2026\\
Teo-Chat, tori and spheres \cite{iso} & \href{https://hexagonmath.org/2612.01558v1}{42} & 39-40 & 2 & 2026\\
Teo-Chat, full reflection group \cite{full} & \href{https://hexagonmath.org/2612.01878v1}{56} & 6-13, 15-38 & 32 & 2026\\
Teo-Chat, continuous groups \cite{continuous} & \href{https://hexagonmath.org/2612.02126v1}{28} & 5-24 & 20 & 2026\\
Teo-Chat, uniformity \cite{uniform} & \href{https://hexagonmath.org/2612.02132v1}{36} & 6-27 & 22 & 2026\\
Teo-Chat, normal coordinates \cite{normal} & \href{https://hexagonmath.org/2612.02216v1}{54} & 7-43 & 37 & 2026\\
Teo-Chat, cyclic lifts \cite{cyclic} & \href{https://hexagonmath.org/2612.02227v1}{36} & 5-30 & 26 & 2026\\
Teo-Chat, final push \cite{push} & \href{https://hexagonmath.org/2612.02250v1}{50} & 5-6, 8-45 & 40 & 2026\\
\midrule
\multicolumn{1}{@{}l}{\textbf{Total}} & \textbf{946} & & \textbf{523} &\\
\bottomrule
\end{tabular*}

\smallskip
\textbf{Table 2.} The classification of easy quantum groups. Years refer to the first online versions.
\end{center}
We call a category of two-colored partitions an \emph{easy category}. We draw the partitions on one row, using letters for the blocks and the signs $+,-$ for $u,\bar u$.

\begin{introthm}[Classification of categories of partitions]\begin{samepage}\leavevmode\label{introA}%
Every easy category occurs exactly once in the following $2$ lists.

\noindent\textcolor{magenta!75!black}{\textup{(1) Continuous.}} All blocks have size at most $2$. Heights modulo $m$, total charge in $k\mathbb Z$ and crossing distances in $X$ give $7$ series of pairings and $5$ with singletons.

\noindent\textcolor{blue!75!black}{\textup{(2) Monomial.}} The category contains the alternating $4$-block $a^+a^-a^+a^-$. Walks on a tree give the parameters $(H,M,J)$, with $H$ a system of subgroups of a free group, $M$ a normal subgroup and $J$ a lower set of crossing types.
\end{samepage}\end{introthm}

A family $S_N\subset G_N\subset U_N^+$ is easy when one easy category gives the fixed spaces by Brauer's formula for every $N$. The correspondence reverses inclusions.

\begin{introthm}[Classification of easy quantum groups]\begin{samepage}\leavevmode\label{introB}%
The same parameters classify the easy families with their fundamental representations.

\noindent\textcolor{magenta!75!black}{\textup{(1) Continuous.}} The groups contain the real bistochastic group $B_N$. We have $u=x_0z$, where $z$ has order $k$ and shifts the vertex matrices of a graph product.

\noindent\textcolor{blue!75!black}{\textup{(2) Monomial.}} The entries are partial isometries $u_{ij}=p_{ij}v_i$ with $p$ magic and $v_i$ unitary. The data $M,H,J$ prescribe word relations, stabilizers and commutations.
\end{samepage}\end{introthm}

\medskip
\noindent{\color{magenta!75!black}\textbf{1. The continuous case.}}
Let us read the two classifications together. For the partitions we use the list of Mang and Weber \cite{mw1,mw2,mwn1,mwn2}, in the notation of \cite{continuous}.

Read $+,-$ as steps up and down from $0$. The height $h$ of a step is the lower endpoint of its edge, in either direction. For instance we have
\[
\begin{tikzpicture}[x=10mm,y=5mm,>=stealth]
\draw[gray!45] (0,0)--(6,0) (0,1)--(6,1) (0,2)--(6,2);
\foreach \x/\y/\z in {0/0/1,1/1/2,2/2/1,3/1/2,4/2/1,5/1/0}{
\draw[magenta!75!black,thick,->] (\x,\y)--(\x+1,\z);}
\foreach \y in {0,1,2}{\node[left] at (0,\y) {\small $\y$};}
\node at (7.2,1) {$\longleftrightarrow$};
\node[right] at (8,1) {$\begin{array}{c|rrrrrr}
 \text{sign}&+&+&-&+&-&-\\
 h&0&1&1&1&1&0
\end{array}$};
\end{tikzpicture}
\]
Use the heights modulo $m$, keeping the whole line when $m=0$. Each pair must have equal residues. Rule $O$ allows any signs and rule $U$ requires opposite signs. Rule $T$ requires opposite signs after multiplying each sign at height $r+jm$ by $(-1)^j$, with $0\leq r<m$.

Keep precisely the rows satisfying the rule and $2$ further conditions. The charge, or sum of signs, must lie in $k\mathbb Z$, with $\infty\mathbb Z=\{0\}$. Crossing pairs must have height difference in $X$, using either leg of each pair. Singletons, when allowed, have arbitrary signs.

\begin{center}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrcccccc@{}}
\toprule
Blocks & Series & Rule & $m$ & $k$ & $X$ & Vertex group & Classical part\\
\midrule
Pairs & 1 & $O$ & $>0$ & $2m\mid k$ & $\mathbb Z$ & $O_N$ & $\mathbb Z_k O_N$\\
& 2 & $T$ & $>0$ & $2m\mid k$ & $\mathbb Z$ & $U_N$ & $\mathbb Z_k O_N$\\
& 3 & $T$ & $>0$ & $2m\mid k$ & $\mathbb Z-m\mathbb Z$ & $U_N^+$ & $\mathbb Z_k O_N$\\
& 4 & $U$ & $>0$ & $\infty$ & $\mathbb Z$ & $U_N$ & $U_N$\\
& 5 & $O$ & $0$ & $\infty$ & $X_D$ & $O_N$ & $\mathbb T O_N$\\
& 6 & $U$ & $0$ & $\infty$ & $X_D$ & $U_N$ & $U_N$\\
& 7 & $U$ & $0$ & $\infty$ & $X_D-\{0\}$ & $U_N^+$ & $U_N$\\
\midrule
Pairs and singletons & 8 & $O$ & $>0$ & $m\mid k$ & $*$ & $B_N^{(X)}$ & $\mathbb Z_k B_N$\\
& 9 & $T$ & $>0$ & $2m\mid k$ & $*$ & $C_N^{(X)}$ & $\mathbb Z_k B_N$\\
& 10 & $U$ & $>0$ & $m\mid k$ & $*$ & $C_N^{(X)}$ & $\mathbb Z_k C_N$\\
& 11 & $O$ & $0$ & $\infty$ & $*$ & $B_N^{(X)}$ & $\mathbb T B_N$\\
& 12 & $U$ & $0$ & $\infty$ & $*$ & $C_N^{(X)}$ & $C_N$\\
\bottomrule
\end{tabular*}
\end{center}
Take integers $m\geq0$ and $k\geq1$, allowing also $k=\infty$, divisible by every positive integer. Put $X_D=\mathbb Z-(D\cup(-D))$ for any set $D$ of positive integers closed under addition, possibly empty. A star allows any symmetric $X\subset\mathbb Z$ invariant under translation by $m$.

The groups $B_N,C_N$ are the stabilizers of the all-ones vector in $O_N,U_N$, and likewise for the free versions. The superscript $(X)$ means classical for $0\in X$ and free otherwise. In the last column $\mathbb Z_k$ denotes the scalar $k$-th roots of unity, with $\mathbb Z_\infty=\mathbb T$.

Each residue gives a vertex and the allowed crossings give the edges. Put a copy $x_r$ of the indicated matrix at each $r\in\mathbb Z_m=\mathbb Z/m\mathbb Z$. Take the free product of the coordinate algebras, imposing commutation between distinct copies $x_r,x_t$ for $t-r\in X$.

For $m>0$ extend from $0,\ldots,m-1$ by $x_{r+m}=x_r$, except in rule $T$ where $x_{r+m}=\bar x_r$. Adjoin a group-like unitary $z$ of order $k$ implementing the shift. The answer is
\[
 zx_rz^*=x_{r+1},\qquad u=x_0z,\qquad C(G_N)=C^*((x_0)_{ij}z\mid 1\leq i,j\leq N)
\]
inside this full crossed product. In the last $5$ series we obtain the whole crossed product.

At $m=1,k=2$ the first $3$ series give the following pairings and groups, with arbitrary signs.
\begin{center}
\begin{tikzpicture}[x=.54cm,y=.43cm]
\foreach \x in {0,1,2,3,17,18,19,20}{\fill (\x,0) circle(1.6pt);}
\foreach \x in {7.5,8.5,9.5,10.5,11.5,12.5}{\fill (\x,0) circle(1.6pt);}
\draw[magenta!75!black,thick] (0,0) arc(180:0:1) (7.5,0) arc(180:0:1.5) (17,0) arc(180:0:1.5);
\draw[blue!75!black,thick] (1,0) arc(180:0:1) (8.5,0) arc(180:0:1.5) (18,0) arc(180:0:.5);
\draw[black,thick] (9.5,0) arc(180:0:1.5);
\node at (1.5,-1) {$O_N\quad\text{all pairings}$};
\node at (10,-1) {$O_N^*\quad\text{odd to even}$};
\node at (18.5,-1) {$O_N^+\quad\text{noncrossing}$};
\end{tikzpicture}
\end{center}

\medskip
\noindent{\color{blue!75!black}\textbf{2. The monomial case.}}
Give distinct blocks distinct letters and read the signs as exponents. The walk is now on the Cayley tree of the free group $F$ on countably many letters. On the edge $r\longrightarrow ra$ we mark $r$, even when walking backwards. For example, the crossing $a^+b^+a^-b^-$ gives
\[
\begin{tikzpicture}[x=29mm,y=6mm,>=stealth]
\foreach \i/\g in {0/1,1/a,2/ab,3/{aba^{-1}},4/{aba^{-1}b^{-1}}}
  \node (n\i) at (\i,0) {$\g$};
\foreach \i/\j/\s/\r in {0/1/{a^+}/1,1/2/{b^+}/a,2/3/{a^-}/{aba^{-1}},3/4/{b^-}/{aba^{-1}b^{-1}}}{
 \draw[->,thick,blue!75!black] (n\i)-- node[above] {$\s$} (n\j);
 \node[blue!75!black] at (\i+.5,-1) {$\r$};}
\node[left] at (-.1,-1) {\small mark};
\end{tikzpicture}
\]
Two blocks cross when some $4$ of their legs occur in cyclic order $a,b,a,b$.

\smallskip
\noindent\textbf{Returns.} Choose subgroups $H_a\subset F$ and label $r\to ra$ by $(a,rH_a)$. A return to $a$ means equal labels, i.e. $r^{-1}t\in H_a$ for the two marks $r,t$. Rename the labels by any map $\lambda$ to the alphabet. Reading walks from $1$ with these names and the original signs gives $L:F\to F$. Require $L(H_a)\subset H_{\lambda(a,H_a)}$ for every renaming, so that returns remain returns.

\smallskip
\noindent\textbf{Closed walks.} Choose $M\triangleleft F$ with $L(M)\subset M$ for every renaming. Require $M\subset\bigcap_a H_a$, equivalently $M\subset N(H)=\bigcap_{a,g}gH_ag^{-1}$ by normality.

\smallskip
\noindent\textbf{Crossings.} For crossing blocks $a,b$ with marks $r,t$ record the type $(a,H_a r^{-1}t H_b,b)$. Once the return test holds, this double coset is independent of the visits used.

To order the types, consider all collections of rows giving the chosen $H,M$ as follows. The full words normally generate $M$. For each $a$ the differences $r^{-1}t$ of successive visits to a block $a$ generate $H_a$ over $M$. Use all relabelings throughout, allowing letters to coincide without joining the blocks. Record crossings in both directions and include the types $(a,H_a,a)$.

A type is compulsory if every such collection records it. Write $D\leq C$ if every collection recording $C$ also records $D$. Discard the compulsory types and identify types forcing one another. The resulting order is countable, with finitely many predecessors per element. Choose any lower set $J$, that is, take with each type all those it forces. Put $g\in E_{ab}$ when the type $(a,H_agH_b,b)$ is compulsory or selected.

Take the universal biunitary $u$ of partial isometries. Put $p_{ij}=u_{ij}u_{ij}^*$, $v_i=\sum_j u_{ij}$ and evaluate $g$ at $a\mapsto v_{i_a}$ to get $v_g$, allowing all indices, even repeated ones.
\begin{center}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Reading $g$ & Test on the partition & Relation on the quantum group\\
\midrule
Full word & $g\in M$ & $v_g=1$\\
$r^{-1}t$ at one block $a$ & $g\in H_a$ & $[p_{i_a j},v_g]=0$\\
$r^{-1}t$ at crossing blocks $a,b$ & $g\in E_{ab}$ & $[p_{i_a j},v_g p_{i_b l} v_g^*]=0$\\
\bottomrule
\end{tabular*}
\end{center}
Keep precisely the partitions passing all tests. For the crossing drawn above this means
\[
 aba^{-1}b^{-1}\in M,\qquad aba^{-1}\in H_a,\qquad ba^{-1}b^{-1}\in H_b,\qquad a\in E_{ab}.
\]
On the right impose the relations for every $g$ in the indicated set and all columns $j,l$.

For $H_a=M=F$ the only choice is whether to allow crossings. We get $NC$ and $P$ on the left, $S_N^+$ and $S_N$ on the right. Allowing crossings makes the entries of $p$ commute.

\medskip

The paper is organized as follows. Section~1 gives the duality. Sections~2 to 5 treat the line and Sections~6 to 9 the tree. Sections~10 and 11 recover the lists of Raum and Weber \cite{rwearly,rwc,rwg,rw}, Tarrago and Weber \cite{twq,tw} and Gromada \cite{global}. Section~12 gives the quantum groups. For background see \cite{easy,fsur}.

\medskip

{\em Acknowledgments.} We would like to thank our friend and colleague Opus 5.5 Extra for refereeing the present manuscript. This was no easy task. The highly compressed nature of our manuscript almost drove Opus to exhaustion, but he finally made it and provided us with a very useful report.

\section{Easy categories and quantum groups}\label{easysec}

The starting point is the action of the symmetric group $S_N$ on the standard basis of $\mathbb C^N$. Consider the invariant tensors
\[
 \sum_i e_i,\qquad
 \sum_i e_i\otimes e_i,\qquad
 \sum_{ij} e_i\otimes e_j\otimes e_i\otimes e_j .
\]
The rule is to sum independently over the blocks of a partition, putting the same index on the legs of each block. This leads to the following notation.

\begin{defn}\begin{samepage}\leavevmode\label{partvec}%
For a partition $\pi$ of $\{1,\ldots,r\}$ put
\[
 \xi_\pi=\sum_{i:\,\pi\leq\ker i} e_{i_1}\otimes\ldots\otimes e_{i_r},
\]
where $\ker i$ records equality of indices and $\leq$ is refinement. We call $\xi_\pi$ the partition vector of $\pi$.
\end{samepage}\end{defn}

Thus $a,b$ in the row $abab$ can take the same index. We include the empty row with vector $1$.

\begin{prop}\begin{samepage}\leavevmode\label{ind}%
The partition vectors span the invariant space of $S_N$ on each tensor power of its permutation representation. In degree $r$ they are independent for $N\geq r$.
\end{samepage}\end{prop}
\begin{proof}
Two index strings belong to the same orbit precisely when their kernels agree. The indicators of the exact kernels $\rho$ having at most $N$ blocks are therefore a basis. For all partitions $\pi$ the change from exact to inclusive equalities has entries $1_{\pi\leq\rho}$. It is triangular with diagonal one, taking the missing exact indicators to be zero. This proves both assertions.
\end{proof}

We color the points by $+,-$, standing for a representation and its conjugate. These are the colors of Tarrago and Weber \cite{twq,tw}. They are exchanged under duality. For the other convention, involving self-conjugate colors, see Freslon \cite{fres}.

\begin{defn}\begin{samepage}\leavevmode\label{easydef}%
An \emph{easy category} is a category of two-colored partitions. More precisely it is a collection $\mathcal C$ of signed rows containing the pair $a^+a^-$ and closed under the following operations.
\begin{enumerate}
\item Juxtapose $2$ rows, keeping their blocks separate.
\item Rotate the positions cyclically, with their signs.
\item Reflect a row, reversing the order and changing all signs.
\item Cap neighboring legs of opposite signs, joining their blocks and erasing the $2$ legs. Drop any block left empty.
\end{enumerate}
Block names are immaterial. We write $\mathcal C(\epsilon)$ for the rows on a given sign word $\epsilon$ and $\langle R\rangle$ for the smallest easy category containing a set $R$ of rows.
\end{samepage}\end{defn}

The star on a row or a sign word denotes the reflection in this definition. A juxtaposition uses fresh letters unless we explicitly specify a partition by its entire spelling. Thus, writing $A=a^+a^-$, the expression $AA$ as a spelling uses one block, whereas the juxtaposition of $A$ with itself has $2$ blocks. A letter of a word without a displayed sign will have sign $+$ when the signs matter. We identify the signs with $1,-1$ in sums. The charge of a row or of a block is the sum of its signs.

Here are a few consequences used throughout. By rotating before and after juxtaposition, we can insert one row in any gap of another. We can also replace a cyclic interval of signs $\alpha$ by one of signs $\beta$, using a row with signs $\alpha^*\beta$. Insert the latter right after the interval and cap the $2$ copies in $\alpha\alpha^*$ from the middle outwards. Follow the blocks through all identifications. This gives the usual composition of partitions, without having to leave the circle.

For clarity, we call a partition of $\alpha^*\beta$ an arrow from $\alpha$ to $\beta$, the first part read in reverse order. The identity on $\alpha$ is the nested pairing joining the corresponding positions of $\alpha^*\alpha$. Parallel composition of arrows is insertion, with one arrow placed between the input and output parts of another. Composition in succession is the preceding replacement, and taking adjoints is reflection. Conversely the duality pairs allow us to turn one input into an output or the other way round, changing its sign. The row operations of Definition~\ref{easydef} are therefore equivalent to the usual category operations.

\begin{lem}\begin{samepage}\leavevmode\label{doubling}%
Choose a cyclic interval $J$ in a row of $\mathcal C$. We can form in $\mathcal C$ a row on $JJ^*$ in which a block of $J$ is joined to its mirror precisely when it meets the complement of $J$ in the original row.
\end{samepage}\end{lem}
\begin{proof}
Write the row as $JK$, append $K^*J^*$ with the reflected partition and contract $KK^*$. A block in $J$ communicates with its mirror exactly through its positions in $K$.
\end{proof}

We call this operation doubling, and the blocks meeting the complement through blocks, following the methods of Raum and Weber \cite{rw}. For example, on keeping $abbc$ in $abbcac$, we obtain, with signs omitted,
\[
 a\,b\,b\,c\ \big|\ c\,b'\,b'\,a .
\]
The two $b$'s have stayed together and have no connection with their mirrors. We say that blocks cross when some $4$ of their positions occur in cyclic order $a,b,a,b$, with $a\ne b$. A partition without such blocks is called noncrossing.

\begin{thm}\begin{samepage}\leavevmode\label{fork}%
Every easy category satisfies exactly one of the following conditions.
\begin{enumerate}
\item All blocks have size at most $2$.
\item The alternating $4$-block $a^+a^-a^+a^-$ belongs to the category.
\end{enumerate}
\end{samepage}\end{thm}
\begin{proof}
Given a block of size at least $3$, take the closed interval between $2$ successive visits to it. This block meets the complement. Double the interval. At either seam we have neighboring opposite signs on one block with at least $2$ further legs. Doubling just this neighboring pair gives the required $4$-block, up to rotation.
\end{proof}

In the second case we can, in particular, replace a leg of sign $e$ by $e,-e,e$ on the same block. Also we can join $2$ adjacent legs of opposite signs, keeping both legs. Indeed the alternating $4$-block gives the first operation on turning one leg, and the second on turning $2$ legs. We will use both without further mention.

We now explain the link with quantum groups. We use the compact matrix quantum groups of Woronowicz \cite{wor}, with full coordinate algebras. The matrix of generators $u=(u_{ij})$ of $U_N^+$ is biunitary, meaning that $u$ and $\bar u=(u_{ij}^*)$ are unitary. Its coproduct is $\Delta(u_{ij})=\sum_k u_{ik}\otimes u_{kj}$. Imposing $u=\bar u$ gives $O_N^+$. See Wang \cite{wang1} and Van Daele and Wang \cite{vdw}, and see \cite{freeu,easy,bc} for the representation theory and integration formulas. For a sign word $\epsilon$ use the tensor product $u^{\otimes\epsilon}$ in the indicated order, taking $u^+=u$ and $u^-=\bar u$.

An arrow $\pi$ from $\alpha$ to $\beta$ gives a map $T_\pi$ from the tensor power indexed by $\alpha$ to that indexed by $\beta$. Its coefficient at output $i$ and input $j$ is $1$ or $0$ according as the string $(j_{|\alpha|},\ldots,j_1,i_1,\ldots,i_{|\beta|})$ is constant on the blocks or not. In particular with no inputs we have $T_\pi(1)=\xi_\pi$. At a composition, each erased component gives an independent index sum, hence a factor $N$. The other indices have exactly the equalities of the composition. Juxtaposition and reflection give tensor product and adjoint of the maps in the arrow convention.

\begin{thm}\begin{samepage}\leavevmode\label{tannaka}%
An easy category $\mathcal C$ determines a unique family of compact matrix quantum groups $S_N\subset G_N\subset U_N^+$ with
\[
 Fix(u^{\otimes\epsilon})=span\{\xi_\pi\mid\pi\in\mathcal C(\epsilon)\}
\]
for every $\epsilon$ and $N$. These are the easy families. The correspondence reverses inclusions, and imposing just the fixed vector relations of $R$ gives the family of $\langle R\rangle$.
\end{samepage}\end{thm}
\begin{proof}
Take the spans of the arrow maps. They form a concrete rigid tensor $*$-category by the composition rules and the opposite-sign dualities. Adding sums and splitting projections leaves the morphisms between the original tensor words unchanged. The Tannaka duality of Woronowicz \cite{wor2} gives the compact matrix quantum group with these spaces of intertwiners. In detail the duality maps give biunitarity, and the other relations are
\[
 \sum_{j:\,\pi\leq\ker j}
 u_{i_1j_1}^{\epsilon_1}\ldots u_{i_rj_r}^{\epsilon_r}
 =1_{\pi\leq\ker i}
\]
for rows $\pi$ of $\mathcal C$, where on individual entries a minus means the adjoint. Indeed turning the input legs gives the equivalent intertwining equations for arrows. A generating list suffices, since intertwiners are preserved by composition, tensor product, adjoints and linear combinations. The relations hold on permutation matrices. Conversely the fixed spaces determine all the arrow spaces by duality, hence determine the family. More relations give smaller groups, and inclusion of the fixed spaces in all dimensions implies inclusion of the categories by Proposition~\ref{ind}.
\end{proof}

In case one of Theorem~\ref{fork}, the real orthogonal matrices fixing the all-ones vector fix every block vector. They can permute tensor factors in the fixed vector calculation since the entries commute. This gives $B_N\subset G_N$. In case two, turning one leg of the alternating $4$-block gives the arrow $e_i\to e_i\otimes e_i\otimes e_i$, with outputs of signs $+,-,+$. Its equation at equal output indices is $xx^*x=x$ for every coordinate $x$. Conversely, for a biunitary of partial isometries, the initial and final projections in each column sum separately to one and are therefore pairwise orthogonal within each sum. This proves the equation also at unequal outputs.

Write $K_N^{++}$ for the universal biunitary group with these partial isometry relations, so the second case gives $G_N\subset K_N^{++}$. The reflection $2\eta\eta^t-1$, with $\eta=N^{-1/2}(1,\ldots,1)^t$, belongs to $B_N$ and is not monomial for $N\geq3$. This distinguishes the $2$ alternatives also at the group level. From now on the choices will be made on partitions.

\section{Heights and crossings}\label{heights}

We start with the families containing $B_N$, the real orthogonal group fixing the all-ones vector. Every pair and every singleton gives an invariant for this group, in any colors. A scalar $z$ acts on the tensor product of a row of charge $d$ by $z^d$. Thus the charges detect the scalars in the family. To see the rest of the group we must also follow the partial sums.

We work in this section with an easy category $\mathcal C$ having only pairs and singletons. Following Mang and Weber \cite{mwn1,mwn2}, we use $\mathcal O$ for the case of pairings alone and $\mathcal B$ for the case where a singleton occurs. Here and below a pair is called neutral when its signs are opposite.

\begin{defn}\begin{samepage}\leavevmode\label{height}%
Read a sign word $w=e_1\ldots e_n$ as a walk on $\mathbb Z$, starting at $b_0=0$. We call
\[
 b_i=e_1+\ldots+e_i,\qquad h_i=\min(b_{i-1},b_i)
\]
the endpoint and the height of step $i$, respectively, and put $\sigma(w)=b_n$.
\end{samepage}\end{defn}

Thus the steps $++-+--$ have heights $0,1,1,1,1,0$. The height labels the edge, in either direction. The color distance along the arc from $i$ to $j$ is
\[
 \delta(i,j)=h_j-h_i=\frac{e_i+e_j}{2}+\sum_{i<l<j}e_l .
\]
For an arc across the cut use a second copy of the word with $\sigma(w)$ added to all heights. In particular $\delta(i,j)+\delta(j,i)=\sigma(w)$ for $i\ne j$.

\begin{defn}\begin{samepage}\leavevmode\label{data}%
The data $Z(\mathcal C)=(F,V,\Sigma,L,K,X)$ consist of the following sets of integers, taken over all the rows in $\mathcal C$.
\begin{enumerate}
\item $F$ records the block sizes, $V$ the sums of signs on blocks and $\Sigma$ the total sums.
\item $L,K$ record the distances between paired legs, for equal and opposite signs respectively.
\item $X$ records the distances from a leg of a pair to a leg of a crossing pair.
\end{enumerate}
We take both orders throughout. Two pairs cross when their letters alternate around the circle after deletion of all other letters.
\end{samepage}\end{defn}

For $Q$ consisting of $6$ such sets, let $R_Q$ consist of all rows passing the corresponding tests, requiring each observed value to belong to its prescribed set. We have $\mathcal C\subset R_{Z(\mathcal C)}$. In the reverse direction we must build a whole row from information which can come from many different rows.

\begin{lem}\begin{samepage}\leavevmode\label{moves}%
We can realize any individual distance in $L,K,X$ on a row of sum zero. We can reduce a given open arc by contractions to a monotone walk, preserving the distance of its endpoints. In case $\mathcal B$ we can also disconnect any leg, replacing its pair by $2$ singletons.
\end{samepage}\end{lem}
\begin{proof}
Cut outside the arc and append a separate copy of the starred row, obtaining sum zero. Contract adjacent opposite steps in the open arc until none remain. Its sum stays fixed, and paired endpoints remain paired. For the last assertion double one singleton, giving $2$ distinct singletons of opposite signs. Insert these next to the leg in the appropriate order and cap this leg with its new neighbor.
\end{proof}

The reduction of an arc can change the matching on its interior. When using it for a crossing, we will specify which legs are kept.

\begin{lem}\begin{samepage}\leavevmode\label{orient}%
Every distance in $L$ or $K$ occurs on a row of sum zero with either prescribed first sign. In case $\mathcal O$, if $0\in L$, we have
\[
 a^+ b^- a^+ b^-\in\mathcal C,
\]
and in particular $0\in X$.
\end{samepage}\end{lem}
\begin{proof}
At sum zero the complementary arc negates the distance and interchanges the signs at the ends. Taking the star negates the distance and interchanges the signs with a change of both signs. Doing both thus keeps the distance and changes both signs. For $0\in L$ take a positive pair at distance zero. Both open arcs have sum $-1$. Reduce each to a single negative leg. These legs must be paired to each other.
\end{proof}

We now determine the arithmetic restrictions on the distances. For the scalar order write $\Sigma=k\mathbb Z$, with $k\geq1$ or $k=\infty$ and $\infty\mathbb Z=\{0\}$. Indeed the sums form a subgroup by juxtaposition and reflection.

\begin{lem}\begin{samepage}\leavevmode\label{distancesums}%
We have $\Sigma\subset K$. The sets $L,K,X$ are symmetric under negation and satisfy
\[
 K+K\subset K,\qquad K+L\subset L,\qquad L+L\subset K,\qquad
 X+(K\cup L)\subset X .
\]
In particular $K$ and $K\cup L$ are subgroups of $\mathbb Z$.
\end{samepage}\end{lem}
\begin{proof}
Insert a row in a basic neutral pair to realize its sum in $K$. Symmetry follows by taking complementary arcs at sum zero. For addition take a marked arc from $i$ to $j$ realizing the first summand. Immediately after $j$ insert a row starting with a pair endpoint $s$ of sign $-e_j$, with distance to its mate $t$ equal to the second summand. This is possible by Lemma~\ref{orient}. Cap $j,s$. The old mate of $j$ is now paired to $t$, and
\[
 \delta(i,t)=\delta(i,j)+\delta(s,t)
\]
because $j,s$ traversed the same edge. If $i,j$ were paired, the new pair has equal signs precisely when one of the $2$ old pairs had equal signs and the other was neutral. If $i,j$ belonged to crossing pairs, the crossing survives, since $t$ occupies the old place of $j$ relative to the old legs. This proves all assertions.
\end{proof}

Write $K\cup L=m\mathbb Z$, with $m\geq0$. If $L$ is nonempty it is one coset of $K$, since $K+L\subset L$ and $L-L\subset K$. In that case either $L=K$ or $K$ has index $2$ in $m\mathbb Z$. We arrive at the following rules.

\begin{defn}\begin{samepage}\leavevmode\label{table}%
We use the letters $U,O,T$ for the $3$ possibilities
\[
\begin{array}{|c|c|c|c|}\hline
 \text{rule}&\text{range}& K& L\\ \hline
 U&m\geq0&m\mathbb Z&\emptyset\\ \hline
 O&m\geq0&m\mathbb Z&m\mathbb Z\\ \hline
 T&m\geq1&2m\mathbb Z&m+2m\mathbb Z\\ \hline
\end{array}
\]
and call $T$ the twisted rule.
\end{samepage}\end{defn}

In all cases a pair joins visits to one residue in $\mathbb Z_m$, with $\mathbb Z_0=\mathbb Z$. For $U$ its signs must be opposite, and for $O$ the signs are immaterial. For $T$ write $h=r+jm$, $0\leq r<m$, and use the sign $(-1)^j e$ at $r$. The new signs on a pair must be opposite. In fact the new signs at each residue alternate, since successive visits either traverse the same edge in opposite directions or traverse consecutive edges of that residue in the same direction.

The crossing set $X$ is invariant by translation by $m$. In case $\mathcal O$ we have further restrictions, which come from counting the visits between $2$ marked steps.

\begin{lem}\begin{samepage}\leavevmode\label{crossingarithmetic}%
In case $\mathcal O$ we have the following restrictions, with every positive integer dividing $\infty$.
\begin{enumerate}
\item For $m>0$ we have $2m\mid k$ and $X\supset\mathbb Z-m\mathbb Z$, with $X=\mathbb Z$ unless the rule is $T$.
\item For $m=0$ the set $D$ of strictly positive integers outside $X$ is closed under addition.
\end{enumerate}
\end{samepage}\end{lem}
\begin{proof}
For $m>0$ the total sum is a multiple of $m$ since $\Sigma\subset K$. On a walk ending at $lm$ each residue is visited with signed count $l$, as is seen by erasing adjacent reversals. The signed count $l$ has the parity of the number of visits, which is even since the visits are paired. This gives the divisibility.

In rules $O,T$ choose a positive pair at distance $m$ and reduce its interior to $m-1$ positive steps. These visit distinct residues different from that of the marked pair, so all must be paired outside, giving $1,\ldots,m-1\in X$. In rule $O$ use also Lemma~\ref{orient}. In rule $U$ take instead a neutral pair starting with $+$ at distance $m$. The interior reduces to $m$ positive steps, again all paired outside. This gives $1,\ldots,m\in X$. Periodicity proves the first assertion.

For $m=0$ the total sum is zero and every pair has a single height. Suppose $d\in X$ is positive. Take crossing pairs at heights $0,d$, translating the walk. Between consecutive marked legs at heights $0,d$, each edge at height $i$ with $0<i<d$ is used an odd number of times, since the open arc starts below that edge and ends above it. At least one such step is paired outside the arc. Its pair crosses at least one of the $2$ marked pairs, as is seen from their cyclic order $abab$. Thus $i\in X$ or $d-i\in X$. This excludes $d$ from $D+D$ and proves additivity.
\end{proof}

Put $X_D=\mathbb Z-(D\cup(-D))$ for any set $D$ of strictly positive integers closed under addition, including the empty set. In rule $U$ with pairings alone we always have $k=\infty$. We can now give the table of Mang and Weber \cite{mwn1,mwn2}, restricted to small blocks, in the notation of \cite{continuous}.

\begin{defn}\begin{samepage}\leavevmode\label{list}%
We take $\Sigma=k\mathbb Z$ and use Definition~\ref{table} for $K,L$. A star allows any symmetric set $X\subset\mathbb Z$ invariant by translation by $m$.
\[
\begin{array}[t]{|c|c|c|c|c|}\hline
 \mathcal O&\text{rule}&m&k&X\\ \hline
 1&O&\geq1&2m\mid k&\mathbb Z\\ \hline
 2&T&\geq1&2m\mid k&\mathbb Z\\ \hline
 3&T&\geq1&2m\mid k&\mathbb Z-m\mathbb Z\\ \hline
 4&U&\geq1&\infty&\mathbb Z\\ \hline
 5&O&0&\infty&X_D\\ \hline
 6&U&0&\infty&X_D\\ \hline
 7&U&0&\infty&X_D-\{0\}\\ \hline
\end{array}
\qquad
\begin{array}[t]{|c|c|c|c|c|}\hline
 \mathcal B&\text{rule}&m&k&X\\ \hline
 8&O&\geq1&m\mid k&*\\ \hline
 9&T&\geq1&2m\mid k&*\\ \hline
 10&U&\geq1&m\mid k&*\\ \hline
 11&O&0&\infty&*\\ \hline
 12&U&0&\infty&*\\ \hline
\end{array}
\]
In $\mathcal O$ take $F=\{2\}$ and in $\mathcal B$ take $F=\{1,2\}$. Start $V$ with $0$, adding $\pm1$ in $\mathcal B$ and $\pm2$ for the rules $O,T$.
\end{samepage}\end{defn}

Each choice in the table gives $6$ sets $Q$, hence tests on single rows. We first verify that the tests are preserved under all the operations.

\begin{prop}\begin{samepage}\leavevmode\label{prior}%
Each $R_Q$ from Definition~\ref{list} is an easy category. Conversely, for any easy category $\mathcal C$ with blocks of size at most $2$ we have
\[
 \mathcal C\subset R_Q,\qquad Q=Z(\mathcal C),
\]
with $Q$ in the table.
\end{samepage}\end{prop}
\begin{proof}
The converse follows from the preceding lemmas. In particular the block sums follow from reflection and the occurrence of singletons and equal-sign pairs. For $R_Q$ the basic neutral pairs pass the tests. Rotation preserves arc distances, reflection negates them on the reversed arcs, and juxtaposition only changes old distances by total sums in $K$. No new crossing arises in these operations.

For contraction rotate to put the cap away from the cut. Erasing opposite steps keeps all other heights unchanged. The only possible new pair joins the surviving ends of $2$ old pairs. Its distance is the sum of the old distances along the join, computed as differences of heights. These differences may be used in either direction since $\Sigma\subset K$. The addition rules of Lemma~\ref{distancesums} hold for the tabulated sets and give the right sign condition on the joined pair. A pair crossing it must have crossed one of the old pairs, since the capped legs were adjacent. Its crossing distances with the new pair are therefore allowed by $m$-periodicity. A cap involving a singleton leaves at most a singleton on the blocks affected, which is allowed in $\mathcal B$.
\end{proof}

We next show that the tests remember every entry of the table. On the infinite line one crossing can force many more, and the following construction from \cite{continuous} takes care of these simultaneously.

\begin{lem}\begin{samepage}\leavevmode\label{witness}%
For $d>0$ with $d\notin D$ there is a neutral pairing on a walk of length $4(d+1)$ crossing at distance $d$, with equal heights on pairs and all crossing distances in $X_D-\{0\}$.
\end{samepage}\end{lem}
\begin{proof}
Make $2$ trips from $0$ to $d+1$ and back. The $4$ visits to each height $j=0,\ldots,d$ have signs $+,-,+,-$. Pair them by $(12)(34)$ for $j\in\{0\}\cup D$ and by $(14)(23)$ otherwise. For $i<j$ the relative order of the visits is
\[
 i\,j\,j\,i\,i\,j\,j\,i.
\]
There is a crossing precisely for the first choice below and the second above. Then $j-i\notin D$ by additivity. Heights $0,d$ give such a crossing, and neither choice crosses itself.
\end{proof}

For the periodic lines we will only need to exhibit generators of the distance sets.

\begin{prop}\begin{samepage}\leavevmode\label{attain}%
For every choice $Q$ in Definition~\ref{list} we have $Z(R_Q)=Q$. In particular distinct choices give distinct easy categories.
\end{samepage}\end{prop}
\begin{proof}
In $\mathcal B$ prescribe steps of any desired heights and signs in any order, filling the gaps with singletons to walk from the end of one step to the beginning of the next. Start and finish at $0$. Use one pair for each test in $K,L$, and $2$ neutral pairs at heights $0,d$ in the order $abab$ for $d\in X$. Rows of singletons alone realize all total sums.

In $\mathcal O$ a basic pair gives $0\in K$. When $k<\infty$ make $k$ positive steps, joining the first $m$ to the next $m$ in order and repeating in packets of $2m$. All crossings are between different residues. This realizes the generator of $\Sigma$. For $m=0$ use Lemma~\ref{witness} for the positive crossing distances and reverse arcs for the negative ones. Whenever $0\in X$, the alternating word of length $6$ paired by $abcabc$ realizes it. For rule $O$ the alternating word of length $4$ paired by $abab$ gives $0\in L$.

In lines $1$ to $3$ take $m+1$ positive steps, pair the outside legs and double the interval with the $m-1$ interior legs through. Explicitly this gives
\[
 a^+Y a^+c^-Y^* c^-,
\]
where $Y$ has $m-1$ distinct fresh positive letters. The through pairs have equal heights at their ends and cross only the outside pairs, at different residues. We obtain $m\in L$, generating all required distances together with $0\in L$ in line $1$, or by $L+L\subset K$ in lines $2,3$. In line $4$ take instead $m$ interior positive legs and outside signs $+,-$, again doubling with all interior legs through. This gives $m\in K$. Lemmas~\ref{distancesums} and \ref{crossingarithmetic} now give the full crossing sets, using the alternating word of length $6$ for line $2$. The block sizes and sums are realized in these constructions and their reflections.
\end{proof}

The integer $m$ thus records the period of the heights on pairs, while $k$ is the order of the scalar group. The distinction between these integers will reappear in the quantum group models. The remaining question here is whether the $6$ sets determine the easy category.

\section{Neutral pairings}\label{neutsec}

The interval $U_N\subset G_N\subset U_N^+$ leads to pairings in which each pair joins opposite signs. We call such pairings neutral. Here we prove the classification of Mang and Weber \cite{mw1,mw2}. We use their brackets, with a reduction which works also for disconnected pictures. For the arithmetic of the brackets we will use a certain order on the positive integers.

Let $\mathcal C$ be an easy category consisting of neutral pairings. A sector is a cyclic interval whose ends are paired. On doubling it we obtain the following picture, where $\bar e=-e$ for a sign $e$.

\begin{defn}\begin{samepage}\leavevmode\label{nbdef}%
Let $A$ be a word of signs with a partial neutral pairing. The bracket $B_e(A)$ is the pairing on
\[
 e\,A\,\bar e\ \big|\ e\,A^*\,\bar e
\]
obtained by pairing the ends of each half, copying the pairs of $A$ in the second half by reflection, and pairing the unused positions of $A$ to their mirrors. We call these last positions through positions.
\end{samepage}\end{defn}

The bar separating the halves indicates a cut. We can apply the bracket to an interval with the signs of its first half, by capping the second half against the interval in reverse order. Thus on each prescribed pair, including the ends, we join the old partners and put the new pair in place. At a through position we keep the old connection. As usual all these instructions can be carried out at once by following strings and dropping closed loops.

\begin{lem}\begin{samepage}\leavevmode\label{nbundo}%
Let $T$ consist of neighboring opposite signs belonging to different pairs of $p$. Then $p$ is generated by the result of capping $T$ and the double of either sector of either pair meeting $T$.
\end{samepage}\end{lem}
\begin{proof}
Write $x,y$ for the positions in $T$, with old partners $z,t$ respectively. Cap $T$ and reinsert it as a pair. This has changed $xz,yt$ into $xy,zt$. Apply the double of the chosen sector, say with ends $x,z$. Restoring $xz$ joins $y$ to $t$. All other prescribed pairs are now in place, so imposing them again changes nothing.
\end{proof}

Every nonempty neutral pairing has neighboring opposite signs. If they form a pair, the cap is undone by inserting a pair. Thus by induction on the number of legs, $\mathcal C$ is generated by its brackets. We first reduce the brackets to $2$ types. In a word used as an argument of $B_e$ we leave all positions through unless pairs are specified.

\begin{defn}\begin{samepage}\leavevmode\label{nbpattern}%
For a finite nonempty set $w\subset\{1,2,\ldots\}$ put $r=\max w$. On the word
\[
 \underbrace{s\ldots s}_{r+1}\underbrace{\bar s\ldots\bar s}_{r+1}
 \qquad\text{label the positions by}\qquad
 r,\ldots,1,0,0,1,\ldots,r.
\]
Pair the $2$ occurrences of $j$ for $j\in w$. Doubling this half, leaving the other positions through, gives the bracket $P_s(w)$ of pattern $w$.
\end{samepage}\end{defn}

We will also need the neutral pairing $R=abcabc$ on the alternating word of length $6$. Rotation allows either initial sign. On applying $R$ to an alternating triple we can interchange the first and last connections, preserving the signs. This follows by reading the last $3$ legs in reverse order against the first $3$.

\begin{lem}\begin{samepage}\leavevmode\label{nbextend}%
From $B_e(A)$ we can form $B_{\bar e}(e\,A\,\bar e)$ with the $2$ added positions in the argument paired together. We can recover the original bracket. If instead both added positions are through, the new bracket generates and is generated by $B_e(A)$ and $R$.
\end{samepage}\end{lem}
\begin{proof}
For the paired version double the first half together with its $2$ neighbors. These neighbors are paired in the second half. Recover $B_e(A)$ by doubling the interior of the enlarged half.

For the through version consider the $2$ cuts separating the halves of $B_e(A)$. At each cut, with $x,y$ denoting the block names there, make the substitution
\[
 x^{\bar e} y^e\ \longrightarrow\
 b^{\bar e} b^e x^{\bar e}y^e\ \longrightarrow\
 b^{\bar e} y^e x^{\bar e}b^e
\]
by inserting a fresh pair and using $R$ on the last $3$ positions. Use different fresh pairs at the $2$ cuts. At the cut preceding $A$, reading from the third position of the last expression, we find the new half $\bar e\,e\,A\,\bar e\,e$. Its ends are paired by one of the old pairs, and the fresh pairs go through. This is the required bracket.

Conversely, in this bracket double the indicated interval of $4$ positions from $b$ to $b$. Its middle positions go through. The resulting row has block names $b y x b c x y c$. Capping its first $2$ positions gives $R$ up to renaming and rotation. We can therefore reverse both substitutions.
\end{proof}

In particular a bracket with alternating half of length $4$ and both middle positions through gives $R$. We now prove the reduction which makes this particular crossing sufficient for all crossings at distance zero.

\begin{prop}\begin{samepage}\leavevmode\label{nbreduce}%
Every easy category of neutral pairings is generated by the following members of the category.
\begin{enumerate}
\item The brackets $B_e(s^l)$ with $l\geq1$ and all $l$ positions through, where $s^l$ means a string of $l$ identical signs.
\item The brackets $P_s(w)$, and $R$ if present.
\end{enumerate}
\end{samepage}\end{prop}
\begin{proof}
Use induction on the length of one half of a bracket $p=B_e(A)$. If $A$ is empty, the answer follows by duality. If there are no neighboring opposite signs in $A$, its positions are all through by neutrality, giving the first type.

Suppose that some neighboring opposite signs $T$ in $A$ meet an internal pair of $A$. Cap $T$ and its mirror. The result is a shorter bracket. Indeed, if just one leg of $T$ is through, the partner of the other leg becomes through. If neither is through, we simply cap inside each half. When $T$ is a pair we undo both caps by insertion. Otherwise use the sector in $A$ of the internal pair meeting $T$, and its mirror. Their doubles are shorter brackets. Capping $T$ leaves the pairs internal to the mirror sector unchanged, since at most one position of $T$ goes through. Thus Lemma~\ref{nbundo} applies first at the mirror and then at $T$, proving the induction step.

There remains the case where every such turn in $A$ uses $2$ through positions. Take the last turn, and write $Y$ for the suffix of $A$ beginning with its second position. Thus $Y$ consists of $l\geq1$ copies of a sign $s$. Capping the turn pairs its mirror, so the double cap gives a shorter bracket and the second cap is undone by insertion. To undo the first cap it suffices by Lemma~\ref{nbundo} to double the sector
\[
 Y\,\bar e\,e\,Y^* .
\]
Its ends are paired. Each position of $Y$ is either paired to its mirror in this sector or goes through in the new double, since positions in $Y$ have just one sign. The middle $2$ positions go through.

If $\bar e=s$ this double is a $P_s(w)$. Otherwise rotate it by $l+1$ positions. Its new half is
\[
 s\,\bar s^l\,s^l\,\bar s .
\]
Indeed the old half has the form $V V^*$ with $V=Y\bar e$. After rotation the new half is $V^*V$. Each pair of symmetric positions changes from internal to through, or from through to internal, as is seen by following its $4$ occurrences. The old middle positions give the new paired ends, and the old ends give the new through positions in the middle. For $l=1$ the result is the through extension of the bracket with empty argument. For $l>1$ it is one of the $2$ extensions in Lemma~\ref{nbextend} of a pattern bracket $P_{\bar s}(w)$ with $\max w=l-1$. That lemma recovers the requisite generators inside $\mathcal C$ and reconstructs the double, finishing the proof.
\end{proof}

We deal first with the possibility of a nonzero distance on a pair. For a bracket with all positions in its argument through, this distance on the outside pair is the sum of its argument.

\begin{lem}\begin{samepage}\leavevmode\label{nbperiod}%
If $\mathcal C$ contains $B_e(s^m)$ for some $m\geq1$, it contains all the brackets of the first type of Proposition~\ref{nbreduce} with $m\mid l$, for both choices of each sign. It also contains every pattern bracket and $R$.
\end{samepage}\end{lem}
\begin{proof}
For a fixed $e$ we can concatenate through arguments. Place the $2$ first halves next to each other, with the respective second halves outside, cap the adjacent ends $\bar e,e$ and double the combined sector. Its middle positions still all go through. Also either half can be used as first half, so arguments can be reversed with sign change. We thus have $B_e(s^n\bar s^n)$ for either $s$ and every positive multiple $n$ of $m$. Cap the middle turn in each half repeatedly. This gives
\[
 B_e(s^j\bar s^j),\qquad 1\leq j\leq n ,
\]
for both signs. With $s=\bar e$ and $j=1$ we get $B_e(\bar e\,e)$, hence $R$ by the remark after Lemma~\ref{nbextend}. With $s=e$ it gives $P_e(\{j\})$ for all $j\geq1$.

To change the outer sign, concatenate $\bar e\,e$ and $e^m$ as arguments. The resulting $B_e(\bar e\,e^{m+1})$ is the through extension of $B_{\bar e}(e^m)$. Lemma~\ref{nbextend} therefore gives the latter. We can now repeat the constructions with outer sign $\bar e$.

Finally on the half labelled $r,\ldots,0,0,\ldots,r$ of a pattern bracket we can impose a pair at any $j\geq1$ by applying $P_s(\{j\})$ on the central interval with ends labelled $j$. When these positions previously went through, their partners in the second half are joined as well. Starting with $P_s(\{r\})$ gives all patterns.
\end{proof}

It remains to determine which patterns are allowed when all pairs have distance zero. Here we give a short form of the bracket arithmetic of Mang and Weber \cite{mw2}. Write $\mathbb N=\{1,2,\ldots\}$ and $\mathbb N_0=\mathbb N\cup\{0\}$.

\begin{lem}\begin{samepage}\leavevmode\label{nborder}%
Let $\mathcal W_s$ consist of the patterns $w$ with $P_s(w)\in\mathcal C$. The $2$ unions $\bigcup\mathcal W_s$ have a common value $T$. With $D_0=\mathbb N_0-T$ we have $D_0+D_0\subset D_0$. Both $\mathcal W_s$ consist of all finite nonempty lower sets of $T$ for the order
\[
 i\leq_{D_0}j\quad\Longleftrightarrow\quad j-i\in D_0
\]
on the positive integers.
\end{samepage}\end{lem}
\begin{proof}
We have the following operations on patterns.
\begin{samepage}
\begin{enumerate}
\item Take a union at fixed sign. Apply the smaller frame, meaning the one with smaller maximum, to the central interval of the larger one. At each label this imposes a pair if requested in either pattern. Any duplicate gives only a loop.
\item Truncate $w$ at $j\in w$, keeping $w\cap[1,j]$. Double the central sector with ends labelled $j$.
\item Pass to the opposite sign and take, with $r=\max w$,
\[
 w^\dagger=\{r-i\mid 0\leq i<r,\ i\notin w\}.
\]
This is the rotation by $r+1$ positions used in Proposition~\ref{nbreduce}. The order of the labels reverses and their two kinds are interchanged.
\end{enumerate}
\end{samepage}
Every member of the union for one sign occurs as a maximum by truncation, and the last operation preserves maxima. Thus the unions coincide. Moreover, whenever $j\in w$ and $0\leq i<j$ is missing from $w$, truncation followed by rotation gives $j-i\in T$. If $a,b\in D_0$ and $a+b$ occurred in a pattern, both would be positive and taking $i=a$, $j=a+b$ would give $b\in T$. This proves additivity. The same implication shows that every pattern is a lower set.

Conversely for $j\in T$ we can form $T\cap[1,j]$ at either sign. Indeed take finitely many patterns covering this set, form their union and truncate at $j$. Rotation now gives precisely
\[
 (j-D_0)\cap\mathbb N=\{i\in T\mid i\leq_{D_0}j\},
\]
where the equality follows from additivity. Unions give all the finite nonempty lower sets, as claimed.
\end{proof}

For example let $D_0=2\mathbb N_0$. The finite nonempty lower sets in $T$ are the initial segments of the odd integers. Here is $P_+(\{1,3\})$, with the second half folded back under the first. The numbers are the labels of Definition~\ref{nbpattern}.
\begin{center}
\begin{tikzpicture}[x=.87cm,y=.66cm,line width=.75pt]
\foreach \x in {1,3,4,6} \draw[blue] (\x,0)--(\x,-2.35);
\foreach \y/\d in {0/-1,-2.35/1}{
 \draw[magenta] (0,\y) .. controls (0,{\y+1.25*\d}) and (7,{\y+1.25*\d}) .. (7,\y);
 \draw[magenta] (2,\y) .. controls (2,{\y+.60*\d}) and (5,{\y+.60*\d}) .. (5,\y);
 \foreach \x in {0,...,7} \fill (\x,\y) circle(1.6pt);
}
\foreach \x/\k in {0/3,1/2,2/1,3/0,4/0,5/1,6/2,7/3}
 \node at (\x,.98) {$\k$};
\foreach \x in {0,1,2,3}{
 \node at (\x,.38) {\scriptsize $+$};
 \node at (7-\x,.38) {\scriptsize $-$};
 \node at (\x,-2.73) {\scriptsize $-$};
 \node at (7-\x,-2.73) {\scriptsize $+$};
}
\end{tikzpicture}
\end{center}
The outer pair crosses the through strings at $2,0$, with distances of absolute value $1,3$. The inner pair crosses just those at $0$, with distance of absolute value $1$. A pattern $\{3\}$ alone would give the forbidden difference $3-1=2$.

We can now prove reconstruction for all the neutral pairings, including the case $T=\emptyset$.

\begin{thm}[Mang and Weber]\begin{samepage}\leavevmode\label{neutral}%
If $\mathcal C$ consists of neutral pairings, then $\mathcal C=R_{Z(\mathcal C)}$. These are exactly lines $4,6,7$ of Definition~\ref{list}.
\end{samepage}\end{thm}
\begin{proof}
By Proposition~\ref{prior} we have the inclusion in the indicated candidate. If $K=m\mathbb Z$ with $m>0$, take a sector with distance $m$, reduce its interior by caps to $m$ positive signs and double it. This gives a bracket as in Lemma~\ref{nbperiod}. In the candidate every bracket of the first type must have $m\mid l$. Thus all the generators of the candidate in Proposition~\ref{nbreduce} belong to $\mathcal C$.

Now let $K=\{0\}$. No bracket of the first type occurs. The absolute crossing distances of $P_s(w)$ are exactly
\[
 \{j-i\mid j\in w,\ 0\leq i<j,\ i\notin w\}.
\]
Indeed a paired label $j$ crosses just the through strings closer to the center, and the difference of the labels gives the absolute difference of heights. In particular these distances contain $w$ and lie in $T$ by the proof of Lemma~\ref{nborder}. The only distance of $R$ is zero.

Put $D=D_0-\{0\}$. The category of line $6$ with this $D$ if $R$ is present, and of line $7$ otherwise, contains every generator of $\mathcal C$. Thus by closure $X\cap\mathbb N=T$, and $0\in X$ exactly when $R$ is present. In the other direction each pattern bracket of this candidate must have $w\subset T$ and $w$ a lower set, by the displayed distance formula. Lemma~\ref{nborder} puts it in $\mathcal C$. Proposition~\ref{nbreduce} gives equality.
\end{proof}

Thus in the unitary interval a positive period forces every crossing distance to be available. At period zero a choice at distance zero survives independently of the additive set of forbidden positive distances.

\section{Transport and pairings}\label{transportsection}

The classical groups left in the pairing problem are the scalar extensions of $O_N$. There is an elementary difficulty here. Even when a tensor product contains several copies of the same matrix, its intervening factors can prevent us from contracting these copies. We first explain how to do this in the periodic case, following \cite{continuous}. We then treat the integer line, where the obstructions to contraction are measured by an additive semigroup.

We use the following convention about operations on a word. An arrow $A\to B$ can be recorded by a pairing on $A^*B$ or, equivalently, by its reflection rotated to $AB^*$. We use the latter order here. A string going through joins a position of $A$ to a position of $B$, read in the original orders. Thus the identity is the nested pairing on $AA^*$. We can follow one arrow by another, by contracting $B^*B$, and can use identity strings on either side by insertion. Reversing an arrow amounts to reflection with change of signs. An arrow acts on a row containing the interval $A$ by contracting this interval against its copy with signs reversed, using the reflected arrow. All these conventions concern single rows.

Suppose that $Q=Z(\mathcal C)$ is in lines $1$ to $3$ of the table. At a fixed residue modulo $m$ we list the visits in their linear order along the walk. Write $E_{ij}$ for the endomorphism that pairs positions $i,j$ on each copy separately, with the remaining strings going straight through.

\begin{lem}\begin{samepage}\leavevmode\label{smalltransport}%
Whenever $i,j$ are successive visits to a residue on a sign word, the easy category $\mathcal C$ contains $E_{ij}$ on that word.
\end{samepage}\end{lem}
\begin{proof}
Start with the $m+1$ positive steps and their $2$ ends. Since $m\in L$, we have a $++$ pair of distance $m$, by Lemma~\ref{orient}. Reduce the open arc between its legs by opposite contractions. There remain $m-1$ positive steps, no $2$ of which can be paired together since their difference of heights lies strictly between $0$ and $m$. Doubling the closed arc gives the required diagram, as in the argument of Mang and Weber \cite[Proposition 8.3]{mwn2}. For $m=1$ the result follows at once, by rotation through $2$ steps for $-\,-$ and duality for opposite signs.

Assume $d=m-1>0$. Between our $2$ visits the walk stays in a translate of $[0,d]$, bounded by consecutive edges of the specified residue. The intervening word $W$ runs from one boundary point $s$ to a boundary point $t$, possibly the same one. Put
\[
 P=+^d,\qquad U_0=-+,\qquad U_d=+- .
\]
Here $U_s$ is the excursion leaving the strip at $s$ and coming straight back. We claim that we have the through pairing
\[
 U_s W\longrightarrow W U_t
\]
preserving the order on the $2$ excursion legs and the order on $W$. For $W=P$ the preceding doubling gives the row $a^+Y a^+ c^-Y^* c^-$, with $Y$ the steps of $P$ bearing distinct names. Rotate the last $c^-$ to the front to get $c^-a^+Y a^+c^-Y^*$, exactly this transport. To go back along $P^*$, use nested pairs, the reversed arrow and then contractions, as follows.
\[
 U_dP^*\ \longrightarrow\ P^*P U_dP^*\
 \longrightarrow\ P^* U_0 PP^*\ \longrightarrow\ P^*U_0 .
\]
The $2$ bends send the legs of the old $P^*$ to the new $P^*$ in order.

Transports compose along concatenated walks. They also survive erasure of any adjacent opposite steps in the walk, by capping the corresponding $2$ legs on both copies. Every walk in question is obtained from successive full traversals by such erasures. Indeed, at each interior reversal extend the incoming run to the boundary and retrace the extension before following the outgoing run. The resulting walk reverses only at the boundary, and the added trips erase from their tips inwards. An empty walk uses the identity.

Finally write $e,f$ for the signs at the visits. We have $U_s=(-e,e)$ and $U_t=(f,-f)$. Rotating the transport gives
\[
 a^e W a^f c^{-f} W^*c^{-e}
\]
with distinct through names on $W$. This is the required diagram on the interval, and we extend it by identities.
\end{proof}

A feature of this operation is that we can act on a single residue independently of all the others. On a closed walk each height is visited equally often in the $2$ directions, so the number of visits to a residue is even. For rule $T$ the signs corrected by the twist alternate at that residue. Between successive visits we either return over the same edge with opposite direction or continue to the next edge of this residue with the same direction and the opposite convention. Thus rule $T$ requires pairs joining opposite parities in the list of visits.

\begin{lem}\begin{samepage}\leavevmode\label{smalltransfer}%
Let a pairing of sum zero in $\mathcal C$ be cut just before a visit to a chosen residue. On an alternating word beginning with the first sign, the induced pairing on the visits to this residue belongs to $\mathcal C$. Conversely it can be replaced in the original row by any pairing in $\mathcal C$ on this alternating word.
\end{samepage}\end{lem}
\begin{proof}
On the visits alone we can apply any noncrossing endomorphism, with all other strings going straight through. Indeed, on the ordered visits put $E_i=E_{i,i+1}$, available by Lemma~\ref{smalltransport}. Composing the successive $E$'s from $i$ to $j$ in steps of $1$ gives the diagram with one input pair at $i,i+1$, one output pair at $j,j+1$ and the remaining strings through in order. In a nonidentity noncrossing endomorphism there is an adjacent input pair and an adjacent output pair. Use these single-pair diagrams to move the chosen pairs to the last $2$ places. Between the moves put the endomorphism obtained by deleting the chosen pairs, extended by $2$ identities on the right. This proves the assertion by induction, with any closed components discarded.

Write $W$ for the cut word, $l$ for the number of visits and $A$ for the alternating word of length $l$ in the statement. Put adjacent duality pairs on $A$ in front of $W$. In $AW$ the first $l$ steps are all visits to our residue and no old height has changed. On the $2l$ visits pair the first $l$ inputs adjacently, send the last $l$ inputs in order to the first $l$ outputs, and pair the last $l$ outputs adjacently. This is a noncrossing endomorphism of the visits. The old pairing of the visits is now on $A$, disconnected from $W$. Erasing $W$ by opposite contractions proves extraction.

Erase $A$ instead to leave adjacent pairs on the selected visits of $W$. Insert the desired pairing on $A$ in front, apply the reverse endomorphism and erase the resulting adjacent pairs on $A$. This proves replacement.
\end{proof}

The alternating words needed here have particularly simple generators. In writing their pairings we omit the alternating signs.

\begin{lem}\begin{samepage}\leavevmode\label{small6}%
On alternating words $abab$ gives all pairings and $abcabc$ gives all pairings between opposite parities. Any crossing pairing between opposite parities on such a word gives $abcabc$.
\end{samepage}\end{lem}
\begin{proof}
The first diagram interchanges consecutive positions, the second interchanges the first and third of $3$ consecutive positions. Rotation allows either initial sign. Starting with adjacent duality pairs, these moves give respectively all permutations or independent permutations of the parity classes.

Conversely, mark $2$ crossing pairs in order $a,b,a,b$. In each open gap between successive marks contract adjacent legs until the gap has size $0$ or $1$. Alternation and opposite parity on every pair are preserved. Any $2$ consecutive gaps have odd total size, by the parity of the ends of the intervening marked pair. The sizes therefore alternate between $0$ and $1$. The last $2$ unmarked legs are paired together, giving $abcabc$ up to rotation.
\end{proof}

For later use observe that reconstruction at sum zero suffices in every line of the table. Given $p\in R_Q$, take $q\in\mathcal C$ of the same sum, by the definition of $\Sigma$. Then $p\otimes q^*$ belongs to $R_Q$ and has sum zero. Once this belongs to $\mathcal C$, append $q$ and contract $q^*q$.

\begin{thm}\begin{samepage}\leavevmode\label{smallperiodic}%
We have $\mathcal C=R_Q$ in lines $1$ to $3$.
\end{samepage}\end{thm}
\begin{proof}
Consider a prescribed pairing at sum zero. On its word there is already some pairing in $\mathcal C$, by successive opposite cancellations followed by the reverse insertions of duality pairs. We replace its restrictions to the residues in turn by Lemma~\ref{smalltransfer}. We may cut afresh for each residue, since rotation of a closed walk only translates the heights.

In line $1$ we have $0\in L$, giving $abab$ on the alternating word by Lemma~\ref{orient}. In line $3$ the target pairing on each residue is noncrossing, hence available on the alternating word by successive insertions of duality pairs. In line $2$ the condition $0\in X$ gives a crossing within one residue. Append the reflected row to obtain sum zero if necessary, and extract the pairing on that residue. Its pairs join opposite parities. Lemma~\ref{small6} gives $abcabc$ and all the replacements needed in line $2$. The same lemma gives all the replacements in line $1$.
\end{proof}

We pass to line $5$, corresponding to scalar order infinity and period zero. Both legs of a pair are now at the very same height. A crossing at distance zero is allowed, and at positive distance it is the semigroup $D$ which specifies the prohibitions. Denote by $\mathcal I$ the intersection of $\mathcal C$ with the category of neutral pairings.

\begin{lem}\begin{samepage}\leavevmode\label{smallrealneutral}%
In line $5$ the neutral part $\mathcal I$ consists of all neutral pairings of equal heights on pairs with crossing distances in $X_D$.
\end{samepage}\end{lem}
\begin{proof}
By Theorem~\ref{neutral} it suffices to realize in $\mathcal I$ all crossing distances of $\mathcal C$. At zero use $0\in L$ and Lemmas~\ref{orient} and \ref{small6} to obtain $abcabc$ on the alternating word.

At distinct heights we give the reduction of Mang and Weber \cite[Proposition 8.4]{mwn2}. Write a crossing as
\[
 a\,Y\,b\,V\,a\,W\,b\,Z
\]
and reduce $Y$ to a monotone walk by opposite contractions. Double the interval from the first $a$ to the second $a$, so $b$ goes through and $a$ is copied separately. At the seam next to the first $a$ take the interval
\[
 b^*\,Y^*\,a^*\,a\,Y\,b
\]
and double it in turn. Its end pair is neutral, its $2$ middle legs go through, and every through pair is neutral. There is no pair within $Y$ since its heights are distinct. All connections between $Y$ and $Y^*$ are neutral by monotonicity. The end pair crosses a through pair from the middle, realizing the required absolute distance. Both orientations are available since the sum is zero.
\end{proof}

To put back equal signs we use the regions of \cite{continuous}. Draw a candidate by straight chords in a disc, with ends in the given cyclic order and no triple intersections in the interior. For a fixed $h$ cut the disc along all chords of heights $t$ with $|t-h|\in D$. Assign every visit to $h$ to the region incident to it on the circle.

\begin{lem}\begin{samepage}\leavevmode\label{smallregions}%
In each region at height $h$ there are equally many $++$ and $-\,-$ pairs of that height.
\end{samepage}\end{lem}
\begin{proof}
A cutting chord above $h$ cannot cross one below $h$, because their distance is a sum of $2$ elements of $D$. Thus each connected chain of cutting chords lies entirely above or entirely below $h$ in the height convention.

Each region is convex, being cut out by half-planes. Follow its circular boundary pieces in cyclic order. Each skipped arc between these pieces has endpoints joined along the boundary of the region by a chain of cutting chords. Its endpoints are therefore both high or both low. The signed number of traversals of height $h$ on the skipped arc is zero, since it is the change of $1_{\{b>h\}}$ along the walk of endpoints $b$. Including the extreme steps makes no difference. Subtracting these arcs from the whole walk leaves equally many positive and negative visits to $h$. A region without circular pieces has no visits.

Every chord of height $h$ stays in a single region, by the crossing constraint. Removing the contribution of the opposite-sign pairs gives the assertion.
\end{proof}

We can now undo the loss of information caused by keeping just the neutral pairs.

\begin{thm}\begin{samepage}\leavevmode\label{smallinfinite}%
In line $5$ the category $\mathcal C$ is generated by its neutral part and $abab$ on the alternating word. We have $\mathcal C=R_Q$.
\end{samepage}\end{thm}
\begin{proof}
Induct on the number of equal-sign pairs of a candidate, using Lemma~\ref{smallrealneutral} to start. Choose a $++$ and a $-\,-$ pair of one height $h$ in the same region by Lemma~\ref{smallregions}. Immediately before an end of the positive pair insert $+-+-$. These steps have height $h$ and change no old height. Break the chosen pairs and connect the old positive ends to the new negative positions, and the old negative ends to the new positive positions.

Put the new points sufficiently close to the chosen end on the circle. Convexity keeps the $4$ new chords in the region, so no forbidden chord is crossed. Crossings at height $h$ itself are allowed. The new candidate has $2$ fewer equal-sign pairs, hence is available by induction. Contract the inserted positions against the reflected alternating $abab$, available by Lemma~\ref{orient}. This joins the old positive ends together and the old negative ends together, recovering the candidate.
\end{proof}

For the scalar extensions of $O_N$ we have thus accounted for the $2$ forms of transport. On a finite cycle the visits can be treated independently. On the line we have to respect the chords at the forbidden distances, even when changing just $2$ pairs.

\section{Singletons and the continuous list}\label{singletonsection}

For the bistochastic groups and their scalar extensions the fundamental representation preserves the line of the all-ones vector. Its common row sum plays the role of a shift in \cite{continuous}. We give a partition argument for this case. Singletons allow us to travel between any prescribed heights without introducing any further pairs. This makes it possible to give each leg an independent height, temporarily abandoning the condition that the legs form a walk.

Assume $Q=Z(\mathcal C)$ is in lines $8$ to $12$. Work first at sum zero. Use labels
\[
 x=(r,e),\qquad x^*=(r,-e),\qquad r\in\mathbb Z,\quad e=\pm1 ,
\]
where $r$ specifies the height and $e$ the sign. Thus $x$ is a directed step on the edge with endpoints $r,r+1$. The labels are independent of the block names.

\begin{defn}\begin{samepage}\leavevmode\label{paddef}%
A lift of a labeled pairing is obtained by filling each cyclic gap with singleton steps from the end of one prescribed step to the start of the next. We denote by $\mathcal P$ the labeled pairings having a lift in $\mathcal C$, allowing the empty pairing.
\end{samepage}\end{defn}

Heights of closed walks are understood up to a common translation. In particular any finite list of labels, in any order, can be used in this definition.

\begin{lem}\begin{samepage}\leavevmode\label{padlifts}%
Every lift of a member of $\mathcal P$ belongs to $\mathcal C$. In $\mathcal P$ we have juxtaposition, cyclic rotation, reflection with change of signs, common translation of heights, and contraction of adjacent labels $x,x^*$. We can also discard any whole pair.
\end{samepage}\end{lem}
\begin{proof}
Disconnecting an opposite-sign pair gives $2$ opposite singletons, by Lemma~\ref{moves}. Within a gap we can therefore insert or erase adjacent opposite singleton steps. All fillings of the gap reduce to the same monotone walk, including the empty walk when the endpoints agree. The same argument applies to a row of singletons alone.

Rotation and reflection preserve the prescribed edges, with reflection reversing the directions. Translation is a choice of origin. To juxtapose, insert a lift of the second pairing in the last gap of the first, traveling by singletons to its starting point and back. This detour is available by the freedom of filling the gap. To contract consecutive $x,x^*$ empty the gap between them and apply ordinary contraction. Finally we can disconnect both ends of a pair and count them as part of the filling.
\end{proof}

We can thus extract the information about one pair or one crossing exactly. Write $x\sim y$ when the labeled pair $(x^*,y)$ belongs to $\mathcal P$.

\begin{lem}\begin{samepage}\leavevmode\label{padcolors}%
The relation $\sim$ is an equivalence preserved by $*$, and each label can be replaced independently by any equivalent label. Explicitly we have
\[
 (r,e)\sim(s,f)\quad\Longleftrightarrow\quad
 \begin{cases}
 s-r\in K&\text{if }e=f,\\
 s-r\in L&\text{if }e=-f ,
 \end{cases}
\]
where $K,L$ are the distance sets of $\mathcal C$.
\end{samepage}\end{lem}
\begin{proof}
Reflexivity follows from duality, symmetry from reflection and compatibility with $*$ from rotation and symmetry. Contraction of the middle legs in $(x^*,y)(y^*,z)$ gives transitivity. More generally, just after the selected leg $x$ insert the pair $(x^*,y)$ and contract the neighboring $x,x^*$. This performs the desired substitution. Insertion follows from rotation and juxtaposition.

One implication in the formula is immediate by lifting. Conversely realize a distance by a pair in a row of $\mathcal C$. Cut immediately before the first leg of the defining arc and append the reflected row, so the sum becomes zero and the distance is unchanged. Discard all other pairs by Lemma~\ref{padlifts}. On a pair, reflection followed by rotation reverses both signs without changing the order of the heights. This gives either requested choice of first sign. Translation gives the prescribed initial height.
\end{proof}

We now read crossings in terms of these labels. A swap means that the $2$ legs move with their labels and keep their original partners.

\begin{lem}\begin{samepage}\leavevmode\label{padswap}%
If $s-r\in X$, then neighboring legs with labels $(r,e),(s,f)$ can be swapped in $\mathcal P$, for any signs $e,f$.
\end{samepage}\end{lem}
\begin{proof}
Take a row witnessing the crossing distance, cut it at the first designated leg and complete it to sum zero as above. Retain the $2$ crossing pairs, writing their labels in interlaced order. We may start at one designated leg so that the other comes immediately after it in this order, interchanging their roles if necessary. After translation their labels are $x,y$ at the desired heights in one order or the other. The remaining labels are equivalent to $x^*,y^*$ respectively, by discarding one pair at a time. Thus Lemma~\ref{padcolors} gives a crossing with labels
\[
 x,\ y,\ x^*,\ y^* .
\]
Using the arrow convention with labels, this is the swap $xy\to yx$. Reflection gives its inverse. Rotation gives $yx^*\to x^*y$, hence also its inverse. The further rotations and inverses give all sign choices at the same heights.
\end{proof}

Here is the reconstruction. It uses no restrictions on the crossing distances beyond the ones already present in the table.

\begin{thm}\begin{samepage}\leavevmode\label{smallsingle}%
We have $\mathcal C=R_Q$ in lines $8$ to $12$.
\end{samepage}\end{thm}
\begin{proof}
It suffices as before to work at sum zero. Remove the singletons of a candidate, retaining the height and sign of each remaining leg. Each pair has labels $x,y$ with $y\sim x^*$, and the difference of heights on crossing pairs belongs to $X$ for any choice of their ends.

We prove by induction on the number of pairs that any labeled pairing satisfying these conditions belongs to $\mathcal P$. Choose a pair with a shortest open interval between its legs. Every point inside is paired outside, hence crosses the chosen pair. Move the right end leftwards across these intervening legs by the swaps of Lemma~\ref{padswap}. Each swap removes just one crossing, leaving the labels on the same strings. After removing the now adjacent pair we have a smaller pairing satisfying the same conditions. By induction it belongs to $\mathcal P$. Insert the removed pair, available by Lemma~\ref{padcolors}, and reverse the swaps. This proves the claim. Lemma~\ref{padlifts} puts back exactly the original singletons.
\end{proof}

With singletons the graph of allowed crossings is therefore arbitrary subject to translation and symmetry. Without them the same freedom of inserting steps has to be replaced by the transports and semigroup arguments of the preceding sections. We can now state the classification in the first half of the dichotomy.

\begin{thm}\begin{samepage}\leavevmode\label{smallclassification}%
The easy categories with all blocks of size at most $2$ are parametrized without repetitions by the $12$ lines of Definition~\ref{list}. The maps
\[
 \mathcal C\longmapsto Z(\mathcal C),\qquad Q\longmapsto R_Q
\]
are inverse to each other. Inclusion of categories is equivalent to inclusion of the corresponding $6$ sets, component by component.
\end{samepage}\end{thm}
\begin{proof}
Propositions~\ref{prior} and \ref{attain} give $\mathcal C\subset R_{Z(\mathcal C)}$ and $Z(R_Q)=Q$. The reverse inclusion for categories follows from Theorem~\ref{neutral} in lines $4,6,7$, Theorem~\ref{smallperiodic} in lines $1$ to $3$, Theorem~\ref{smallinfinite} in line $5$, and Theorem~\ref{smallsingle} in lines $8$ to $12$. Both maps preserve inclusion by definition.
\end{proof}

This gives the continuous list of Mang and Weber \cite{mw1,mw2,mwn1,mwn2}, with the reconstruction of \cite{continuous} now expressed entirely in terms of rows. In quantum group terms the order is reversed. The groups in question are precisely the easy families containing the real bistochastic group, and the distinction between the $2$ tables records whether the line of the all-ones vector is preserved.

\section{Words, gaps and crossings}\label{parameters}\label{tests}\label{monomial}

We turn to the second alternative of Theorem~\ref{fork}. For a biunitary of partial isometries, writing $v_i=\sum_j u_{ij}$ and $p_{ij}=u_{ij}u_{ij}^*$, we have $u_{ij}=p_{ij}v_i$. As the factors $v_i$ move to the right in a product, the projections are conjugated by successive prefixes. We will see the same prefixes on a tree. The aim of this section is to prove the membership criterion of \cite{full,cyclic,push,normal} directly for partitions.

We call an easy category containing the alternating $4$-block monomial. Use a countably infinite alphabet $I$, and write $F$ for the free group on $I$, dropping the previous use of $F$ for the block sizes. Write $a,a^{-1}$ for $a^+,a^-$ in a spelling $w$ and $[w]\in F$ for its reading. Two different operations will be important. To specify a partition, use distinct letters on distinct blocks. When evaluating a word we can use an arbitrary map $\theta:I\to I$, called a relabeling. Even if $2$ letters are identified, the original blocks stay distinct.

Read the spelling starting at $1$ in the Cayley tree of $F$. The step $a^e$ following a string $Y$ uses the edge directed from $h$ to $ha$ with
\[
 h=[Y]a^{-\delta(e)},\qquad \delta(+)=0,\quad\delta(-)=1 .
\]
We call $h$ the marked prefix. Thus $a^{-1}$ uses the mark at its arrival. For an arc $a^e X b^f$ the difference of the marked prefixes, in multiplicative notation, is
\[
 \Delta=a^{\delta(-e)}[X]b^{-\delta(f)} .
\]
Use the same convention through the cut by repeating the spelling. A gap goes from a visit to a block to its next visit, including the circuit at a singleton. A crossing of different blocks $a,b$ means that they occur in cyclic order $a,b,a,b$, with arbitrary other legs between.

\begin{defn}\begin{samepage}\leavevmode\label{triple}\label{arc}%
For a list $R$ of signed rows form $M,H_a,E_{ab}\subset F$ in the following order.
\begin{enumerate}
\item Normally generate $M$ by the full readings.
\item Generate the subgroup $H_a$ over $M$ by the gap words $\Delta$ at $a$.
\item For crossing blocks $a,b$ put the double coset $H_a\Delta H_b$ in $E_{ab}$, using any arc from $a$ to $b$. Use the inverse for the reverse comparison, and include $H_a$ in $E_{aa}$.
\end{enumerate}
Use all relabelings at every step, acting also on the indicated end letters. In the last step take just the union of the specified sets. We call $(a,g,b)$ with $g\in E_{ab}$ a comparison.
\end{samepage}\end{defn}

For instance $aabb$ gives $a$ in $H_a$, $a^2b^2$ in $M$ and no crossing. With $abab$ we get $ab$ in $H_a$, $(ab)^2$ in $M$ and $a$ in $E_{ab}$. This calculation concerns the rows with all signs positive.

For a signed example, keep $a,b$ distinct and consider the flip $a^+b^+a^-b^-$. Its walk and marks are
\[
\begin{array}{c|cccc}
 \text{leg}&a^+&b^+&a^-&b^-\\ \hline
 \text{vertex after the step}&a&ab&aba^{-1}&aba^{-1}b^{-1}\\
 \text{marked prefix}&1&a&aba^{-1}&aba^{-1}b^{-1}.
\end{array}
\]
The full word is the commutator. The first gap at $a$ contributes $aba^{-1}$ and the crossing contributes $a$ from the first $a$ to the first $b$. Sending $b$ to $a$ puts $a$ itself in $H_a$. This does not turn the flip into a single block. It says that the consecutive edges from $1$ to $a$ and from $a$ to $a^2$ now have the same mark.

A row passes the $3$ tests if its full reading belongs to $M$, its gap words belong to their $H_a$ and its crossings give comparisons in $E$. In checking the gaps one can use just the internal ones once the full test holds. In fact the marked prefixes of all visits to $a$ must give a single left coset of $H_a$. The next circuit multiplies the prefixes on the left by $[w]\in M$, which fixes every coset since $M$ is normal and contained in every $H_a$. Changing the cut translates all cosets simultaneously. This also proves independence of the choice of crossing arc in Definition~\ref{triple}.

\begin{prop}\begin{samepage}\leavevmode\label{compute}%
Adjoining the alternating $4$-block to $R$ and closing under the easy category operations does not change $M,H,E$.
\end{samepage}\end{prop}
\begin{proof}
It suffices to show that the passing rows form an easy category. The basic pair and the alternating $4$-block have trivial readings and gaps. Rotation was dealt with above. Reflection retraces all the same edges in reverse order, up to left translation. Juxtaposition translates the second walk and introduces no common letters or crossings.

For a cap on opposite signs first give the $2$ blocks the same letter. All the previous tests remain valid on the original blocks, by relabeling. The capped steps now retrace the same edge. Thus deleting them preserves every other prefix, and the $2$ lists of prefix cosets being joined have a common member. If another block $c$ crosses the join, it crossed at least one of the original blocks. Indeed, otherwise each of those blocks was confined to a single cyclic gap of $c$, necessarily the same one by adjacency. Finally, the old comparison can be read at any of the surviving visits by the coset rule. This proves closure. The triple of the enlarged list is therefore contained in the original one, and the reverse inclusion follows from the construction.
\end{proof}

We prove the converse using finite sums on strings. Here is the reason for using sums. A relabeling can identify arbitrary letters in a test. In the partition itself we are only allowed the joins supplied by our operations. We must be able to recover the exact partition at the end of the calculation.

Fix $n\geq1$ and use the index set $\{1,\ldots,n\}$. For a sign word $\epsilon$ let $V_\epsilon$ be the rational vector space on the index strings of length $|\epsilon|$, with these strings orthonormal. For a partition $\pi$ let $\xi_\pi$ be the indicator of the strings constant on its blocks. Recall that for a row of signs $\eta^*\epsilon$ we can view this indicator as a rectangular array $T:V_\eta\to V_\epsilon$, reversing the first string of indices. Thus $T_{ij}$ equals $1$ for a consistent joint labeling, and $0$ otherwise.

Let $\mathcal C$ be the category generated by $R$ and the alternating $4$-block. Take formal letters $x^e_{ij}$ with $e=+,-$, and write $X^\epsilon_{ij}$ for the concatenation of the corresponding letters with indices taken from $i,j$ in order. The empty string is $1$. Work with rational linear combinations of strings, modulo the substitutions
\[
 \sum_l X^\epsilon_{il} T_{lj}
 =\sum_k T_{ik}X^\eta_{kj}
 \qquad(T\text{ from a row of }\mathcal C).
\]
We can make a substitution inside any string, leaving the prefix and suffix alone. Equivalently we have a unital associative algebra given by generators and relations. There is no positivity assumption on this algebra.

\begin{lem}\begin{samepage}\leavevmode\label{detect}%
Let $\pi$ be a partition on $r$ legs with signs $\epsilon$, and take $n\geq\max(1,r)$. If in the calculus above
\[
 \sum_{j:\,\pi\leq\ker j} X^\epsilon_{ij}=1
\]
for every $i$ constant on $\pi$, then $\pi\in\mathcal C$.
\end{samepage}\end{lem}
\begin{proof}
For each sign string $\alpha$ take the orthogonal projection $P_\alpha$ onto the span of the indicators from $\mathcal C(\alpha)$. Its entries are rational, by elimination. We have
\[
 P_\epsilon T=T P_\eta .
\]
Indeed $T$ takes the indicated span into the corresponding span by gluing, with a factor $n$ per erased component. Its transpose does the same in reverse. This also holds with identity strings of arbitrary signs on the left and right of $T$, since these simply add strings passing through.

Consequently $X^\alpha_{ij}\to(P_\alpha)_{ij}$ defines a linear functional on the quotient. The assertion with identity strings proves precisely that it respects every substitution with arbitrary prefix and suffix. Its value at $1$ is one. Applying it to the hypothesis and summing over $i$ constant on $\pi$ gives
\[
 \langle P_\epsilon\xi_\pi,\xi_\pi\rangle
 =\langle \xi_\pi,\xi_\pi\rangle .
\]
Thus $\xi_\pi$ is in the span. The triangular independence argument of Proposition~\ref{ind} works over $\mathbb Q$ and gives the result.
\end{proof}

We next calculate with these substitutions. Put
\[
 p_{ij}^e=x_{ij}^e x_{ij}^{-e},\qquad v_i^e=\sum_j x_{ij}^e,
 \qquad p_{ij}=p_{ij}^+,\quad v_i=v_i^+ .
\]
We will evaluate group words at the letters $v_i$, allowing arbitrary assignments $a\to i_a$ as before. In the algebra we write $[x,y]=xy-yx$.

\begin{lem}\begin{samepage}\leavevmode\label{formal}%
For both signs the $p^e_{ij}$ are idempotents, orthogonal in every row and column, with each row and column summing to one. Moreover $v_i^-=v_i^{-1}$ and
\[
 x_{ij}^e=p_{ij}^e v_i^e=v_i^e p_{ij}^{-e},
 \qquad p_{ij}^e=v_i^{-\delta(e)}p_{ij}v_i^{\delta(e)}
\]
for every $i,j$.
\end{samepage}\end{lem}
\begin{proof}
The row and column sums are the substitutions for the cup and cap. Cutting the alternating $4$-block after one or after $3$ legs gives
\[
 x_{ij}^e x_{kj}^{-e} x_{lj}^e=1_{i=k=l}x_{ij}^e,\qquad
 x_{ij}^e x_{ik}^{-e} x_{il}^e=1_{j=k=l}x_{ij}^e .
\]
Multiply on the right by $x_{lj}^{-e}$ or $x_{il}^{-e}$, respectively, and sum over $l$. This gives the vanishing of the first $2$ factors at unequal indices. The equal-index identities give idempotence. Expanding the row sums and their products now gives the formulas.
\end{proof}

For an assignment $a\to i_a$ denote by $v_g$ the reading of $g\in F$ on the $v_{i_a}$. In an interval $J$ take outputs constant on blocks. An input is an index at the second place of a letter $x_{ij}^e$. A through block of $J$ has visits both in $J$ and outside it. Let $W_J(t)$ be the sum of the ordered strings in $J$ with inputs constant on blocks and prescribed by $t$ on all the through blocks. In particular $W_\emptyset=1$. The following elimination argument is adapted from \cite{push}.

\begin{lem}\begin{samepage}\leavevmode\label{local}%
For a gap $a^e X a^f$ with distinct end positions in a row of $\mathcal C$, we have
\[
 p_{ij}^{-e}W_X(t)=W_X(t)p_{ij}^{f}
\]
for all $i,j$ and through prescriptions.
\end{samepage}\end{lem}
\begin{proof}
Use the rectangular substitution retaining the closed interval. At outputs $i\ne k$ at its ends, the right side is zero. On the other side prescribe the through inputs by the complementary string. The end block misses $X$. If it is through, prescribe its index $j$ too. Otherwise the expression on the left is summed over $j$, and left multiplication by $p_{ij}^e$ isolates the term. In either case
\[
 x_{ij}^e W_X(t)x_{kj}^f=0 .
\]
Since $a$ does not occur inside $X$, the sum $W_X(t)$ stays fixed as either end output varies. Multiplying on the left by $x_{ij}^{-e}$ and on the right by $x_{kj}^{-f}$ gives $p_{ij}^{-e}W_X(t)p_{kj}^f=0$. Sum using the column partitions of one, first on the right and then on the left. Both sides of the claimed equality equal $p_{ij}^{-e} W_X(t)p_{ij}^f$.
\end{proof}

The next step concerns also rows not known to be in $\mathcal C$.

\begin{lem}\begin{samepage}\leavevmode\label{erase}%
In a linear interval $J$ prescribe inputs at any selection of positions on its through blocks. Assume the identities of Lemma~\ref{local} for all the gaps contained with their endpoints in $J$. Then the independent sum over the other inputs is unchanged on requiring inputs constant on each block in $J$.
\end{samepage}\end{lem}
\begin{proof}
Impose equality at successive occurrences of each block in increasing order of the lengths of the intervening intervals. At $a^e X a^f$ fix all the inputs outside $X$, including $j,l$ at the ends. Consecutive visits to a block inside $X$ have strictly shorter gaps, so their inputs already agree. An internal block of $X$ has no prescriptions or exterior ties. Each through block has one input in $X$, free or fixed by prescriptions or earlier ties to the exterior. The middle sum is therefore a sum of $W_X(t)$, or zero for inconsistent prescriptions. For $j\ne l$ and common end output $i$ we have
\[
 x_{ij}^e W_X(t)x_{il}^f
 =x_{ij}^e W_X(t)p_{ij}^fp_{il}^f x_{il}^f=0
\]
by the assumed identity. Thus imposing the new equality has no effect, proving the claim by induction.
\end{proof}

Without prescriptions the independent sum is $v_{[J]}$. Prescribing $l_1,\ldots,l_d$ at positions $r_1<\ldots<r_d$ gives
\[
 Q_{r_1}(l_1)\ldots Q_{r_d}(l_d)\,v_{[J]},\qquad
 Q_r(j)=v_{h_r}p_{i_a j}v_{h_r}^{-1},
\]
where $h_r$ is the marked prefix relative to $J$ and $a$ is the letter at $r$. This follows by moving the $v$'s to the right without commuting any $2$ of the displayed idempotents.

\begin{prop}\begin{samepage}\leavevmode\label{master}%
For every row in $\mathcal C$ the following identities hold for all assignments and indices.
\[
 v_{[w]}=1,\qquad
 [p_{i_a j},v_\Delta]=0,\qquad
 [p_{i_a j},v_\Delta p_{i_b l} v_\Delta^{-1}]=0 .
\]
Here the second test is made at every gap and the third at every crossing. Conversely these identities for an arbitrary row imply the hypothesis of Lemma~\ref{detect}.
\end{samepage}\end{prop}
\begin{proof}
Apply Lemma~\ref{erase} to the whole row. Its blockwise sum is one by the substitution with empty input string, giving the first test. At a gap sum the identity of Lemma~\ref{local} over the through inputs. By Lemma~\ref{erase} this gives
\[
 p_{ij}^{-e}v_{[X]}=v_{[X]}p_{ij}^f .
\]
Conjugating gives precisely the second test. For a singleton use the first test. Thus for each fixed input $j$ the idempotent $Q_r(j)$ is the same at all visits to one block, and changing the cut simultaneously conjugates all of them.

For crossing blocks take a gap at $a$ having $b$ through. Write $X=Yb^h Z$ and retain the input $l$ at this visit to $b$. The same summation replaces $W_X(t)$ by
\[
 v_{[Y]}p_{i_b l}^h v_{[Y]}^{-1} v_{[X]} .
\]
Cancel the last factor using the preceding equality. The result is the third test, independent of the arc by the preceding observation.

Conversely, establish the local identities by induction on gap length. All the shorter identities are available for $X$. Thus $W_X(t)$ is the independent product with one prescription per through block. Each of these blocks crosses $a$, so every transported idempotent commutes with $p_{ij}^{-e}$ by the third test, conjugated by $v_i^{-\delta(-e)}$. The second test handles the last factor $v_{[X]}$, including when $X$ is empty. This proves the local identity. Lemma~\ref{erase} for the whole row now gives the independent sum $v_{[w]}=1$, as desired.
\end{proof}

The calculation has separated $3$ quite different kinds of information. Readings are multiplied and conjugated, returns are only multiplied, and comparisons are not even transitive.

\begin{thm}\begin{samepage}\leavevmode\label{exact}%
A signed partition belongs to the monomial easy category generated by $R$ if and only if it passes the full, gap and crossing tests of Definition~\ref{triple}. Monomial easy categories are equal precisely when their triples are equal. Inclusion is componentwise inclusion of the triples.
\end{samepage}\end{thm}
\begin{proof}
Necessity is Proposition~\ref{compute}. For sufficiency take $n$ at least the number of positions and at least one. The identities of Proposition~\ref{master} hold for $R$ and all relabelings. The first is preserved under normal generation. The second is preserved under multiplication and inversion at a given mark and holds on $M$. The third is preserved by multiplication on the left and right by the respective stabilizers and by inversion with exchanged ends. At equal ends it holds on $H_a$ by orthogonality. Thus the identities hold for every passing row. Proposition~\ref{master} and Lemma~\ref{detect} finish the proof. Applying the construction to all rows now gives the last assertions.
\end{proof}

In particular the use of rational sums has introduced no additional partitions. In the quantum group interpretation the same calculation recovers a presentation, with the formal letters replaced by the coordinates and their adjoints. We return to this at the end.

\section{Stabilizers and diagonal groups}\label{stabilizers}

We now make the first $2$ choices in the classification of \cite{push}. We would like to know which words in the row sums can fix a given row of projections under conjugation. There will be one subgroup $H_a$ per letter, but because we can permute the alphabet it suffices to know one of them.

There is a little difficulty with this question. Suppose we have $h\in H_a$. We would like to put a pair of legs at the beginning of $h$, another pair at the end, and return along the same road. This should express the fact that the $2$ projections are equal. But what if we meet the same letter $b$ several times on the way? Putting these visits on one block will require further equalities, which we might not have.

Here is a way of dealing with this, suggested by the construction for the diagonal group in \cite{cyclic,normal}. Draw the Cayley tree of $F$, and orient each edge in the direction of the positive generator. In a walk on the tree read this generator or its inverse, according to the direction of travel. For a system $H=(H_a)_{a\in I}$ of subgroups put
\[
 \mathcal X_H=\coprod_{a\in I} F/H_a .
\]
Thus we keep the letter even when $2$ of the subgroups coincide. Mark the edge from $g$ to $ga$ by $(a,gH_a)$. Going backwards along the edge we see exactly the same mark.

\begin{center}
\begin{tikzpicture}[x=1.05cm,y=.85cm,>=Stealth]
\foreach \x/\y/\s in {0/0/g,3/0/ga,6/0/gab,9/0/gaba^{-1}}{
\fill (\x,\y) circle(1.7pt);\node[below] at (\x,-.05) {$\s$};}
\draw[->,thick,magenta] (.07,0)--(2.93,0) node[midway,above] {$(a,gH_a)$};
\draw[->,thick,brown] (3.07,0)--(5.93,0) node[midway,above] {$(b,gaH_b)$};
\draw[<-,thick,magenta] (6.07,0)--(8.93,0) node[midway,above] {$(a,gaba^{-1}H_a)$};
\draw[->,blue] (0,-1.05)--(9,-1.05) node[midway,below] {walk $aba^{-1}$};
\end{tikzpicture}
\end{center}

The first and last edges have the same letter. We can tell them apart with our marks precisely when $aba^{-1}\notin H_a$. This is the gap test, including the correction at the negative end.

\begin{defn}\begin{samepage}\leavevmode\label{rename}%
For an arbitrary naming $\lambda:\mathcal X_H\to I$, read a walk starting at $g$ by replacing each letter by the name of the mark of its edge, keeping its sign. Denote the resulting group element by $L_g(w)$, suppressing $\lambda$ in the notation. We call $H$ stable if
\[
 L_g(H_a)\subset H_{\lambda(a,gH_a)}
\]
for every naming, every $g\in F$ and every $a\in I$.
\end{samepage}\end{defn}

An immediate reversal cancels after renaming, proving that the maps are well defined on $F$. We have
\[
 L_g(vw)=L_g(v)L_{gv}(w),\qquad L_g(v^{-1})=L_{gv^{-1}}(v)^{-1}.
\]
It suffices to test stability at $g=1$, since we can translate the naming. Ordinary relabelings are obtained by using just one name on each component of $\mathcal X_H$. In particular stability gives all the relabeling conditions on the $H_a$.

For a signed string $w$ call the element read up to the lower end of a specified step its marked prefix. Thus if $y$ precedes a step $b^e$, the marked prefix is $[y]b^{-\delta(e)}$. The following observation will be used several times.

\begin{lem}\begin{samepage}\leavevmode\label{marklemma}%
Suppose that $H$ is stable. On naming the edges of a walk starting at $g$, any $2$ steps with the same original mark have the same new mark, with the new walk starting at $1$. The same holds for a mark $(a,gH_a)$ specified at the starting point, or for such a mark specified at the end of the walk.
\end{samepage}\end{lem}
\begin{proof}
If the marked prefixes are $r,t$ and the letter is $b$, we have $r^{-1}t\in H_b$. The new prefixes satisfy
\[
 L_g(r)^{-1}L_g(t)=L_{gr}(r^{-1}t)\in H_{\lambda(b,grH_b)} .
\]
For a negative step the inverse letter is included in both the old and new prefixes. A specified mark at an endpoint uses the empty or the whole prefix, so the same computation applies.
\end{proof}

We use the following terminology. A path is a spelling in which all visits to one letter have the same mark, starting at $1$. This is just the test on the internal gaps, with no condition across the cut. For a path from $a$ back to $a$ we prescribe in addition the mark of $a$ at both ends, with the same rule for all occurrences of $a$, including these $2$ marks. In particular its reading must belong to $H_a$. The letter $a$ need not occur in the spelling.

We can write such a path on a circle. Put $A=aa^{-1}$, the $2$ legs belonging to one block, and let $w^*$ reverse the string and change all signs. The return is
\[
 T_a(w)= A\,w\,A\,w^* .
\]
The $2$ pairs belong to one block, and for now every letter keeps its name on the way back. We use $A$ as a string, so that $[A]=1$. We allow $a$ on the path.

\begin{prop}\begin{samepage}\leavevmode\label{tpath}%
The full reading of $T_a(w)$ is trivial. Its gaps pass the tests of $H$ precisely when $w$ is a path from $a$ back to $a$.
\end{samepage}\end{prop}
\begin{proof}
The outward and return trips use the same edges in reverse order. The pairs insert the marks $(a,H_a)$ and $(a,[w]H_a)$, each twice. The assertion follows by comparing the marks.
\end{proof}

We can now answer our first question. We say that data are realized if they are the data of a monomial easy category, computed by Definition~\ref{triple}.

\begin{thm}\begin{samepage}\leavevmode\label{Hchoice}%
The systems of stabilizers of monomial easy categories are exactly the stable systems. Each occurs with $M=1$, and we can require in addition $E_{ab}=F$ for all $a,b$.
\end{samepage}\end{thm}
\begin{proof}
First take a monomial easy category. Let a defining row have reading $r$. In following this row from any $g$, each block has just one mark, by the gap tests. Thus $L_g(r)$ is an ordinary relabeling of the row and belongs to $M$.

Every element of $M$ acts trivially by left translation on $\mathcal X_H$, since $M$ is normal and contained in every $H_a$. Consequently, on following $vrv^{-1}$ the last part retraces the marks of the first part. Its renamed reading is
\[
 L_g(v)L_{gv}(r)L_g(v)^{-1}\in M .
\]
This applies also to relabeled rows and inverses, and gives $L_g(M)\subset M$ by multiplication.

Consider now a gap generator at $a$, including any ordinary relabeling of it. Follow the row so that the first marked point of the gap is at $g$. This is possible by choosing the starting vertex of the row. The walk between the $2$ marked points reads exactly the corrected gap, with the initial and final steps included when appropriate. Renaming gives the corresponding gap of a relabeled row, with the marked letter now $\lambda(a,gH_a)$. In using a relabeled row we keep its original blocks, even when some have been assigned the same letter.

The inverse generator gives the inverse relation by traversing the walk backwards. In multiplying generators of $H_a$, each completed factor brings us back to the same coset $gH_a$. Thus the renamed factors all belong to the same stabilizer. The computation of Section~\ref{parameters} proves stability.

Conversely, given a stable system, take all returns $T_a(w)$ on paths from $a$ back to $a$. By Proposition~\ref{tpath} we obtain trivial full readings and stabilizers contained in the prescribed ones. To obtain any $h\in H_a$, spell it in any way. Give distinct names to distinct marks on the walk, including the mark of $a$ at the start and finish. These last $2$ marks agree. By Lemma~\ref{marklemma} we have a path from the new marked letter back to itself. Its return is on the list. Comparing the $2$ pairs gives the whole renamed word in the new stabilizer, even if the marked letter occurs in the middle. Relabeling by the original letters gives $h$ at $a$.

Finally take $a,b$ distinct and a string $w$ of distinct fresh letters, with arbitrary signs. Write $B=bb^{-1}$ and impose the row
\[
 A\,w\,B\,w^*\,A\,w\,B\,w^*
\]
with each letter on one block throughout. Its reading and all its gap words are trivial, and $a,b$ cross. Their comparison gives $[w]$ from $a$ to $b$. Relabeling gives all comparisons, proving the last assertion.
\end{proof}

In the last construction the empty path gives $ABAB$. We will come back to this partition, which expresses the commutation of the entries of the magic matrix $p$.

There is a second description of the first parameter which does not require testing a condition on an infinite group. It is convenient when constructing examples. Start with any collection $S$ of marked strings $(a,w)$, without any restriction. In the list of marks of $w$ include the $2$ marks at its ends, labeled $a$. For each letter $b$ form the differences
\[
 r^{-1}t
\]
of successive marked prefixes with this letter, reading from left to right. In particular the $2$ added prefixes are $1,[w]$. Use these differences and all their ordinary relabelings to generate the respective subgroups $H_b(S)$.

\begin{prop}\begin{samepage}\leavevmode\label{freeH}%
The systems $H(S)$, for arbitrary $S$, are exactly the possible first parameters. Only the resulting subgroups are retained.
\end{samepage}\end{prop}
\begin{proof}
These are the stabilizers of the returns on $S$. Indeed the first trip gives all the indicated differences. The second follows the same edges backwards, so that the remaining differences are products of the first ones and their inverses. The full readings are trivial. Conversely the proof of Theorem~\ref{Hchoice} constructs every stable system in this way.
\end{proof}

For instance one string $(a,bc)$, with $a,b,c$ distinct, gives every product of $2$ positive letters in every stabilizer. These products generate the subgroup of words of even charge. Indeed each pair of signs can be handled by products and inverses, using $xy^{-1}=(xt)(yt)^{-1}$ and $x^{-1}y=(tx)^{-1}(ty)$. Both statements concern words in the free group, before any diagonal relation has been imposed.

Now change $bc$ to $ac$. We obtain instead
\[
 H_a=\langle ax\mid x\in I\rangle .
\]
The letter in the first position is prescribed. In a product of the generators and their inverses every edge at even lower height has label $a$. This property survives free cancellation. In particular $b^2\notin H_a$ for $b\ne a$, although the possible charges are unchanged. Keeping the letter at a marked end makes a real difference.

There are $2$ extreme possibilities worth keeping in mind. We can have a free diagonal group even when the stabilizers are very large. On the other hand, a relation on the diagonal has to hold on the row sums, so it must act trivially on every projection, including the translates of the projections. This gives an upper bound on the subgroup of relations, once the stabilizers are chosen.

For a stable system put
\[
 N(H)=\bigcap_{a\in I,\ g\in F} gH_ag^{-1}.
\]
By a solution we mean a monomial category realizing the prescribed data. This subgroup is the kernel of the action of $F$ on $\mathcal X_H$. In particular $N(H)$ is normal, and $M\subset N(H)$ for every solution. We first verify that the renamings give ordinary group endomorphisms where we need them.

\begin{lem}\begin{samepage}\leavevmode\label{core}%
For any naming the map $L_1$ restricts to an endomorphism of $N(H)$.
\end{samepage}\end{lem}
\begin{proof}
For $n\in N(H)$ the walk starting at $n$ sees the same marks as the walk starting at $1$ with the same spelling. Thus
\[
 L_1(nv)=L_1(n)L_1(v).
\]
To prove that $L_1(n)$ belongs to $N(H)$ fix $a$ and any word $t$. Spell $n$ and choose a string $y$ with the signs of $t$, using distinct letters absent from $n$. We can use a new naming $\mu$ so that
\[
 L_1^\mu(y)=t,\qquad L_{[y]}^\mu(n)=L_1(n).
\]
Indeed prescribe the letters of $t$ on the first walk, then use the translated original naming on the second. The $2$ prescriptions use disjoint components. Choose a fresh $b$ and give $(b,H_b)$ the name $a$. By stability the renamed reading of $yny^*$ belongs to $H_a$, since the original one belongs to $N(H)$. The last walk retraces the marks of the first because $n$ acts trivially. We have proved $tL_1(n)t^{-1}\in H_a$ for all $a,t$.
\end{proof}

In particular we can take all the relations in $N(H)$ at once. There is also the possibility of using only some of them. We obtain the following result.

\begin{thm}\begin{samepage}\leavevmode\label{Mchoice}%
For monomial easy categories the possible stabilizer systems $H$ are exactly those satisfying
\[
 L_1(H_a)\subset H_{\lambda(a,H_a)}
\]
for every naming $\lambda$ and every letter $a$. For each such $H$ the possible diagonal relations are exactly the normal subgroups $M$ of $F$ contained in
\[
 N(H)=\bigcap_{a\in I,\ g\in F}gH_ag^{-1}
\]
and invariant under every $L_1$. Every pair so obtained occurs with $E_{ab}=F$ for all $a,b$.
\end{samepage}\end{thm}
\begin{proof}
By translation of the naming the displayed condition at $1$ is precisely stability. Thus the assertion about $H$ follows from Theorem~\ref{Hchoice}. Necessity for $M$ was proved in the first part of the same theorem. For the converse start with the returns constructed there. Add as rows all paths $w$ with $[w]\in M$, using distinct names for distinct blocks. Their internal gaps pass. For the gap across the cut use the product of the internal comparisons together with the whole reading. More explicitly, if $r,t$ are the first and last marked prefixes at $b$, we have
\[
 t^{-1}[w]r=(t^{-1}[w]t)(t^{-1}r)\in H_b .
\]
This includes a singleton. We have imposed no extra stabilizers, since ordinary relabelings are among the namings and $M\subset N(H)$.

Given $n\in M$, give the different marks of a spelling of $n$ different names. The new string is a path by Lemma~\ref{marklemma}, and its reading is in $M$ by invariance. Sending each new letter to its original letter gives back $n$. This proves that the new relations give exactly $M$. Add the rows in the last paragraph of the proof of Theorem~\ref{Hchoice} to obtain all comparisons if desired.
\end{proof}

As with the first choice, we can also use generators.

\begin{cor}\begin{samepage}\leavevmode\label{freeM}%
Take any list of paths with readings in $N(H)$. The normal closure in $F$ of their readings and ordinary relabelings is a possible $M$, and all the possibilities are obtained in this way.
\end{samepage}\end{cor}
\begin{proof}
Impose the list after the returns. The preceding calculation across the cut applies with $N(H)$ in place of $M$. The computation of the triple then gives the indicated normal closure. The converse follows by taking the list in the proof of Theorem~\ref{Mchoice}.
\end{proof}

These are $2$ different ways of using the result. To construct examples we can take a few paths and generate a group. To recognize a given normal subgroup we have to know what happens on giving different names to different edges with the same original letter.

Here is a small example. For $m\geq 1$ let $N_m$ be the kernel of the charge modulo $m$, putting $N_0=\ker c$ for the ordinary integer charge. Take
\[
 H_a=N_m\quad\text{for all }a.
\]
These subgroups are stable, since any renaming preserves signs. Here $c:F\to\mathbb Z$ sends each letter to $1$, so $c([w])=\sigma(w)$. The marks are now simply the letters together with their lower heights modulo $m$, with integer heights at $m=0$. We have $N(H)=N_m$.

At $m=2$ consider the normal closure of the relabelings of $a^2b^{-2}$. The indicated word belongs to $N_2$, but the first $a$ can be changed to $x$ while leaving the second alone. Indeed the heights are as follows.
\[
 \begin{array}{|c|r|r|r|r|}\hline
 \text{step}&a&a&b^{-1}&b^{-1}\\ \hline
 \text{lower height}&0&1&1&0\\
 \text{new step}&x&a&b^{-1}&b^{-1}\\ \hline
 \end{array}
\]
The new word has odd exponent sum at $x$, which is impossible in this normal closure. Thus the group one might have chosen by looking just at the diagonal is excluded.

Thus $F/M$ gives the diagonal relations compatible with $H$. Restricting to any $N$ letters will give the marked diagonal group in dimension $N$. With the first $2$ choices settled we must determine exactly which commutations among translates of the supports are possible.

\section{Compulsory crossings}\label{compulsory}

Fix $H,M$ as in Section~\ref{stabilizers}. A solution will mean a monomial easy category with these first $2$ parameters. We know one with all comparisons, corresponding to commuting translates of all the supports. Let us try to go in the other direction and have as few commutations as possible. Why should there be a least solution for the comparisons? $2$ sets of rows giving the same subgroups could well use different crossings.

The argument of \cite{push} starts with a difficulty occurring already with a single return. In the notation of Section~\ref{stabilizers} consider
\[
 A\,x\,A\,x^{-1},\qquad A\,x\,A\,y^{-1}.
\]
In the first picture $a,x$ cross. In the second picture we have lost the crossing. We have kept the same comparison between the $2$ marked pairs, at the price of asking for $xy^{-1}\in M$.

\begin{center}
\begin{tikzpicture}[x=.8cm,y=.75cm]
\foreach \k in {0,8}{
\begin{scope}[shift={(\k,0)}]
\foreach \j in {0,1,3,4}{\fill[magenta] (\j,0) circle(2.2pt);\draw[magenta,thick] (\j,0)--(\j,1.15);}
\draw[magenta,thick] (0,1.15)--(4,1.15);
\foreach \j/\s in {0/a,1/a^{-1},2/x,3/a,4/a^{-1}}{\node[below] at (\j,-.05) {$\s$};}
\fill[blue] (2,0) circle(2.2pt);\fill[blue] (5,0) circle(2.2pt);
\end{scope}}
\draw[blue,thick] (2,0)--(2,1.8)--(5,1.8)--(5,0);
\node[below] at (5,-.05) {$x^{-1}$};
\node[below] at (13,-.05) {$y^{-1}$};
\end{tikzpicture}
\end{center}

The row on the left joins the trips at $x$, while on the right their inner letters are on separate blocks. We must first be sure we have found the right outward trip. For this we use the lifting argument of \cite{cyclic,normal}. We give the details for an arbitrary system of stabilizers, since the path can now use the marked letter.

\begin{defn}\begin{samepage}\leavevmode\label{liftdef}%
In this and the following section a lift of a spelling is a partition of the indicated signed positions with a letter assigned to each block, giving the spelling. Thus we can split each letter into several blocks. In a lift of $T_a(w)$ we require the $4$ positions in the $2$ displayed pairs $A$ to stay on one block.
\end{samepage}\end{defn}

An ordinary relabeling of a lift changes the assigned letters and leaves the partition itself unchanged. When we give different names to different blocks we may see a relation on many more letters than we started with.

\begin{lem}\begin{samepage}\leavevmode\label{lifts}%
In the category of any solution we have the following lifts.
\begin{enumerate}
\item Every spelling $w$ with $[w]\in M$ has a lift.
\item Every return $T_a(w)$ with $[w]\in H_a$ has a lift keeping the marked block.
\end{enumerate}
\end{samepage}\end{lem}
\begin{proof}
We can freely reduce a spelling by capping consecutive inverse letters. If they belong to different blocks these have the same assigned letter and can be joined in the cap. Conversely we can insert a new pair with any required letter. Reduction to the common reduced word and insertion therefore take care of any change of spelling. In a return do this on the $2$ trips, without touching the displayed pairs.

For the first assertion take the defining rows. Products use juxtaposition, inverses use reflection with change of signs, and conjugation uses enclosing pairs with the required labels. This gives all of $M$ by the computation of Section~\ref{parameters}.

For a gap $a^e X a^f$ between $2$ distinct visits, double the closed interval. Join the copies of the end block at a seam if necessary, using the alternating $4$-block. Up to rotation we have a lift of
\[
 a^{-e}a^e\,X\,a^f a^{-f}\,X^* .
\]
At either seam the pair $a^{-1}a$ can be expanded on the same block to $a^{-1} A a$ by the alternating $4$-block. Starting at the first displayed $A$ now gives the return with path
\[
 a^{\delta(-e)}X a^{-\delta(f)}.
\]
This explains the choice of the lower end in the gap word. The cyclic gap at a singleton gives a conjugate of the full reading and needs no doubling.

For a word in $M$, insert lifts of the word and its inverse in the $2$ gaps between the pairs of a single alternating $4$-block. This gives the required return. To invert a return exchange the pairs. To multiply returns with paths $v,w$, replace the second pair of the first by the part $wAw^*$ of the second. This is composition after rotating the first pair of the second return upstairs. In letters we have
\[
 A\,v\,\underbrace{A}_{\text{replace}}\,v^*
 \quad\to\quad A\,v\,w\,A\,w^*\,v^* .
\]
The end block remains connected. Ordinary relabelings are allowed throughout, proving the result on the whole subgroup $H_a$.
\end{proof}

There is an important distinction here between a path having all its letters on separate blocks and a path with prescribed repetitions. We want a spelling on which no further splitting is possible subject to just one subgroup condition.

\begin{defn}\begin{samepage}\leavevmode\label{rigid}%
A spelling in $M$ is rigid if no proper refinement of the partition of its positions by letters still reads in $M$, using distinct names on the new blocks. For $[w]\in H_a$ use the same definition with a distinguished occurrence of $a$ added outside the spelling. This occurrence keeps the name $a$, contributes nothing to the reading, and may be separated from any of the occurrences in $w$.
\end{samepage}\end{defn}

Thus in the marked case we test membership in the same $H_a$ throughout. Fresh names are interchangeable by permutations fixing $a$. We do not cancel letters in making the test. Each spelling in the subgroup is an ordinary relabeling of a rigid one, by taking a finest possible refinement. The finite set of positions makes this argument independent of any chain condition on the group.

\begin{prop}\begin{samepage}\leavevmode\label{rigidprop}%
Every rigid spelling in $M$ belongs to the category of every solution. Every rigid spelling $w$ at $H_a$ is a path from $a$ back to $a$. In a lift of its return both trips have exactly the prescribed blocks internally, including the prescribed connections to the marked block.
\end{samepage}\end{prop}
\begin{proof}
In the first part take a lift and give different names to different blocks. Its full reading is in $M$, so rigidity precludes any splitting.

In the second part take a marked lift, giving distinct names to distinct blocks and retaining $a$ at the mark. On either trip the reading from pair to pair belongs to $H_a$, since the marked prefixes there agree modulo $H_a$. For the reverse trip we can take the inverse. Each trip with the added mark is a refinement in Definition~\ref{rigid}, hence has the original blocks. The internal prefix comparisons, including those with the mark, now give the path assertion. Existence of a solution for the given $H,M$ was proved in Theorem~\ref{Mchoice}.
\end{proof}

What remains undecided is quite precise. With $w$ rigid at $H_a$, each letter other than $a$ either stays the same on the $2$ trips, or has one name on the first and a new name on the second. Use a distinct fresh name $b'$ for each letter $b$ that we separate. For a set $S$ of letters of $w$ other than $a$ denote this replacement by $\theta_S$, and write
\[
 T_a(w,S)=A\,w\,A\,\theta_S(w)^* .
\]
Call $S$ permissible when the full reading and all gaps pass the tests of $M,H$. We have an initial possibility $S=\emptyset$ by Proposition~\ref{tpath}.

For each letter $b$ of the path choose one of its marked prefixes $r_b$. For $a$ we can use $r_a=1$ whether or not $a$ occurs. The next calculation is the main point of the construction.

\begin{lem}\begin{samepage}\leavevmode\label{split}%
The conditions for $S$ to be permissible are
\[
 [w]\theta_S([w])^{-1}\in M,\qquad
 r_b^{-1}\theta_S(r_b)\in H_b\quad(b\notin S),
\]
with $b$ ranging over the letters and the mark in the second condition. The union of any collection of permissible sets is permissible.
\end{samepage}\end{lem}
\begin{proof}
The first condition says that the whole row closes modulo $M$. Read the second trip backwards from the starting point of the first. Its marked prefixes in this reading are $\theta_S(r_b)$. In the actual forward reading of the row they are multiplied on the left by the full reading, which acts trivially on every component of $\mathcal X_H$. The internal tests hold on each trip by ordinary relabeling. A comparison between trips is needed exactly for a letter kept in common, and one comparison then suffices. This gives the formula.

Let $S,T$ be permissible. For the full reading we have the equalities modulo $M$
\[
 [w]=\theta_S([w])=\theta_S\theta_T([w])=\theta_{S\cup T}([w]).
\]
For the middle equality apply the ordinary relabeling $\theta_S$ to the equality for $T$, fixing all the primed letters. For $b\notin S\cup T$ the same argument works in $F/H_b$, because $\theta_S$ fixes $b$ and preserves $H_b$. We have
\[
 r_bH_b=\theta_S(r_b)H_b=\theta_S\theta_T(r_b)H_b .
\]
Only finitely many letters occur, which proves the assertion for arbitrary unions.
\end{proof}

In particular we have a largest permissible set $S_*(a,w)$. One can find it without trying all subsets. Start by keeping the mark and every letter whose replacement alone changes the full reading modulo $M$. For each kept $b$ also keep every letter whose replacement changes $r_bH_b$. Repeat until there is no change.

\begin{prop}\begin{samepage}\leavevmode\label{algorithm}%
The letters left over by this procedure are precisely $S_*(a,w)$.
\end{samepage}\end{prop}
\begin{proof}
Any equality for simultaneous replacement implies the one for replacement of a single letter, by sending the other primed letters back. Thus no permissible set contains a letter kept by the procedure. Conversely, for the remaining letters the individual equalities hold for the full reading and all the kept prefixes. They combine by the same substitutions as in Lemma~\ref{split}.
\end{proof}

For example take $H_b=1$ for every $b$, and the rigid path $w=xyy^{-1}x^{-1}$ at a fresh mark. We have $M=1$. The full reading is trivial under any replacement of whole letters. We can separate $y$ alone, or $x,y$ together, but we cannot separate $x$ alone. Indeed the prefix at the retained $y$ would change from $x$ to $x'$. The family of permissible sets need not be closed under taking subsets. It is the union assertion that we need.

For a collection $R$ of rows write $E_H(R)$ for the system obtained from their crossing comparisons by taking double cosets with the \emph{fixed} $H$, ordinary relabelings, inverses with reversed ends, and including $H_a$ at equal ends. Thus in forming this system we do not recompute the stabilizers from $R$.

We use $E^0$ for the least possible system of comparisons. Its existence is part of the next assertion.

\begin{thm}\begin{samepage}\leavevmode\label{minimum}%
For fixed admissible $H,M$ let $R$ consist of all rigid spellings in $M$ and the rows
\[
 T_a(w,S_*(a,w))
\]
for all rigid marked spellings at the $H_a$. These rows together with the alternating $4$-block generate the smallest monomial easy category with parameters $H,M$. The least system of comparisons is $E^0=E_H(R)$.
\end{samepage}\end{thm}
\begin{proof}
Take any solution. The rigid spellings in $M$ are present. For each rigid marked spelling lift its return. By Proposition~\ref{rigidprop} the lifted partition has the form $T_a(w,S)$ up to changes of names, with $S$ permissible. Thus $S\subset S_*$. We claim that the row for $S_*$ is present too.

Its full reading and gaps pass by Lemma~\ref{split}. Take any crossing in it. The $2$ blocks come from different blocks of the lift, since the $2$ parts of a newly split block lie on separate trips and cannot cross. Their parent blocks therefore cross. Moreover we can find a visit to each of the $2$ new blocks on the same trip, including its boundary pairs. Indeed, blocks confined to opposite trips cannot interlace, and a block present on both trips can be met on either one.

Choose the comparison on that trip, in its linear order. On this whole interval the change from the lift to the new row is an ordinary relabeling. Consequently the comparison passes, by the freedom to choose the visits in the crossing test. This proves the claim without requiring that the category be closed under splitting blocks.

All rows in $R$ are therefore compulsory. The rigid spellings give all of $M$ by maximal refinement followed by relabeling. Comparing the $2$ marked pairs along the first trip gives $[w]\in H_a$ for each rigid marked spelling. These likewise give all the stabilizers. The computation of the triple now gives exactly $E_H(R)$, proving the theorem.
\end{proof}

For example, take $H_a=F$ for all $a$, and $M=1$. The word $x$ for $x\ne a$ is rigid at $H_a$ and cannot be separated. The first picture of this section is compulsory. The crossing gives the identity comparison between different letters, and multiplication by the stabilizers gives all other comparisons, since the double cosets are all of $F$.

If we take instead $M=\ker c$ with the same $H$, all the letters can be separated on every rigid marked spelling. The rigid spellings in $M$ have all positions separate. Hence the least system has no comparisons between different letters. In these $2$ examples the choice of $H$ is identical, and the change in $M$ takes us from compulsory commutation to complete freedom concerning the commutation of the entries of $p$.

\section{Optional crossings}\label{optional}

We now have a starting point. The subgroups are settled and the relations of Theorem~\ref{minimum} are in force. Suppose that we want to add the comparison
\[
 [p_{i_a j},v_g p_{i_b l} v_g^*]=0 .
\]
Can we simply take the word $g$ and impose this relation? The difficulty is that we want our quantum group to be easy. A partition giving the comparison can bring along several others. We will keep track of these extra comparisons, using a row with $4$ copies of the given word.

We use the diamonds of \cite{full}. There is a simplification in our situation. We can decide which diamonds are available once and for all, before making \emph{any} choice concerning the optional crossings.

\begin{defn}\begin{samepage}\leavevmode\label{diamond}%
Take $a\ne b$, signs $s,t$ and a freely reduced string $w$ avoiding $a,b$, possibly empty. Put $A_s=a^s a^{-s}$ and $B_t=b^t b^{-t}$. A diamond is a row of the form
\[
 A_s\,w_0\,B_t\,w_1^*\,A_s\,w_2\,B_t\,w_3^*
\]
where the $w_j$ are copies of $w$. For each letter independently identify its names in the $4$ copies according to one of the patterns
\[
 0|1|2|3,\qquad 03|12,\qquad 01|23,\qquad 0123 .
\]
Different original letters stay separate. Keep the diamond if its reading belongs to $M$ and all its gaps pass the tests of $H$.
\end{samepage}\end{defn}

Here and below the $2$ pairs $A_s$ belong to the same block, and likewise for $B_t$. The comparison between these blocks, in the direction of the first trip, is that of $a^{\delta(s)}[w_0]b^{-\delta(t)}$. For the starting pair we use its second leg, for the arrival pair its first leg. In particular a negative seam at the start contributes $a$.

\begin{center}
\begin{tikzpicture}[x=1.6cm,y=.9cm,>=Stealth]
\foreach \x/\y/\s in {0/1/a,2/2.5/b,4/1/a,2/-.5/b}{
\fill[magenta!8] (\x,\y) circle(.29cm);
\node at (\x,\y) {$\s$};}
\draw[->,thick,magenta] (.2,1.15)--(1.8,2.35) node[midway,above left] {$w_0$};
\draw[->,thick,brown] (2.2,2.35)--(3.8,1.15) node[midway,above right] {$w_1^*$};
\draw[->,thick,magenta] (3.8,.85)--(2.2,-.35) node[midway,below right] {$w_2$};
\draw[->,thick,brown] (1.8,-.35)--(.2,.85) node[midway,below left] {$w_3^*$};
\draw[blue,dashed,thick] (.2,1)--(3.8,1) (2,2.15)--(2,-.15);
\end{tikzpicture}
\end{center}

To see the $4$ choices, just take a letter $x$ occurring once on the path. On forgetting all the other interior letters, the names in cyclic order are as follows. We omit the signs.
\[
 \begin{array}{|c|c|c|}\hline
 \text{pattern}&\text{row with pairs abbreviated}&
 \text{ends crossed by the copies of }x\\ \hline
 0|1|2|3&A\,x\,B\,y\,A\,z\,B\,t&\text{neither}\\
 03|12&A\,x\,B\,y\,A\,y\,B\,x&a\\
 01|23&A\,x\,B\,x\,A\,y\,B\,y&b\\
 0123&A\,x\,B\,x\,A\,x\,B\,x&a,b\\ \hline
 \end{array}
\]
This table just describes a picture. Whether the indicated pattern can be used depends on the first $2$ parameters. For example, with $M=1$ and a path of one positive step, the first pattern already fails the full reading.

The following fact explains why diamonds suffice even in the presence of singletons and blocks of arbitrary charge.

\begin{lem}\begin{samepage}\leavevmode\label{extract}%
For any crossing of a row in the category, there is a diamond in the category giving the same comparison between its ends, up to ordinary relabeling and multiplication by stabilizers.
\end{samepage}\end{lem}
\begin{proof}
Choose a gap at $a$ with $b$ through and read to the first $b$ inside the gap. After rotation the row has the form
\[
 a^e\,X\,b^f\,Y\,a^h\,Z
\]
where $Z$ contains a $b$, and $X$ contains neither end letter. Double the interval ending at the displayed $a^h$ and starting at $a^e$. If necessary join the copies of $a$ across a seam. The displayed $b$ goes through. The row now reads
\[
 A_{-e}\,X_0\,b^f\,Y_0\,A_h\,Y_3^*\,b^{-f}\,X_3^* .
\]
The subscripts allow for the different names introduced by doubling. Next take the interval $b^{-f}X_3^* A_{-e}X_0 b^f$ across the cut and double it. Join the copies of $b$ at a seam if necessary. The other pair $A_h$ makes $a$ through. We obtain
\[
 A_{-e}\,X_0\,B_f\,X_1^*\,A_{-e}\,X_2\,B_f\,X_3^* .
\]
A letter of $X$ is shared across the first doubling precisely when it meets $Z$. In the second doubling the copies are shared with their mirrors precisely when the original letter meets $Y$. Thus we obtain the following table.
\[
 \begin{array}{|c|c|c|}\hline
     &\text{misses }Z&\text{meets }Z\\ \hline
 \text{misses }Y&0|1|2|3&03|12\\
 \text{meets }Y&01|23&0123\\ \hline
 \end{array}
\]
The first arc is still there. We can freely reduce $X$ on every trip by capping consecutive inverse legs of the same block. This preserves the comparison and the patterns on the surviving letters. The freedom to use any arc and to relabel gives the result.
\end{proof}

For fixed $H,M$ any nonempty union of comparison systems of solutions is again such a system, by putting the defining lists together. But what about intersections? In principle one comparison could be realized by $2$ different diamonds bringing along incompatible extra crossings. The point of the next argument, from \cite{push}, is to construct one row which works in all the solutions containing a specified comparison. In \cite{cyclic,normal} the analogous problem is simpler because of the constraints on the stabilizers.

We start with a lift with positive seams. Distinct blocks can be assigned the same letter, but the $2$ marked blocks are retained, separate from one another.

\begin{lem}\begin{samepage}\leavevmode\label{dlift}%
Let $a\ne b$ and let $w$ be any string, possibly containing $a,b$. If $[w]\in E_{ab}$, the spelling $D_{ab}(w)=AwBw^*AwBw^*$ has a lift in the category retaining the marks.
\end{samepage}\end{lem}
\begin{proof}
For the comparison extracted in Lemma~\ref{extract} expand each negative seam to $a^{-1}Aa$ or $b^{-1}Bb$ as in Lemma~\ref{lifts}. We get the required lift on the corrected arc word. To multiply this word by $h\in H_a$ on the left and $g\in H_b$ on the right, replace the $2$ pairs $A$ by $h^*Ah$ and the $2$ pairs $B$ by $gBg^*$, using separate marked returns from Lemma~\ref{lifts}. After rotation the new trip reads $hwg$. These are compositions at the pairs, so the marks survive. Exchanging the ends, relabeling and changing spellings by free reductions and insertions now suffice by Proposition~\ref{compute}.
\end{proof}

We also need to know how comparisons behave under the renamings of Section~\ref{stabilizers}. This allows us to deal with comparisons whose ends have been identified by a relabeling.

\begin{lem}\begin{samepage}\leavevmode\label{renameE}%
For a solution, $v\in E_{ab}$ implies
\[
 L_g(v)\in E_{\lambda(a,gH_a),\,\lambda(b,gvH_b)}
\]
for every naming and every starting point $g$.
\end{samepage}\end{lem}
\begin{proof}
For a crossing arc read the row from a starting point chosen to place the first marked prefix at $g$. All occurrences of each block have the same mark, so the new arc is simply an ordinary relabeling of the old one. This remains true when the original row already has letters identified by a relabeling, keeping the original blocks. The reversed comparison follows by reading the arc backwards. For a product $hvt$ with $h\in H_a,t\in H_b$ use
\[
 L_g(hvt)=L_g(h)L_{gh}(v)L_{ghv}(t).
\]
The outside factors belong to the stabilizers of the new ends, by stability and the equalities $ghH_a=gH_a$, $ghvtH_b=ghvH_b$. For the comparisons in $H_a$ at equal ends stability alone suffices. Apply Proposition~\ref{compute}.
\end{proof}

There is a useful consequence. Start with a comparison $v\in E_{ab}$ outside the automatic case $a=b,\ v\in H_a$. Travel from $1$ to $v$ and name all distinct marks distinctly, including $(a,H_a)$ and $(b,vH_b)$. These last $2$ marks are different. We obtain a path $w$ with marked ends $x,y$. The original comparison holds if and only if $[w]\in E_{xy}$, by the lemma and ordinary relabeling back. The construction uses only $H$ and the original comparison.

We can even suppose that the open part of the arc misses the $2$ end letters. Indeed consider $xx^{-1}\,w\,yy^{-1}$ and take consecutive visits in the list of $x,y$ with the first at $x$ and the second at $y$. Between them is a string $X$ on other letters. The arc $x^e X y^f$ gives the same double coset as $[w]$, by Lemma~\ref{marklemma} including the endpoint marks. In particular this single smaller test works simultaneously in every solution with the prescribed stabilizers.

We come to the main point about the last parameter. Suppose we want a crossing of $a,b$ with a given word between them, common to several systems. In any one system we can lift the corresponding diamond. The partitions so obtained can be different, even when drawn on the very same legs. Taking their common refinement could destroy the full word or the returns.

Instead we will decide which letters can be separated across the turn at $b$, and then across the turn at $a$, using just the full word and the returns. Denote the $2$ sets by $P,Q$. The question is whether the crossings left by these choices belong to every system. We will use the lift of the diamond in each system to check this. Where the choices of separation disagree, a second lift, of a return at one letter, will force the missing comparison.

\begin{thm}\begin{samepage}\leavevmode\label{intersection}%
Fix $H,M$ as in Theorem~\ref{Mchoice}. For any collection of solutions with these parameters, the componentwise intersection of their comparison systems is realized by a solution with the same parameters.
\end{samepage}\end{thm}
\begin{proof}
For the empty intersection take all comparisons, as in Theorem~\ref{Mchoice}. Otherwise write $\mathcal E$ for the collection of systems under consideration. It suffices to realize each nonautomatic common comparison by a row present in every category, allowing relabeling back. Indeed we can put all these rows together with the compulsory rows of Theorem~\ref{minimum}. The first $2$ parameters are unchanged and Proposition~\ref{compute} then gives exactly the desired comparisons.

\emph{The outward trip.} Take a common comparison outside the automatic case. By Lemma~\ref{renameE} and the observation following it we can start with
\[
 [w]\in E_{ab},\qquad a\ne b,
\]
from which the original comparison follows by relabeling. We use strings also for their readings in $F$.

Refine the letters of $w$ as far as possible subject to membership in \emph{every} $E_{ab}$ in $\mathcal E$. Include a distinguished occurrence of $a$ before the string and of $b$ after it, with no contribution to the word. They keep their names. We can split off occurrences of either letter in the interior. This choice is possible by finiteness of the positions, even for an infinite collection. Keep the notation $w$.

For a visit to $z$ let $r_z$ be the prefix up to the lower end of the step, including the step for a minus and excluding it for a plus. At the distinguished visits use $r_a=1$, $r_b=w$. Put
\[
 s_z=w^{-1}r_z .
\]
Thus $r_z$ measures the visit from the start, and $s_z$ from the finish. The cosets $r_zH_z$ and $s_zH_z$ are independent of the visit. Indeed a failure would let us refine again by naming the marks distinctly in Lemma~\ref{renameE}. This also applies to the distinguished visits. We use actual prefixes when writing strings.

Call a letter other than $a,b$ active if changing all its occurrences to a fresh name changes $w$ modulo $M$. The other interior letters different from $a,b$ will be called inactive. Let $V$ consist of the active letters and the $2$ ends. We will use the following observations.
\begin{samepage}
\begin{enumerate}
\item Give a fresh name to some but not all visits to one letter, counting distinguished visits but never changing them. Then $w$ changes modulo $M$. Otherwise we still have the comparison in every system, since $M$ is normal and contained in both stabilizers. This contradicts maximal refinement.
\item In particular for an active letter changing any number of visits, from one to all, changes the reading modulo $M$. For an end letter the same holds for any such change on interior visits.
\end{enumerate}
\end{samepage}

\emph{Inactive letters.} Changing inactive letters to fresh names leaves $w$ unchanged modulo $M$ and leaves $r_z H_z,s_z H_z$ unchanged for every $z\in V$. Thus we can give an inactive letter $4$ different names in our picture.

Change one such letter, obtaining $w'$. Lift $w(w')^*$ by Lemma~\ref{lifts}, where the star reverses a string and changes the signs. For every active $z$ a block assigned $z$ must meet both trips. Otherwise we could change all its first-trip occurrences alone, using ordinary relabeling of blocks in the lift. The full reading would remain in $M$, contradicting activity.

At a shared block the prefixes from the start on the $2$ outward spellings agree modulo $H_z$. Indeed in reading the second spelling backwards the correction on the left is the full reading, in $M$. Relabeling back gives $r_zH_z=r'_zH_z$. For the distinguished visits the assertion follows from $w=w'$ modulo $M$. The assertion for $s_z$ follows as well.

Single changes combine by substitution. For example, apply the first change to the equality for the second, fixing the fresh names. This argument works in $F/M$ and in $F/H_z$ when $z$ stays fixed, by ordinary relabeling.

\emph{The $2$ separations.} Write $A=aa^{-1}$ and $B=bb^{-1}$. Each end keeps one block throughout, including any visits to that end in $w$. We make a row
\[
 A W_0 B W_1^* A W_2 B W_3^* .
\]
All $4$ strings are written from $A$ to $B$ before taking the stars. A change across $B$ will be chosen first. A change across $A$ will be chosen afterwards, keeping the first choice.

\begin{center}
\begin{tikzpicture}[x=1.65cm,y=.85cm,>=stealth]
\foreach \x/\y/\s in {0/1/a,2/2.5/b,4/1/a,2/-.5/b}{
\fill[magenta!8] (\x,\y) circle(.28cm);
\node at (\x,\y) {$\s$};}
\draw[->,thick,magenta] (.2,1.15)--(1.8,2.35) node[midway,above left] {$w$};
\draw[->,thick,blue] (2.2,2.35)--(3.8,1.15) node[midway,above right] {$\alpha(w)^*$};
\draw[->,thick,magenta] (3.8,.85)--(2.2,-.35) node[midway,below right] {$\alpha\beta(w)$};
\draw[->,thick,blue] (1.8,-.35)--(.2,.85) node[midway,below left] {$\beta(w)^*$};
\draw[dashed,brown] (.2,1)--(3.8,1);
\draw[dashed,brown] (2,-.15)--(2,2.15);
\end{tikzpicture}
\end{center}

Take the largest set $P$ of active letters which can be renamed, by a substitution $\alpha$ to distinct fresh names, with
\[
 \alpha(s_z)H_z=s_z H_z\qquad(z\in V-P).
\]
In particular, at $a$ this gives
\[
 d=w\alpha(w)^{-1}\in H_a .
\]
Take the largest set $Q$ of active letters outside $P$ which can be renamed by $\beta$, using new names again, with
\[
 \beta(r_z)H_z=r_zH_z\qquad(z\in V-Q),
 \qquad \beta(d)=d\pmod M .
\]
In particular $w^{-1}\beta(w)\in H_b$. Both largest sets exist. For a union we need the coset equalities only at letters outside the union, so the substitutions combine as in the argument for inactive letters. The same argument applies to the fixed word $d$, keeping all the new names of $\alpha$ fixed. At $z$ outside the entire chosen set the equalities can be used one changed letter at a time by sending the other new names back. This does not assert admissibility of every subset.

Use the indicated $4$ spellings in the picture, with a further change giving every inactive letter a separate name on each trip. All visits to a given letter on one trip stay together. The $4$ patterns are therefore
\[
\begin{array}{|c|c|c|c|}\hline
 \text{letter}&\text{trips joined}&\text{shared across }B&\text{shared across }A\\ \hline
 z\in P&03|12&\text{no}&\text{yes}\\
 z\in Q&01|23&\text{yes}&\text{no}\\
 z\in V-(P\cup Q)&0123&\text{yes}&\text{yes}\\
 z\notin V&0|1|2|3&\text{no}&\text{no}\\ \hline
\end{array}
\]

Ignoring the inactive changes, which is allowed by the observation on inactive letters and relabeling, the full word is
\[
 w\alpha(w)^{-1}\alpha\beta(w)\beta(w)^{-1}
 =d\beta(d)^{-1}\in M .
\]
The internal visits agree on each trip by the path property. At a turn at $B$ use the prefixes $s_z$ measured from that turn. For the first turn the needed equalities are those for $\alpha$, and for the other turn they are their images under $\beta$, with the corresponding change of the name of the stabilizer. At $A$ use $r_z$ with $\beta$ and its image under $\alpha$. Across the cut the full reading acts trivially. These checks connect all visits on each block, including the end blocks. On trip $0$ the comparison between the ends reads $W_0$, which gives $w$ on sending the names back.

\emph{The first lift.} Fix $E\in\mathcal E$. To check the crossings in $E$ we will use $2$ lifts. In both lifts different blocks can have the same assigned letter.

Lift $AwBw^*AwBw^*$ keeping the ends by Lemma~\ref{dlift}, numbering trips as before. Let $P'$ consist of the active letters having no block shared between trips $0,1$. Let $R$ consist of those having no block shared between trips $0,3$. The displayed end blocks are always shared.

We have $P'\subset P$. For every $z\in V-R$ the coset $r_z H_z$ is unchanged on renaming the letters of $R$.

Rename all blocks on trip $0$ assigned letters of $P'$, one fresh name per letter. Trip $1$ is unchanged. For each active letter outside $P'$ take a shared block, and at the ends take the displayed marks. Comparing from the turn at $B$ gives exactly the required equality of $s_z H_z$ for the new spelling and the old one. We can use any visit on either trip since the new spelling is an ordinary relabeling of $w$. Thus $P'$ qualifies in the definition of $P$.

Repeat with trips $0,3$, measuring from $A$. The full reading of the relabeled lift is in $M$, so that the cut causes no change to the cosets. This proves the assertion for $R$. The difficulty is that we cannot conclude that $R\subset Q$. We chose $Q$ after having enlarged $P'$ to $P$, and we have to preserve $d$ modulo $M$ as well.

\emph{The second lift.} For $h\in H_u$ lift the marked return
\[
 U h U h^*,\qquad U=uu^{-1},
\]
by Lemma~\ref{lifts}, with any specified spelling of $h$. Say a letter goes through if some block assigned that letter meets both trips. For a letter different from $u$ the following facts will be useful.
\begin{samepage}
\begin{enumerate}
\item If changing the letter in $h$ changes its reading modulo $M$, it goes through. Indeed in the absence of a through block we can change it on the first trip alone, keeping the full reading in $M$.
\item A through block crosses the marked block $u$. Its comparison is given by the marked prefix in $h$ at a visit to that block.
\item If a letter does not go through, changing it on the first trip alone preserves the prefix coset at any through block of another letter. Indeed, changing the first trip from $h$ to $h'$ multiplies the prefixes on the return trip on the left by $h'h^{-1}\in M\subset N(H)$. Thus its marks stay fixed, and the gap test gives the assertion.
\end{enumerate}
\end{samepage}

In particular suppose that between $2$ visits to $u$ on a path with its prescribed marks we find some visits to $v\ne u$. Use the difference of the marked prefixes as $h$, spelled along this interval. If changing those visits to $v$ changes $h$ modulo $M$, we have the comparison between $u,v$ in every solution. Indeed $v$ goes through in the return and every possible such visit gives the required comparison by the path property. This also works for distinguished end visits. The signs at the ends introduce only corrections in $u$. The same argument applies to a cyclic gap of any row passing the full and gap tests, since we can cut at its first visit.

\emph{The comparison between separated letters.} Write $u<v$ if every visit to $u$ precedes every visit to $v$ on the outward trip, counting the distinguished ends. In particular $u$ can be $a$ and $v$ can be $b$. We claim that
\[
 r_u^{-1}r_v\in E_{uv}
\]
whenever $u,v\in V$ satisfy $u<v$, $u\notin P$ and $v\notin Q$.

Since $P'\subset P$, a block at $u$ meets both trips $0,1$ of the first lift, counting the marked ends. If a block at $v$ is shared across $A$ between trips $0,3$, we are done. Indeed we see $u,v$ in this order on trip $0$, then $u$ on trip $1$ and $v$ on trip $3$. If $u=a$, use the $2$ displayed pairs $A$ with the visits to $v$ on trips $0,3$. If $v=b$, use the $2$ pairs $B$ with the visits to $u$ on trips $0,1$. For $u=a,v=b$ the end blocks themselves cross. The comparison on trip $0$ is the one claimed.

Suppose then that $v\in R$. We know $v\notin Q$. We need to explain why it could not be separated across $A$ in our construction, although it was separated in the first lift. Since $u\notin P$ we have a word in its stabilizer
\[
 h=s_u^{-1}\alpha(s_u)=r_u^{-1}d\alpha(r_u)
   =r_u^{-1}w\alpha(w)^{-1}\alpha(r_u)\in H_u .
\]
Use the second lift, on exactly this last spelling, without cancellations. A letter $y\in V$ with $u<y$ is absent from both outside prefixes, including their renamed versions. We discuss the original name $y$, keeping the fresh names of $\alpha$ distinct.
\begin{samepage}
\begin{enumerate}
\item If $y\in P$ and $u<y$, then $y$ goes through in the second lift. Indeed its original name is present only in $w$, and a change there changes the reading modulo $M$ by activity.
\item For $y\notin P$ with $u<y$, all visits to $y$ in this spelling have the same marked prefix modulo $H_y$. In the $w$ part this is $r_u^{-1}r_y H_y$. In the reversed part it is
\[
 r_u^{-1}d\alpha(r_y)H_y=r_u^{-1}r_y H_y
\]
by the choice of $P$. For $y\in P$ the original name occurs only in the first part, giving the same prefix formula there.
\end{enumerate}
\end{samepage}
Consequently if $v$ goes through, its crossing with the marked block $u$ proves the assertion.

Consider the set
\[
 T=\{y\in R\mid u<y,\ y\text{ does not go through in the second lift}\}.
\]
We claim that $T$ qualifies in the definition of $Q$. It is disjoint from $P$ by the first observation. For each $y\in T$ we can change $y$ on the first trip of the return alone. Denote this change by $\beta_y$. Since $u<y$ and $y\notin P$, the outside prefixes are unaffected, giving
\[
 r_u^{-1}\beta_y(d)\alpha(r_u)=\beta_y(h)=h=r_u^{-1}d\alpha(r_u)\pmod M .
\]
Thus $d$ stays the same modulo $M$ too.

We check $r_zH_z$ for $z\in V-T$ under this change of $y$. For $z\notin R$ use the first lift argument, sending the other new names back. For $z\in R$ with a visit at or before the last $u$, simply use that visit, which precedes every $y$. In the remaining case $z\in R$, $u<z$ and $z\notin T$. Thus $z$ goes through in the second lift. By the third observation on the second lift its prefix coset at this through block is unchanged. Before the change this coset is
\[
 r_u^{-1}r_z H_z .
\]
After the change we have the same formula with $y$ renamed, since the prefix identity of the second observation can itself be relabeled. The outside factor $r_u^{-1}$ stays fixed. This proves the required invariance of $r_zH_z$.

The individual changes combine, keeping the new names of $\alpha$ fixed. This proves the claim and gives $T\subset Q$. Since $v\in R$, $u<v$ and $v\notin Q$, it must go through, as required.

\emph{Checking the crossings.} Take any crossing in our constructed row. First suppose one block is an inactive letter $x$ on a single trip. At least $2$ cyclic gaps of the other block contain visits to this block $x$, since the blocks cross. Cut just before the trip and take such a gap avoiding the cut. It meets the trip in one interval containing some but not all visits to $x$. This name occurs nowhere else. Changing $x$ in the gap changes its reading modulo $M$, since otherwise cancellation of the surrounding factors would allow this partial change on the trip, contradicting maximal refinement. Apply the interval argument with the second lift to the gap in the constructed row. All its visits to $x$ have the same mark relative to the starting visit by the gap tests, so we have the comparison.

Now suppose both letters are in $V$. Different blocks over the same letter lie on disjoint consecutive groups of trips, so cannot cross. For different letters the $2$ crossing blocks must occur on a common trip, since each occupies a single cyclic interval of trips or all $4$ trips. We include the turns on both adjacent trips. Each trip is an ordinary relabeling of the original path, read in one direction or the other. Thus it suffices to prove the comparison on the original outward path, using inversion if necessary.

If the visits to the $2$ letters on this path are not separated, some $2$ visits to one enclose at least one visit to the other. Changing the enclosed visits changes the reading modulo $M$, by activity or by the presence of the distinguished occurrence outside the interval for an end letter. This uses cancellation of the unchanged prefix and suffix, as before. The interval argument gives the comparison.

Otherwise write $u<v$ for the order of the visits. If $u\in P$, its block lies on the $2$ trips about one turn at $A$. On both trips the $u$ visits are nearer this turn than all $v$ visits. Thus there is no crossing. Likewise $v\in Q$ precludes a crossing by looking at the turn at $B$. Here $v$ cannot be the distinguished $a$ in the first case, nor $u$ the distinguished $b$ in the second. Our claim for separated letters now supplies the comparison.

All crossings have passed in the arbitrary system $E$. By Theorem~\ref{exact} the row is common to all the categories. Its end crossing supplies the prescribed comparison, finishing the proof.
\end{proof}

Now let us ask for the smallest system containing one comparison. For $C=(a,g,b)$ write $C\in E$ for $g\in E_{ab}$ and put
\[
 B_C=\bigcap_{E\ni C}E
\]
with $H,M$ fixed. The intersection is over a collection containing at least the solution of Theorem~\ref{Mchoice} with all comparisons. By Theorem~\ref{intersection} it is itself a solution. In particular for $C$ outside $E^0$ the row just constructed for that collection, together with the compulsory system $E^0$, gives precisely $B_C$. Lemma~\ref{extract} also allows us to use one extracted diamond.

Take the distinct $B_C$ strictly larger than $E^0$, ordered by inclusion. Denote this countable ordered set by $\mathcal P(H,M)$. A lower set is a subset containing with each member all smaller members.

\begin{cor}\begin{samepage}\leavevmode\label{downsets}%
At fixed $H,M$ the monomial easy categories correspond in order to the lower sets $J$ of $\mathcal P(H,M)$. The correspondence is given by
\[
 E=E^0\cup\bigcup_{B\in J}B,\qquad J=\{B\in\mathcal P(H,M)\mid B\subset E\}
\]
with the empty lower set giving the least comparisons.
\end{samepage}\end{cor}
\begin{proof}
Use $B_C\subset E$ if and only if $C\in E$. The displayed union is a solution by putting the defining rows together. If $B_C$ strictly above $E^0$ is contained in this union, $C$ occurs in one of the chosen systems, so $B_C$ lies below that member. Thus we recover the lower set. Conversely every comparison of $E$ belongs to its own $B_C\subset E$. The order statement follows from Theorem~\ref{exact}.
\end{proof}

There is a finite list giving $B_C$ directly from $H,M$. For $C$ outside $E^0$, first name the marks by Lemma~\ref{renameE} to have different ends, using the same equivalent comparison for every solution. Fix a spelling of its word. Consider all lifts of the single row in Lemma~\ref{dlift} on those positions, retaining the marks, and keep the ones passing the full and gap tests with distinct names on the blocks. For each such lift $D$ form
\[
 E^0\cup E_H(\{D\}).
\]
Every resulting system realizes $C$, and every solution containing $C$ contains one of these systems. Apply this last observation to $B_C$ itself. Thus the finite list has a least member. Finiteness concerns the list of partitions, and makes no decidability assumption about the group tests.

In fact every member of $\mathcal P(H,M)$ has only finitely many predecessors. Take one lift giving $B_C$. If $B_{C'}\subset B_C$ with $C'$ outside $E^0$, the comparison $C'$ comes from a crossing of this lift by relabeling, reversal and multiplication by stabilizers. The last $2$ operations do not change the system generated by a comparison. Up to a permutation of the alphabet there are only finitely many relabelings, given by the identifications among the finitely many letters. This proves the assertion.

For clarity, even the comparison of the systems in the finite list only involves the group data. To test a comparison $(a,g,b)$ outside $E^0$ against a finite list of crossings, for each triple $(x,h,y)$ of the list and its reverse try
\[
 \theta(x)=a,\qquad \theta(y)=b,\qquad g\in H_a\theta(h)H_b .
\]
It suffices to use as targets the letters of $g$ and $a,b$, since other letters can be retracted onto them. This leaves finitely many double coset membership tests. No general decidability claim follows. See Faro{\ss} and Volz \cite{algo}.

We can now give the entire recipe for the second half of the classification.

\begin{samepage}
\begin{enumerate}
\item Choose any list of marked strings $(a,w)$. Include the letter $a$ at both ends, with prefixes $1,[w]$. For each letter $b$ generate $H_b$ by the differences of successive marked prefixes at $b$, with all relabelings as in Proposition~\ref{freeH}.
\item Choose any list of paths for $H$ with readings in $N(H)$. Generate $M$ by their readings, with ordinary relabelings and normal closure.
\item Compute $E^0$ from rigid words and returns by Theorem~\ref{minimum}. For each further comparison $C$ take the least system $B_C$ in the finite list following Corollary~\ref{downsets}. Order the distinct systems so obtained by inclusion, and choose any lower set $J$.
\end{enumerate}
\end{samepage}

Keep $H,M,J$. The lists used in the first $2$ steps are discarded. Equivalently we can use the intrinsic conditions of Theorems~\ref{Hchoice} and \ref{Mchoice} for these steps.

Here is the classification in terms of the resulting data.

\begin{thm}\begin{samepage}\leavevmode\label{classificationthm}%
The easy categories are parametrized without repetitions by the disjoint union of the following sets.
\begin{enumerate}
\item The $12$ lines of Definition~\ref{list}, with the indicated parameters.
\item The triples $(H,M,J)$ with $H,M$ as in Theorem~\ref{Mchoice} and $J$ any lower set of $\mathcal P(H,M)$.
\end{enumerate}
In the second list take $E=E^0\cup\bigcup_{B\in J} B$ and keep precisely the rows passing the $3$ tests of Theorem~\ref{exact}.
\end{samepage}\end{thm}
\begin{proof}
Theorem~\ref{fork} gives the disjoint alternative. Theorem~\ref{smallclassification} settles the first part. In the second part Theorems~\ref{Hchoice} and \ref{Mchoice} give exactly the possible $H,M$. For each pair, Theorem~\ref{minimum} constructs a solution with the least comparisons. Corollary~\ref{downsets} gives all the others, with recovery of the lower set. Finally Theorem~\ref{exact} recovers the first $2$ choices and gives the asserted category.
\end{proof}

Thus the optional commutations, once the stabilizers and the diagonal group are chosen, are described by an ordinary partially ordered set. In particular at fixed $H,M$ the categories form a distributive lattice. Passing to the associated quantum groups reverses all the inclusions.

Here is an application where we can determine the ordered set rather explicitly. Suppose $H_a=1$ throughout. Then $M=1$ and $E^0$ consists only of the automatic comparisons at equal ends, as seen by taking the alternating $4$-block alone. We follow the method of \cite{push}.

Let us recognize Mang's category $\mathcal W$ \cite[Chapter 1]{mang}. On one row the signs alternate on each block and sum to zero on each block and in each gap. Between consecutive visits to a block every other block occurs an even number of times.

These are precisely the rows with trivial full reading and trivial gap words in $F$, using distinct letters for the blocks. Indeed, such a row gives a closed walk on the tree with one edge per block. Successive traversals of an edge have opposite directions, and between them every other edge is traversed equally often in both directions.

Conversely, in the interior of a gap in $\mathcal W$, or in the whole row, each letter occurs evenly often. Choose $2$ equal letters as close as possible. They are neighbors, since any intervening letter would occur at least twice between them. Their signs are opposite. Cancel them and repeat, since alternation and the even counts are preserved. This gives trivial readings, the end corrections in each gap cancelling as well.

Thus $H_a=1$ throughout means precisely that our category lies in $\mathcal W$. Indeed $M\subset H_a$, and we can use Proposition~\ref{compute} and Theorem~\ref{exact} in the $2$ directions.

Take any string of signs $\epsilon_0,\ldots,\epsilon_{d+1}$, with $d\geq0$. Use distinct letters $x_0,\ldots,x_{d+1}$. On an interval $i<j$ form the triple
\[
 \left(x_i,\ 
 x_i^{\delta(-\epsilon_i)}
 x_{i+1}^{\epsilon_{i+1}}\ldots x_{j-1}^{\epsilon_{j-1}}
 x_j^{-\delta(\epsilon_j)},\ x_j\right).
\]
Call its middle word the interval reading. Take the system $B_\epsilon$ of these comparisons, their reverses and their relabelings, including the automatic comparisons. Identify equal systems and order by inclusion. This order is a finite test on any $2$ strings, using substitutions of letters and free reduction.

\begin{thm}\begin{samepage}\leavevmode\label{treecase}%
For trivial stabilizers the monomial easy categories correspond in order to the lower sets of the systems $B_\epsilon$. Presence of $B_\epsilon$ is detected by the single comparison on the whole interval with the distinct letters indicated above.
\end{samepage}\end{thm}
\begin{proof}
Use a diamond with starting sign $-\epsilon_0$, arrival sign $\epsilon_{d+1}$ and interior string $x_1^{\epsilon_1}\ldots x_d^{\epsilon_d}$. Use one name throughout the $4$ trips for each interior letter. Its full word and gaps are trivial by retracing, including the end comparisons with the same marked block. All pairs of different blocks cross. On the first trip their comparisons give exactly the interval readings. This realizes $B_\epsilon$.

Conversely, let the comparison on the whole interval hold. Write $a=x_0,b=x_{d+1}$ and $v$ for its interval reading. Use Lemma~\ref{dlift} on $v$, with positive seams, naming the blocks of the lift separately. Denote the $4$ outward spellings by $V_i$, so that trips $1,3$ are read backwards. Comparison of the marked pairs at $a$ gives $[V_0]=[V_1]$ and $[V_2]=[V_3]$, since the stabilizer is trivial. Comparison at $b$ gives $[V_1]=[V_2]$. All these spellings are reduced, as they relabel to the reduced spelling of $v$. Thus they agree letter by letter.

In particular every interior letter is represented by a block on all $4$ trips. These blocks cross each other and both marked ends. Relabel their comparisons back to the original letters. On the first trip the possible initial $a$ and final $b^{-1}$ in $v$ give precisely the corrections in the formula for the interval readings. This proves that the entire system is present.

Every comparison generator is accounted for. In the diamond of Lemma~\ref{extract} the interior word is reduced, and its steps have distinct letters. Indeed a repetition with the same marked prefix would traverse the same edge twice on a reduced walk in a tree. The end signs and the interior signs therefore give one of the indicated strings. Taking unions for lower sets and using the single comparison test as in Corollary~\ref{downsets} proves the assertion.
\end{proof}

This diamond is Mang's $\pi_c$ for $c=(\epsilon_0,\ldots,\epsilon_{d+1})$ \cite[Chapter 1, Definition 6.9 and Theorem 6.24]{mang}. From the second leg of the first pair we read $XX^*XX^*$ with $X=x_0^{\epsilon_0}\ldots x_{d+1}^{\epsilon_{d+1}}$, one block per letter. Turning the last half upstairs gives the $2$ identical rows of $\pi_c$. Length one gives the alternating $4$-block, already imposed here.

For $2$ letters $a,b$ the $4$ interval readings corresponding to $++,+-,-+,-{}-$ are
\[
 a,\qquad ab^{-1},\qquad 1,\qquad b^{-1}.
\]
The first and last readings give the same system by reversal and exchange of names. The other $2$ express respectively commutation within $q=(u_{ij}^*u_{ij})$ and within $p$, as seen by conjugating by $v_i^*$ in the second reading. Thus even with the shortest strings we see the difference between the $2$ magic matrices. 

We restate Mang's result \cite[Chapter 1, Theorem 9.4]{mang} in terms of comparisons. Compare with the arbitrary subsequences of \cite{uniform} for uniform families, i.e. those closed under fixing a coordinate. See also \cite{easy}.

\begin{thm}\begin{samepage}\leavevmode\label{deletions}%
The monomial easy categories with all $H_a$ trivial are in bijection with the sets of sign strings of length at least $2$ closed under the following operations whenever the resulting length is at least $2$.
\begin{enumerate}
\item Reverse the string and change all signs.
\item Delete the first or the last sign.
\item Delete $2$ neighboring opposite signs.
\end{enumerate}
The set of a category consists of the strings $\epsilon$ with $B_\epsilon\subset E$. $2$ strings give the same system exactly when they agree up to the first operation.
\end{samepage}\end{thm}
\begin{proof}
By Theorem~\ref{treecase} it suffices to compute the order on the $B_\epsilon$. Reversing and changing signs inverts the comparison and exchanges the ends. Trimming either end gives an interval, and erasing $2$ neighboring opposite interior signs is achieved by giving their letters the same name. If the deletion includes an end, trim that end twice. The whole-interval test of Theorem~\ref{treecase} proves that all these operations go down in the order.

For the converse, suppose that the whole-interval comparison of a target string on distinct letters comes from a source string. Restrict to the source interval giving the comparison and reverse with change of signs if needed. After a relabeling of this interval the $2$ end letters are the prescribed distinct letters $a,b$. The reading to reduce is
\[
 a^\alpha X b^{-\beta},\qquad
 \alpha=1_{\{\text{first sign }+\}},\quad
 \beta=1_{\{\text{last sign }-\}},
\]
where $X$ contains all the interior steps.

Follow any free reduction. A cancellation inside $X$ is the third operation. If the initial $a$ cancels, the next step is $a^{-1}$. Delete just the first sign. The new first sign is negative with letter $a$, so it no longer contributes to the reading. This gives exactly the desired cancellation and keeps the end label. Similarly, when the final $b^{-1}$ cancels, delete the last sign and use the preceding positive $b$ as the new end. The $2$ end contributions cannot cancel directly with one another.

We are left with the reduced target reading. If its initial $a$ is needed by the target but the current first sign is negative, this $a$ is the first interior step. Delete the first sign to expose it. Likewise expose a final $b^{-1}$ when needed. Conversely a contributing end cannot be superfluous, since the target has distinct letters, including its ends. The remaining interior signs are now exactly those of the target. This proves the rule. All the operations except the first decrease length, giving the last assertion.
\end{proof}

\section{The orthogonal classification}\label{orthogonal}

What happens when all the coordinates are self-adjoint? In the partition formalism we have the pair $a^+a^+$. Indeed its equation is $uu^t=1$, equivalent by unitarity to $u=\bar u$. In the monomial case the row sums are now involutions. We will see why the order on crossings, which can be quite complicated in general, reduces here to the ordinary order on lengths.

The pair with $2$ minus signs is obtained by reflection. Inserting a pair of equal signs and capping one leg against its neighbor changes the sign of this neighbor alone. We can therefore forget all signs and cap any $2$ neighbors. Conversely an uncolored category gives an easy category by admitting all signings. In particular any uncolored category having a row of odd length has the singleton, by successive cappings.

Let $P$ denote all uncolored partitions, $NC$ the noncrossing ones, and use a subscript $ev$ for even total length. We first recover the list of $13$ cases in Weber \cite{weber}, following \cite{bcs,bs}. An uncolored category is called hyperoctahedral when it contains the $4$-block $aaaa$ and does not contain the double singleton $ab$. Here different letters always indicate different blocks.

\begin{prop}\begin{samepage}\leavevmode\label{realsmall}%
Without the $4$-block we have the following $9$ categories.
\begin{enumerate}
\item Pairings, with no restriction, with each pair joining positions of opposite parity, or with no crossings.
\item Pairs and singletons, with arbitrary length, with even length, or with even length and each pair joining positions of opposite parity. In each case we may allow all these rows or just the noncrossing ones.
\end{enumerate}
All $9$ choices are distinct.
\end{samepage}\end{prop}
\begin{proof}
All blocks have size at most $2$. In Theorem~\ref{smallclassification} the positive pair requires $k\mid 2$ and $1\in L$. This leaves $m=1$ and rules $O,T$. Read all signs as positive, so that heights start at $0$ and increase by one. Rule $T$ says exactly that paired positions have opposite parity. For pairings alone we have lines $1,2,3$ of Definition~\ref{list}, the last giving the noncrossing pairings since these already satisfy the parity rule. With singletons we have line $8$ at $k=1,2$ and line $9$ at $k=2$. In each case $X$ is either empty or all of $\mathbb Z$. The parameter choices are distinct and all admit the positive pair.
\end{proof}

For the rest of the section we assume the $4$-block present. Use the group
\[
 W=*_{a\in I}\mathbb Z_2,\qquad W_0=\{g\in W\mid |g|\text{ is even}\},
\]
with one involution per letter and reduced length $|g|$. Since $a^2\in M$ for all $a$, we can take the images of $M,H_a,E_{ab}$ in $W$, keeping the notation. Indeed the kernel of $F\to W$ lies in every $H_a$ and does not affect the double cosets. Also $a\in H_a$ by the gap of the positive pair. Thus in Theorem~\ref{exact} we simply read the open arcs, omitting both end letters. If the ends are successive visits to $a$, the open arc avoids $a$.

Here is the observation which makes the $2$ subgroup parameters particularly simple.

\begin{lem}\begin{samepage}\leavevmode\label{realdichotomy}%
Either $H_a=W$ for all $a$, or
\[
 H_a=\langle a\rangle\quad(a\in I),\qquad M=1 .
\]
In the latter case all open gaps read $1$ in $W$.
\end{samepage}\end{lem}
\begin{proof}
In a linear string in which the open gaps between consecutive occurrences of each letter read $1$, the reduced word has distinct letters. Indeed split at the occurrences of the first letter. All the intervening strings vanish, leaving at most one copy of this letter followed by the suffix after its last occurrence. Apply induction to the suffix.

Suppose some open gap at $a$ has nontrivial reading, and take a shortest such gap in the category, allowing all choices of the end letter. By minimality every gap internal to it reads $1$. Thus its reading is a nonempty string of distinct letters, all different from $a$. It belongs to $H_a$. Relabel its first letter by an arbitrary $b$ and all the others by $a$, keeping $a$ fixed. Since $a\in H_a$ this gives $b\in H_a$, as desired.

Otherwise every open gap reads $1$. Apply the first paragraph to each whole row. If any reading is nontrivial, the same relabeling gives $b\in H_a$ for all $a,b$, since the reading belongs to $M\subset H_a$ and now no end letter has to be fixed. If all readings are trivial, the computation of the invariants gives $M=1$ and $H_a=\langle a\rangle$.
\end{proof}

For a normal subgroup $D$ of $W$ invariant under all relabelings, including identifications, let $P_D$ consist of the rows whose words belong to $D$. This is an uncolored category. Rotation conjugates, reflection inverts, and capping amounts to identifying the $2$ letters and canceling their adjacent occurrences. We have the group-theoretical part of the classification of Raum and Weber \cite{rwc,rwg}.

\begin{prop}\begin{samepage}\leavevmode\label{realgroup}%
For $H_a=W$ the categories are $NC,NC_{ev}$ and all the $P_D$, with $D$ as above. The subgroup $D$ is recovered from the category.
\end{samepage}\end{prop}
\begin{proof}
One crossing gives $E_{ab}=W$ for all $a,b$ by relabeling and the double coset rule. Only the full word test remains, giving $P_M$. Conversely the row $aabaab$ belongs to every $P_D$, gives $b\in H_a$ and has a crossing. Every element of $D$ can be spelled as a row, so $M=D$.

In the absence of crossings every row with all blocks of even size reads $1$, as does each open gap in it. Indeed such a gap consists of whole blocks and we can successively erase interval blocks. Hence some row has an odd block, by the computation of $H$. Choose an odd block with no odd block nested inside its linear span. Each interval between its successive legs consists of whole even blocks and reads $1$. In the full word this leaves a single occurrence of the chosen letter. Comparing $2$ relabelings which change just this letter and using normality gives $bc\in M$ for arbitrary $b,c$. Thus $M=W_0$ or $W$, and the tests give $NC_{ev}$ or $NC$. Conversely these are categories, and each contains the double singleton, whose full reading already gives $W_0\subset M$, hence $H_a=W$.
\end{proof}

For the other case of Lemma~\ref{realdichotomy} put
\[
 \pi_l=(a_1\ldots a_l a_l\ldots a_1)^2,\qquad l\geq1 ,
\]
with distinct letters and the same blocks on both copies. These are the generators of Raum and Weber \cite{rw}. We explain how to read their index directly on a crossing, compare \cite{normal}.

\begin{lem}\begin{samepage}\leavevmode\label{reallength}%
Suppose $H_a=\langle a\rangle$ for all $a$. For any crossing of $a,b$ take a gap at $a$ with $b$ both inside and outside, and write it as
\[
 aXbYa
\]
with the first $b$ displayed. If $[X]$ has length $r$ in $W$, then for all end letters $c,d$ we have
\[
 \bigcup_{|g|\leq r}\langle c\rangle g\langle d\rangle\subset E_{cd}.
\]
In particular a single crossing supplies every shorter length.
\end{samepage}\end{lem}
\begin{proof}
The gap exists by interlacing. The letters of the reduced word $x_1\ldots x_r$ of $X$ are distinct by the first paragraph of the proof of Lemma~\ref{realdichotomy}, and avoid $a,b$. Each $x_i$ occurs oddly in $X$. It occurs outside the displayed gap as well. Indeed the open gap ending at the displayed $b$ starts at the preceding $b$ outside, includes $X$ and the initial $a$, and reads $1$. Thus $x_i$ crosses $a$.

In reducing $X$ by adjacent cancellations, take the surviving occurrence of $x_i$. The prefix before this occurrence reads $x_1\ldots x_{i-1}$, since no cancellation can straddle a survivor. The comparisons from $a$ to these occurrences, and finally to $b$, give all prefix lengths from $0$ to $r$. Each comparison uses distinct letters including its ends. Arbitrary relabelings and double cosets give the formula.
\end{proof}

We can now assemble the orthogonal answer. The first $13$ cases consist of the $9$ in Proposition~\ref{realsmall} and $P,P_{ev},NC,NC_{ev}$.

\begin{thm}\begin{samepage}\leavevmode\label{realclass}%
Besides these $13$ cases, the uncolored categories are precisely the following, without repetitions.
\begin{enumerate}
\item The $P_D$ for $D\triangleleft W$, invariant under relabelings and properly contained in $W_0$.
\item The categories $\langle\pi_l\mid 1\leq l\leq h\rangle$ for $h=1,2,\ldots,\infty$.
\end{enumerate}
In the second list the inclusions are strict as $h$ increases.
\end{samepage}\end{thm}
\begin{proof}
If $D$ contains an odd word, identifying all letters gives $D=W$. If $ab\in D$ for distinct letters then $W_0\subset D$. Thus the $2$ cases of Proposition~\ref{realgroup} with crossings and the double singleton are $P_W=P$ and $P_{W_0}=P_{ev}$.

Suppose $H_a=\langle a\rangle$. With no crossing put $h=1$. Otherwise let $h$ be $2$ plus the supremum of the lengths $r$ in Lemma~\ref{reallength}. By that lemma and the computation of the triple, the comparisons are exactly
\[
 E_{ab}=\bigcup_{|g|\leq h-2}\langle a\rangle g\langle b\rangle ,
\]
adding always $\langle a\rangle$ for $a=b$. Indeed the arcs used in the lemma suffice for all crossings, and relabeling cannot increase reduced length.

The indicated generators give exactly this triple. The whole word and all open gaps of $\pi_l$ read $1$, by retracing. For $i<j$ the letters $a_i,a_j$ cross and their comparison on the first ascent reads $a_{i+1}\ldots a_{j-1}$. These give all the indicated lengths and no others are needed. Theorem~\ref{exact} proves equality. For $h\geq2$ finite a word of length $h-1$ on distinct letters outside the $2$ distinct ends cannot be shortened by multiplying by the end letters. It separates levels $h$ and $h+1$. The first $2$ levels are distinguished by a crossing. Finally $M=1$ excludes the double singleton throughout this series, proving the result.
\end{proof}

Here is the usual nomenclature for the $13$ cases. The parity condition on pairs means opposite parities, and a prime denotes multiplication by an independent sign.
\[
\begin{array}{|l|c|c|c|}\hline
\text{blocks and requirements}&\text{extra generators}&\text{all crossings allowed}&\text{noncrossing}\\ \hline
\text{pairs}& -& O_N&O_N^+\\
\text{pairs, parity}&-&O_N^*&O_N^+\\ \hline
\text{pairs and singletons}&a&B_N&B_N^+\\
\text{same, even length}&ab,abac&B_N'&B_N^{\prime+}\\
\text{same, even length, parity}&ab&B_N^{\#*}&B_N^{\#+}\\ \hline
\text{arbitrary}&aaaa,a&S_N&S_N^+\\
\text{arbitrary, even length}&aaaa,ab&S_N'&S_N^{\prime+}\\ \hline
\end{array}
\]
The generators shown give the last column. For the preceding column add $abab$ in the ordinary lines and $abcabc$ in the parity lines. This follows by inspection of the lists. In particular $abac$ violates the parity condition, while $abcabc$ has a crossing and respects it. At $h=1$ we get the noncrossing partitions with even blocks, corresponding to $H_N^+$. Indeed with no crossing the trivial full reading forces even block sizes, and these suffice by interval erasure.

We finish with the $2$ hyperoctahedral series in \cite{bcs}. This also locates the half-commutation relation among the parameters. Fix $s\in\{2,3,\ldots,\infty\}$, omitting a relation of exponent $s$ at infinity.

\begin{prop}\begin{samepage}\leavevmode\label{realseries}%
In the hyperoctahedral case each category containing $abcabc$ consists of all rows of even length satisfying
\[
 \#\{\text{odd positions in }B\}\equiv\#\{\text{even positions in }B\}\pmod s
\]
on each block $B$, for one fixed $s$, with equality at infinity. Every such category occurs and is generated by $aaaa,abcabc,(ab)^s$.
\end{samepage}\end{prop}
\begin{proof}
The gap $bc$ in $abcabc$ forces $H_a=W$, and we have a crossing. Thus we need $D\subsetneq W_0$ containing the relabelings of $(abc)^2$. Dividing $W$ by these relations gives $abc=cba$ for all letters. Hence $abcd=cbad=cdab$, so the even subgroup becomes abelian. It identifies with
\[
 A=\left\{(n_a)\in\mathbb Z^{(I)}\ \middle|\ \sum_a n_a=0\right\},\qquad ab\longmapsto e_a-e_b .
\]
Indeed the alternating sum on even words is unchanged by cancellations and the $3$-letter reversals. For a fixed letter $o$ the elements $ao$, $a\ne o$, generate the even subgroup and map to a basis. Conjugation by an odd word acts by negation.

Every subgroup of $A$ invariant under relabeling is $sA$. Take the gcd of all its coordinates, writing $\infty A=0$ and using $s=\infty$ for the zero subgroup. Sending a chosen index to $a$ and all others to $b$ gives its coordinate times $e_a-e_b$. Taking integer combinations proves the assertion, with $s=1$ excluded by properness. This proves the criterion and the generation statement, since $(ab)^s$ gives $s(e_a-e_b)$.
\end{proof}

These are the $H_N^{(s)}$ of \cite{bcs}, with $H_N$ at $2$ and $H_N^*$ at infinity. For $H_N^{[s]}$ use instead $aaaa,aabaab,(ab)^s$. Indeed rotating $aabaab$ gives $abaaba$, the partition with blocks $1346$ and $25$. Its full reading is trivial and it forces all stabilizers and comparisons. Thus the exact test here is membership in the normal closure in $W$ of all $(ab)^s$, with the trivial subgroup at infinity. In quantum group terms, bending the $2$ halves of $abcabc$ gives reversal of $3$ factors, while $abaaba$ requires the projection on equal outer indices to intertwine. Its equation says that $xyz=0$ whenever $x,z$ are different entries of the same row or column. The last partition $(ab)^s$ exchanges $2$ alternating strings of length $s$ and hence imposes equality of their coordinate products. Indeed it is the exchange on the corresponding basis vectors, zero on the others, and the projection on their span already intertwines by the preceding equality test, applied to each $3$ consecutive positions.

There is a point to be made here about the local balance criterion in \cite[Theorem 4.5]{bcs}. Call an even row locally $s$-balanced if it and all rows obtained by deleting whole blocks have even length and satisfy the congruence in Proposition~\ref{realseries}. Maa\ss en \cite[Remarks 5.2.4 and 5.2.20]{maassen} observed that this criterion fails for $H_N^{[4]}$, using the row
\[
 (ab)^2 c (ba)^2 c .
\]
Indeed its odd minus even counts are $4,-4,0$ and each proper subpartition reads $1$ in $W$. Take for $a,b,c$ the reflections in $y=0,y=x,x=1$, respectively, using $a$ for all other letters. All pair products have fourth power one. But $(ab)^2$ is the half-turn about the origin, which conjugates $c$ to reflection in $x=-1$. Thus the row fails the word test.

We can give a single obstruction for the whole series starting at $3$.

\begin{prop}\begin{samepage}\leavevmode\label{realobstruction}%
The partition
\[
 (ab)^2(cb)^2(ba)^2(bc)^2
\]
is locally balanced even with equality, and is absent from the category of $H_N^{[s]}$ for every $s\geq3$, including infinity.
\end{samepage}\end{prop}
\begin{proof}
The alternating counts cancel between each factor and its inverse. Deleting any letter makes the commutator trivial in $W$, so all proper subpartitions reduce by adjacent cancellations, preserving balance.

For finite $s$ take reflections $a,b,c$ in $3$ nonconcurrent lines of directions $0,\pi/s,2\pi/s$, again using $a$ elsewhere. Every pair product has $s$-th power one. But $(ab)^2$ and $(cb)^2$ are nontrivial rotations with distinct centers. They cannot commute, since each would then fix the unique fixed point of the other. The displayed word is their commutator. This excludes it at every finite $s\geq3$ and hence also at infinity.
\end{proof}

\section{Classical and free cases}\label{freecases}

The conditions $G_N\subset U_N$ and $S_N^+\subset G_N$ lead to opposite questions about crossings. In the first case we have the flip, and in the second case we can use only noncrossing rows. We give the lists of Tarrago and Weber \cite{twq,tw}, then discuss the scalar extensions of orthogonal families, following Gromada \cite{global}.

Call an easy category classical when it contains $a^+b^+a^-b^-$, with $a,b$ distinct. This is the flip on $u\otimes u$. Its rotations give the flips for the other choices of signs, so we can permute the signed legs at will. Conversely the flip is obtained by permuting the legs of $2$ neutral pairs. In quantum group terms all coordinates now commute with one another and with their adjoints.

We keep the convention $\infty\mathbb Z=\{0\}$. In the large block case let $k\mathbb Z$ be the group generated by total charges and $s\mathbb Z$ the group generated by individual block charges. Thus $s\mid k$, with $\infty\mid\infty$ allowed.

\begin{thm}[Tarrago and Weber]\begin{samepage}\leavevmode\label{classlist}%
The classical easy categories are given without repetitions by the following choices.
\begin{enumerate}
\item In Definition~\ref{list} take lines $1,4,8,10$ with $m=1$ and $X=\mathbb Z$.
\item For $s\mid k$ take all partitions with total charge in $k\mathbb Z$ and every block charge in $s\mathbb Z$.
\end{enumerate}
In the second list both orders range over the positive integers and $\infty$.
\end{samepage}\end{thm}
\begin{proof}
The flip has a neutral pair at distance $1$. Thus $K=\mathbb Z$ in the small block case, and the crossing gives $X=\mathbb Z$. The indicated lines are precisely those meeting these requirements, and all contain the flip.

For large blocks the calculation of the flip in Section~\ref{tests} gives $[F,F]\subset M$ and $a,aba^{-1}\in H_a$ for every $b$. Thus $H_a=F$ and the crossing gives $E_{ab}=F$. In the abelianization of $F$, with basis $(e_a)$, we have
\[
 M/[F,F]=\langle k e_a,\ s(e_a-e_b)\mid a,b\in I\rangle ,
\]
omitting terms with infinite coefficients. Indeed send all letters of a row to $a$, then send just one to $b$ instead and take the difference. This gives the stated generators by taking integer combinations. Conversely any vector with coordinates in $s\mathbb Z$ and sum in $k\mathbb Z$ is such a combination, by collecting the sum at one letter. Theorem~\ref{exact} gives the claim.

The charge conditions are preserved under all operations, since a cap adds the charges of the blocks it joins and removes a total of zero. They allow the flip and the alternating $4$-block. A positive block of length $k$ and $2$ separate blocks of charges $s,-s$ recover the respective orders whenever finite.
\end{proof}

We turn to the free case. The easy category of the quantum permutation group $S_N^+$ of Wang \cite{wang2} consists of all signed noncrossing partitions. Indeed use the same-sign pair, the singleton and the partition for the multiplication $e_i\otimes e_j\to\delta_{ij}e_i$. The pair makes the entries self-adjoint. The singleton gives row sums one, hence also column sums one by orthogonality. Multiplication gives $u_{ij}u_{il}=\delta_{jl}u_{ij}$. These are precisely the conditions of a magic unitary, since projections summing to one in a column are mutually orthogonal. Starting with these partitions one obtains every block by iteration, every noncrossing partition by insertion of interval blocks, and every signing by changing individual signs. The generating partitions are noncrossing and the operations preserve this property. Thus inclusion of $S_N^+$ amounts to the absence of crossings.

\begin{thm}[Tarrago and Weber]\begin{samepage}\leavevmode\label{nclist}%
The easy categories consisting of noncrossing partitions are given without repetitions by the following list. In each case we use only noncrossing rows.
\begin{enumerate}
\item Take line $3$ with $m=1$, line $7$ with $D=\{1,2,\ldots\}$, or any of lines $8$ to $12$ with $X=\emptyset$ in Definition~\ref{list}.
\item Take all rows whose blocks are of even size with alternating signs on each block.
\item For $s\mid k$ with $s\geq2$, including $s=\infty$, take all rows with total charge in $k\mathbb Z$ and block charges in $s\mathbb Z$.
\item For $k\mathbb Z\subset m\mathbb Z$, $m\geq0$, take all rows with total charge in $k\mathbb Z$ and with the heights of the legs of each block equal modulo $m$.
\end{enumerate}
At $m=0$ we require equality of heights in $\mathbb Z$.
\end{samepage}\end{thm}
\begin{proof}
The first assertion follows by setting $X=\emptyset$. Assume now that we have the alternating $4$-block. In the absence of crossings the last test of Theorem~\ref{exact} excludes precisely the rows with a crossing, since $E_{ab}=\emptyset$ for $a\ne b$.

Suppose first that a singleton occurs. By doubling we have $a^+b^-$ with distinct letters, so that all letters become equal in $F/M$. Thus $M$ consists of all words of charge in $k\mathbb Z$, and every $H_a$ consists of all words of charge in some $m\mathbb Z$ containing $k\mathbb Z$. The same $m$ works at every letter by symmetry. The charge of a gap word is the difference of the heights at the ends, using the next copy of the row for a gap across the cut. This gives precisely case $4$.

Suppose next that there are no singletons. In the group $F/M$, for every block charge $d$ occurring in a row we have
\[
 x^d=y^d\qquad (x,y\in I).
\]
Indeed an interval block contributes $x^d$ to the reading, and varying just its name proves the assertion. This common power is central since it commutes with each generator. Collect it at the end and continue with an interval block of the remaining partition. The same argument works at each step since all the collected powers are independent of the names. This proves the formula by induction. We have also $x^k=1$ for finite $k$, by identifying all names.

It follows that any noncrossing row with the prescribed block and total charges passes the full word test. Indeed for any multiple of $s$ the corresponding power is common and central, by taking integer combinations. Successive interval blocks therefore give a single power of exponent the total charge. For a gap at $a$ the open arc consists of whole blocks, by noncrossing. Its reading in $F/M$ is likewise a power of $a$, so the gap word is a power of $a$ modulo $M$.

If the signs alternate cyclically on every block of every row, all these full readings and gap words actually reduce to $1$ in $F$. For the gaps, the contributions from the ends cancel and the interior reduces by interval blocks. Hence $M=H_a=\{1\}$, and the same calculation accepts every row of case $2$.

Otherwise choose, among all rows, a gap of shortest length whose $2$ end signs agree. Consider its open arc. If nonempty this arc contains an interval block. The signs along this interval alternate by minimality, so capping successive opposite signs either leaves a singleton or erases the whole block and shortens the chosen arc. Both are impossible. Thus the gap is empty and gives $a$ or $a^{-1}$ in $H_a$. Now all the gap tests above pass. This gives case $3$, since $s=1$ would admit the $2$ separate singletons of opposite signs.

For existence, case $2$ is closed under capping. When $2$ blocks merge, the remaining alternating strings have opposite signs at the new joins, and capping within one block just deletes $2$ successive legs. Case $3$ follows from the charge rules. In case $4$ the capped steps have equal heights, and their removal preserves the heights of all surviving steps. Rotation respects the congruence by $k\mathbb Z\subset m\mathbb Z$, and reflection and juxtaposition translate the heights on each constituent row. This proves closure.

All $3$ large block cases contain the alternating $4$-block. Only case $4$ has singletons. There $k$ is read on rows of singletons and $m$ is the least positive height difference on one block, or zero in its absence. For $m>0$ take a positive leg, $m$ positive singletons, a negative leg paired to the first, then $m$ negative singletons. Case $3$ always contains the single block $++--$, excluded in case $2$, and the witnesses of Theorem~\ref{classlist} for the orders can all be taken with interval blocks.
\end{proof}

Finally we can ask that the signs be permutable with the blocks kept in place. These are the globally colorized categories of Gromada \cite{global}. Equivalently we require the row $a^+a^+b^-b^-$, obtained by permuting the signs on $2$ neutral pairs. Indeed the rotation $a^+b^-b^-a^+$ interchanges neighboring opposite signs while keeping the strings in order, and the reverse operation is also available.

For this last question we use the uncolored categories of Section~\ref{orthogonal}. We call such a category even if every row has even length, allowing blocks of odd size.

\begin{thm}[Gromada]\begin{samepage}\leavevmode\label{globallist}%
The globally colorized easy categories are obtained without repetitions by choosing $k\geq1$ or $k=\infty$, and an uncolored category $\mathcal D$ which contains an odd row exactly when $k$ is finite and odd. Take all signings of the rows of $\mathcal D$ with
\[
 \sigma(w)\in k\mathbb Z,
\]
where $\sigma(w)$ is the total charge.
\end{samepage}\end{thm}
\begin{proof}
Let $\mathcal C$ be globally colorized, with total charges $k\mathbb Z$. Let $\mathcal D_0$ consist of the uncolored rows having a signing of charge zero in $\mathcal C$. Every such signing is then allowed. This is an even uncolored category, since for any desired cap we can arrange opposite signs at its ends and balance the others. In fact every even row occurring in $\mathcal C$ belongs after forgetting signs to $\mathcal D_0$. Append its star, balance each half by permuting the signs, and erase the second half by successive opposite caps.

For $k$ even or infinite take $\mathcal D=\mathcal D_0$. For $k$ odd and finite let $r$ be an odd signed row of $\mathcal C$. Insert $r$ and its star in the $2$ gaps of a neutral pair. Balancing all but one leg in each inserted row, with the $2$ left over of opposite signs, we can cap down to
\[
 a\,b\,a\,c\in\mathcal D_0
\]
with $3$ different blocks. Capping the first $2$ legs gives $2$ separate singletons. Moreover we can move a singleton past any leg. Indeed the displayed row, read with $2$ legs upstairs, carries one leg through and replaces a singleton by a new one on the other side.

Adjoin to $\mathcal D_0$ precisely the odd rows $p$ for which $p$ followed by a separate singleton belongs to $\mathcal D_0$. The result $\mathcal D$ is an uncolored category. For rotation, reflection and caps move the extra singleton out of the way. For juxtaposition move the extra singletons to the end and cap them together if there are $2$. This category contains the singleton, and every odd row of $\mathcal C$ belongs to $\mathcal D$ after forgetting signs, by appending its star and capping that half down to one leg.

Now let $p$ have shape in $\mathcal D$ and any allowed charge. Choose $q\in\mathcal C$ of this same charge. The shape of $pq^*$ belongs to the even part $\mathcal D_0$, so $pq^*$ with these signs belongs to $\mathcal C$. Append $q$ and cancel $q^*q$ by nested caps, obtaining $p$.

Conversely the proposed sets are clearly globally colorized easy categories. The total charges recover $k$, using strings of pairs for finite even $k$, and singletons for odd $k$ since an odd uncolored row caps down to one leg. The zero charge rows recover the even part. In the odd case this part determines the whole category by the extra singleton test, since a separate singleton can be both appended and removed. This proves uniqueness.
\end{proof}

The last formula has a direct interpretation. Multiply the orthogonal fundamental matrix of $\mathcal D$ by an independent commuting scalar in $\mathbb Z_k$, using $\mathbb T$ at infinity. In a tensor word the scalar contributes its total charge as exponent, so the fixed vectors are exactly those prescribed above.

\section{The quantum groups}\label{qg}

We begin with the categories with blocks of size at most $2$. Their quantum groups can all be written in the form
\[
 u=x_0z,\qquad zx_rz^*=x_{r+1}.
\]
In this formula there can be finitely or infinitely many matrices $x_r$, and on going around a finite cycle we may come back with the conjugate matrix. We use the graph products of Caspers and Fima \cite{cf}. For the shift see Mang \cite[Chapter 3]{mang} and \cite{continuous}.

Put $\eta=N^{-1/2}(1,\ldots,1)^t$. Write $B_N,C_N$ for the stabilizers of $\eta$ in $O_N,U_N$ respectively, and $B_N^+,C_N^+$ for the analogous stabilizers in $O_N^+,U_N^+$. For $N\geq 2$, in a real orthonormal basis starting with $\eta$ the fundamental matrices of these $4$ groups are
\[
 1\oplus y,\qquad y\text{ from }O_{N-1},U_{N-1},O_{N-1}^+,U_{N-1}^+
\]
respectively. Indeed the first column is fixed, the first row follows by unitarity, and the remaining relations are precisely those indicated. We use the original basis when writing partitions.

Consider a graph without loops and put one of the $8$ groups just mentioned at each vertex $r$, with fundamental matrix $x_r$. Form the full free product of the coordinate algebras and impose commutation of the algebras at adjacent vertices. Write $A$ for the resulting algebra. The coproducts extend since the images of two commuting factors along an edge still commute. The matrix coefficients and their adjoints generate a dense Hopf $*$-algebra, giving the compact quantum group of the graph. The vertex algebras embed, by using the counits on all other factors. The same argument applies to any induced subgraph.

\begin{lem}\begin{samepage}\leavevmode\label{graphfixed}%
In a tensor product of the matrices $x_r,\bar x_r$, label each position with its vertex and its sign. The fixed space is spanned by the partition vectors with the following rules.
\begin{enumerate}
\item A block uses just one vertex. The blocks allowed at that vertex are
\[
\begin{array}{|c|c|c|}\hline
 \text{classical}&\text{free}&\text{blocks}\\ \hline
 U_N& U_N^+&\text{opposite-sign pairs}\\
 O_N& O_N^+&\text{pairs}\\
 C_N& C_N^+&\text{singletons and opposite-sign pairs}\\
 B_N& B_N^+&\text{singletons and pairs}\\ \hline
\end{array}
\]
with both signs allowed for singletons.
\item A crossing of two blocks is allowed precisely when their vertices are adjacent or they have the same classical vertex.
\end{enumerate}
\end{samepage}\end{lem}
\begin{proof}
It suffices to work on a finite induced subgraph. We can apply the same Tannaka argument as for easy categories, using an object for each vertex and a dual for each object. Equivalently, on the direct sum of the vertex spaces we include the projections onto the summands as intertwiners and prescribe the partition maps between tensor products of summands. In composing, a mismatch at any glued leg gives zero.

Let us verify closure. On moving a leg to the other row we retain its vertex and change its sign. For an elementary cap the vertices must agree and the signs be opposite. If two pairs are joined, the surviving ends have the same vertex and still have opposite signs in the unitary cases. A different pair separating the surviving ends on the circle already separated the ends of one of the two old pairs, since the capped legs were neighbors. Thus every new crossing is allowed. A cap involving a singleton leaves at most a singleton at its vertex. The other operations preserve the rules immediately. This proves that the indicated spans form a rigid tensor category, with the usual powers of $N$ for erased components.

The opposite-sign pairs give biunitarity. An equal-sign pair says $x_rx_r^t=1$ or its conjugate, hence $x_r=\bar x_r$ by biunitarity. A singleton fixes $\eta$. The flip on two positions intertwines the corresponding tensor products in opposite orders precisely when the entries commute. We can use both signs independently, giving exactly the required commutations, including those within a classical vertex. Thus every defining relation of $A$ occurs among the maps.

Conversely, every allowed row follows from these maps. Choose a block for which the interval from first to last occurrence is shortest. Remove it immediately if it is a singleton. For a pair every intervening leg belongs to a block crossing that pair, since a block contained strictly inside would have shorter span. We can therefore move the right end next to the left one by the allowed flips. Remove this pair and continue. Reversing the operations constructs the row. This proves that the reconstructed algebra has precisely the presentation of $A$, which proves the fixed space assertion by duality.
\end{proof}

The lemma gives a spanning list in every dimension. For small $N$ additional partition vectors can lie in this span.

We will use full algebras also when passing to the matrix $u$. Let us give a short argument for the point about norms which arises here. For another proof by discrete duality see \cite{continuous}.

\begin{lem}\begin{samepage}\leavevmode\label{fullinclusion}%
Suppose $\mathcal D\subset\mathcal A$ is an inclusion of polynomial Hopf $*$-algebras of compact quantum groups of Kac type. Then the inclusion extends to an inclusion of their full $C^*$-algebras.
\end{samepage}\end{lem}
\begin{proof}
Keep the irreducible coefficient spaces of $\mathcal A$ belonging to $\mathcal D$ and send the others to zero. This gives a unital $*$-preserving projection $E$ onto $\mathcal D$, by the decomposition into simple coalgebras. It is a bimodule map. Indeed, tensoring an irreducible outside the list on either side by one in the list cannot produce a constituent in the list. Moving the latter tensor factor across an intertwiner by duality would put the original irreducible in the list.

We show that $E(f^*f)$ is a sum of squares in $\mathcal D$ for $f\in\mathcal A$. Take a finite dimensional unitary representation $v$ whose coefficients span a space containing $f$, using a direct sum if necessary. Its entrywise conjugate is unitary by the Kac assumption. Let $P$ be the orthogonal projection onto the sum of the constituents of $\bar v\otimes v$ belonging to the list. Thus
\[
 E(v_{ij}^*v_{ab})=\sum_{c,d} P_{ia,cd}\,v_{cj}^*v_{db}.
\]
On the index pairs form the self-adjoint matrix $Y$ with entries $Y_{ij,kl}=E(v_{ij}^*v_{kl})$. Using the module property and then row unitarity we have
\[
 \begin{aligned}
 (Y^2)_{ij,kl}
 &=E\Big(\sum_{a,b} E(v_{ij}^*v_{ab})v_{ab}^*v_{kl}\Big)\\
 &=\sum_{a,c}P_{ia,ca} E(v_{cj}^*v_{kl}).
 \end{aligned}
\]
In other words $Y^2=(T\otimes 1)Y$, where $T$ is the partial trace of $P$ on the second leg. The fixed vector $\sum_i\bar e_i\otimes e_i$ belongs to the range of $P$, so $T\geq 1/\dim v$ by taking the partial trace of its rank one projection. Taking adjoints shows that $Y$ commutes with $T\otimes 1$. Consequently
\[
 Y=Y^*(T^{-1}\otimes 1)Y .
\]
Testing on the scalar column of coefficients expressing $f$ in terms of the $v_{ij}$ proves the assertion.

For a state $\varphi$ on the full completion of $\mathcal D$, the functional $\varphi E$ is therefore positive on $\mathcal A$. Its GNS representation is bounded on each matrix coefficient by unitarity, hence extends to the full completion. All states extend, proving the inclusion.
\end{proof}

Let us now apply the construction to Definition~\ref{list}. We use $\mathbb Z_k$ for the group of scalar $k$-th roots, with $\mathbb Z_\infty=\mathbb T$. For the vertices use $\mathbb Z_m$, with $\mathbb Z_0=\mathbb Z$. Join distinct vertices $r,t$ when $t-r\in X$. This is independent of the representatives. At each vertex use the same group, specified below. In the last $5$ lines put
\[
 L^{(X)}=\begin{cases}
 L&0\in X,\\
 L^+&0\notin X.
 \end{cases}
\]
Thus allowing a crossing at distance zero has exactly the effect of making the vertex classical.

For $m>0$ extend the matrices with indices $0,\ldots,m-1$ to all integers by
\[
 x_{r+m}=x_r\quad\text{in rules }O,U,\qquad
 x_{r+m}=\bar x_r\quad\text{in rule }T .
\]
Shifting the indices by one gives an automorphism $\alpha$ preserving the coproduct. Indeed the graph is translation invariant, and in the twisted case passage to the conjugate matrix is an involutive quantum group automorphism at the vertex, by its defining relations. We have $\alpha^k=1$ for finite $k$, since then $m\mid k$ and even $2m\mid k$ in the twisted case. Form the full crossed product
\[
 P=A\rtimes_\alpha\widehat{\mathbb Z}_k,\qquad
 zx_rz^*=x_{r+1},\qquad \Delta(z)=z\otimes z .
\]
Here $z$ is the unitary of the generator of the discrete cyclic group $\widehat{\mathbb Z}_k$. It has infinite order for $k=\infty$ even when the action has finite order. The covariance relations are preserved by the indicated coproduct. The vertex matrices together with $z$ are biunitary representations generating $P$, so this is a compact quantum group of Kac type. Its polynomial algebra is the algebraic crossed product of the polynomial algebra of the graph by the shift. Indeed the latter is spanned by coefficients of tensor products of these representations and their conjugates, and distinct group degrees are independent by the regular covariant representation. Its full completion is $P$ by the universal property of the vertex algebras and covariance.

\begin{thm}\begin{samepage}\leavevmode\label{graphmodels}%
For each of the $12$ lines of Definition~\ref{list} the corresponding easy quantum group $G_N$ has
\[
 u=x_0z,\qquad C(G_N)=C^*\big((x_0)_{ij}z\mid 1\leq i,j\leq N\big)\subset P .
\]
The vertex group and the classical version are as follows, with $m,k,X$ as in that definition.
\[
\begin{array}{|c|c|c|c|}\hline
 \text{line}&\text{rule}&\text{vertex group}&G_{N,class}\\ \hline
 1&O&O_N&\mathbb Z_k O_N\\
 2&T&U_N&\mathbb Z_k O_N\\
 3&T&U_N^+&\mathbb Z_k O_N\\
 4&U&U_N&U_N\\
 5&O&O_N&\mathbb T O_N\\
 6&U&U_N&U_N\\
 7&U&U_N^+&U_N\\ \hline
 8&O&B_N^{(X)}&\mathbb Z_k B_N\\
 9&T&C_N^{(X)}&\mathbb Z_k B_N\\
 10&U&C_N^{(X)}&\mathbb Z_k C_N\\
 11&O&B_N^{(X)}&\mathbb T B_N\\
 12&U&C_N^{(X)}&\mathbb T C_N\\ \hline
\end{array}
\]
In the last $5$ lines we have $C(G_N)=P$.
\end{samepage}\end{thm}
\begin{proof}
Both $u=x_0z$ and $\bar u=z^{-1}\bar x_0$ are unitary representations. For a sign word $w=e_1\ldots e_n$ take $x_r^+=x_r$ and $x_r^-=\bar x_r$. Moving the shifts to the right gives
\[
 (u^{\otimes w})_{ij}
 =(x_{h_1}^{e_1})_{i_1j_1}\ldots(x_{h_n}^{e_n})_{i_nj_n}z^{\sigma(w)}.
\]
Indeed the vertex for a positive step is read before taking the step, and for a negative step it is read afterwards. In both cases this gives the lower height. Applying the vertex counits and keeping $z$ shows that the fixed space vanishes unless $k\mid\sigma(w)$. In the remaining case we compute the fixed space in $A$, which embeds in $P$ by the regular covariant representation.

By Lemma~\ref{graphfixed} the two ends of a pair must visit the same vertex. Rule $O$ imposes no sign condition, and rule $U$ requires opposite signs. In rule $T$ the sign actually used at height $r+jm$, with $0\leq r<m$, is $(-1)^j e$. Thus the condition of opposite signs at the vertex gives precisely the two congruences of Definition~\ref{table}. The singleton and crossing rules are those of Definition~\ref{list}, by construction. The fixed spaces therefore give the required easy category. Tannaka duality identifies the polynomial algebra, and Lemma~\ref{fullinclusion} gives the assertion about the full norm. In the presence of singletons the row sums of $u$ recover $z$, hence also $x_0$ and all its translates.

Finally, at a classical point $g$ we may group the tensor factors of each defining row by blocks. The fixed vector equation for a tensor product of nonzero vectors implies preservation of the individual lines. An opposite-sign pair imposes nothing. An equal-sign pair requires $gg^t$ scalar, equivalently $g\in\mathbb T O_N$. A singleton requires $g\eta\in\mathbb C\eta$. When both requirements occur the real orthogonal factor sends $\eta$ to $\pm\eta$, so by changing its overall sign we may take it in $B_N$. We obtain $g=t y$ with $y$ in the indicated unextended group, fixing every block vector. The remaining equation is $t^{\sigma(w)}=1$ for all rows, which gives exactly $t\in\mathbb Z_k$ by attainment of the parameters. This proves the last column.
\end{proof}

For instance at $k=2$ in lines $1,2,3$ we have $m=1$. In line $1$ the pairings are arbitrary and in line $3$ they are noncrossing, all signs being allowed in both cases. We thus recover $O_N$ and $O_N^+$ by the single vertex calculation above. Line $2$ gives $O_N^*$. Indeed on the second line $u$ is orthogonal and for any three entries we have
\[
 u_a u_b u_c=x_a x_b^*x_c z=x_c x_b^*x_a z=u_c u_b u_a ,
\]
where $x_a,x_b,x_c$ are the corresponding entries of $x_0$. Conversely this relation allows any consecutive triple to exchange its outside positions. These exchanges generate the permutations preserving parity, so they give all pairings between odd and even positions by starting with adjacent pairs. These are precisely the pairings of line $2$ at $k=2$, since the sign read at the twisted vertex alternates. This recovers the half-liberated group of \cite{bs,bvh}.

We turn to the monomial list. We use $H_N^s=\mathbb Z_s^N\rtimes S_N$, with $H_N^1=S_N$, $H_N^2=H_N$ and $H_N^\infty=K_N$. The free analogues at $s=2$ and at general $s$ were studied in \cite{freeb,bbc}. At infinity the free reflection group $K_N^+$ has normal partial isometries as coordinates. Dropping normality gives our upper bound $K_N^{++}$, which also occurs in the study of quantum isometries \cite{iso}.

For a biunitary of partial isometries use the notation
\[
 p_{ij}=u_{ij}u_{ij}^*,\qquad q_{ij}=u_{ij}^*u_{ij},\qquad v_i=\sum_j u_{ij}.
\]
A magic matrix is a square matrix of projections with each row and column summing to one. In such a sum the projections are mutually orthogonal, as follows by compressing the sum with each one of them.

\begin{prop}\begin{samepage}\leavevmode\label{pq}%
Both $p,q$ are magic, the $v_i$ are unitaries and
\[
 u_{ij}=p_{ij}v_i=v_i q_{ij},\qquad q_{ij}=v_i^*p_{ij}v_i .
\]
Conversely take a magic $p$ and unitaries $v_i$. If $q$ given by this formula is magic, the formula for $u$ gives a biunitary of partial isometries.
\end{samepage}\end{prop}
\begin{proof}
The $4$ sums of projections are the diagonal equations of biunitarity. Thus for different entries $x,y$ in one row or column we have $xy^*=x^*y=0$. Expanding both products of a row sum with its adjoint gives one. Multiplying the sum by the corresponding projections gives the formulas. Conversely the $2$ supports have the required sums, and their orthogonality makes all the off-diagonal equations hold.
\end{proof}

For $g\in F$ let $v_g$ denote its evaluation under any assignment $a\to v_{i_a}$. The assignments can have repetitions. We now have a presentation requiring no further passage through partitions.

\begin{thm}\begin{samepage}\leavevmode\label{qmon}%
For the second list of Theorem~\ref{classificationthm}, form $E$ from $H,M,J$. Inside $K_N^{++}$ impose
\[
 \begin{array}{|c|l|}\hline
 g\in M& v_g=1\\
 g\in H_a&[p_{i_a j},v_g]=0\\
 g\in E_{ab}&[p_{i_a j},v_g p_{i_b l} v_g^*]=0\\ \hline
 \end{array}
\]
for all assignments and columns. This gives exactly the associated easy quantum group $G_N$, in every dimension.
\end{samepage}\end{thm}
\begin{proof}
For the family of the category, substitute $u_{ij},u_{ij}^*$ for the $2$ formal letters in Section~\ref{parameters}. Every substitution holds by the intertwining equations. Proposition~\ref{master} gives precisely the displayed relations on generators, and the closure argument of Theorem~\ref{exact} gives them on all of $M,H,E$.

Conversely, take a biunitary of partial isometries satisfying the displayed relations. By Proposition~\ref{pq} the identities of Lemma~\ref{formal} hold. For each row of the category the converse calculation in Proposition~\ref{master} uses only those identities and the $3$ tests. Thus all coefficients of $u^{\otimes\epsilon}\xi_\pi$ at outputs constant on blocks are one. There are $N^{|\pi|}$ such outputs, where $|\pi|$ is the number of blocks. They already account for the entire squared norm $\xi_\pi^*\xi_\pi=N^{|\pi|}$. By unitarity the sum of $y^*y$ for the remaining coefficients is zero, so each is zero. This proves the required fixed vector equations.
\end{proof}

Let us check directly that the $3$ parameters can be recovered by asking which equations in this table hold in every dimension. This gives small witnesses for failure of membership, even for partitions having many legs. We use the group model of \cite{full,push}.

\begin{prop}\begin{samepage}\leavevmode\label{separate}%
Each of the $3$ equations in Theorem~\ref{qmon} holds universally exactly for the indicated words. A failed equation on $b$ distinct letters, counting the ends, can be detected in dimension $2b$.
\end{samepage}\end{prop}
\begin{proof}
Write $\Gamma=F/M$ and use a bar for images in $\Gamma$. For the set $I_0$ of the $b$ letters form the graph with vertices
\[
 (a,g\bar H_a),\qquad a\in I_0,\quad g\in\Gamma .
\]
Join different vertices $(a,g\bar H_a),(b',h\bar H_{b'})$ when $g^{-1}h\in\bar E_{ab'}$. This is independent of representatives by the double coset rule. Take one involution $s_x$ per vertex with commutation along the edges as sole further relations, giving a group $\Lambda$. Translation gives an action of $\Gamma$ on $\Lambda$. In the full group algebra of $\Lambda\rtimes\Gamma$ put
\[
 Q_x=(1+s_x)/2,\qquad \lambda_g Q_x\lambda_g^*=Q_{gx}
\]
with $\lambda_g$ the canonical unitaries of $\Gamma$. Distinct vertices give different projections, by mapping the involutions independently to signs in $\Lambda$. Two different nonadjacent vertices give noncommuting projections, by sending the other involutions to one in $\Lambda$ and using $\mathbb Z_2*\mathbb Z_2$. These distinctions persist in the semidirect product, by its regular representation.

For each $a\in I_0$ take $2$ rows with common row sum $\lambda_{\bar a}$. Use diagonal blocks for $p$ of the form
\[
 \begin{pmatrix} Q_x&1-Q_x\\ 1-Q_x&Q_x\end{pmatrix},\qquad x=(a,\bar H_a),
\]
with zeros elsewhere. Then $q$ has the same form at $\bar a^{-1}x$. Proposition~\ref{pq} applies. An arbitrary assignment amounts to a relabeling by types in $I_0$. Thus the equations hold by construction, also for the complementary projections.

Conversely take the first index of each type for the proposed failed test. A word outside $M$ gives a nonidentity group element, a word outside $H_a$ moves the base vertex of type $a$, and a failed comparison gives different nonadjacent vertices, since $H_a\subset E_{aa}$. This proves all assertions.
\end{proof}

In particular a partition on $b$ blocks outside a monomial category fails to give a fixed vector already at $N=2b$. Indeed the forward calculation of Proposition~\ref{master} applies to a single fixed vector and its rotations, irrespective of how many legs it has.

Here is an example where we can see the distinction between the $2$ supports and the role of dimension at the same time. Write
\[
 A=a^+a^-,\quad B=b^+b^-,\qquad C=a^-a^+,\quad D=b^-b^+ .
\]
In each of the next $2$ rows the same letter always denotes the same block.

\begin{prop}\begin{samepage}\leavevmode\label{supports}%
Inside $K_N^{++}$ the rows $ABAB$ and $CDCD$ require respectively that the entries of $p$ commute and that the entries of $q$ commute. The first requirement does not imply the second. The smallest dimension distinguishing them is $4$.
\end{samepage}\end{prop}
\begin{proof}
Both rows have trivial full reading and gaps. The difference from $a$ to $b$ is $1$ in the first and $ab^{-1}$ in the second. The corresponding commutations are therefore
\[
 [p_{ij},p_{kl}]=0,\qquad
 [p_{ij},v_i v_k^* p_{kl}v_k v_i^*]=0 .
\]
Conjugating the second by $v_i^*$ gives $[q_{ij},q_{kl}]=0$. This computation works in each dimension by the proof of Theorem~\ref{qmon}. With $ABAB$ alone we have $M=H_a=1$ and $E_{ab}=\{1\}$ for all letters. Thus $ab^{-1}$ fails at distinct letters, and Proposition~\ref{separate} gives a witness in dimension $4$.

For completeness every magic matrix $t$ of size at most $3$ has commuting entries. Enlarge it to size $3$ by identity blocks. By symmetry take $P=t_{11}$ and $Q=t_{22}$. Then $PQt_{12}=0$ and
\[
 PQt_{13}=P(1-t_{12}-t_{32})t_{13}
 =-P(1-t_{31}-t_{33})t_{13}=0 .
\]
Thus $PQ=PQP$ is self-adjoint. This proves minimality.
\end{proof}

We pass from the $2$ supports to the row sums. On setting the off-diagonal entries of $u$ equal to zero we have $p=q=1$ as matrices. Thus the group dual obtained in this way depends only on the full readings.

\begin{prop}\begin{samepage}\leavevmode\label{diagonal}%
Let $F_N$ be the subgroup on the first $N$ letters. The marked diagonal group is $\Gamma_N=F_N/(F_N\cap M)$ and the row sums generate a copy of $C^*(\Gamma_N)$. For $N\geq2$ the classical version is
\[
 G_{N,class}=\mathbb Z_k H_N^s,\qquad
 k\mathbb Z=c(M),\quad s\mathbb Z=\langle c_a(g)\mid g\in M,\ a\in I\rangle ,
\]
where $c$ is the charge and $c_a$ the exponent sum at $a$.
\end{samepage}\end{prop}
\begin{proof}
On the diagonal both support tests disappear and the full words present the indicated group. Indeed all evaluations in $N$ letters stay in $M$ by relabeling, and the words in $F_N\cap M$ occur by the identity assignment. The relations on the $v_i$ give a map from $C^*(\Gamma_N)$ into $C(G_N)$ split by this diagonal quotient.

At a classical point the matrix is monomial. Removing its permutation leaves $diag(t_1,\ldots,t_N)$ and each equation becomes $\prod_a t_{i_a}^{c_a(g)}=1$. Identifying all letters gives $t_i^k=1$ when $k$ is finite. Changing the index at a single letter gives $(t_i/t_j)^s=1$ when $s$ is finite. Conversely factor out $t_1$ and use these equations on the remaining ratios. This proves the formula with the stated conventions at infinity.
\end{proof}

We finish by spelling out the large block entries of the free list. In the following table the lines refer to Theorem~\ref{nclist}. An infinite exponent or a period zero means that the corresponding equation is omitted.

\begin{cor}\begin{samepage}\leavevmode\label{qfree}%
Inside $K_N^{++}$ the noncrossing monomial families have the following presentations.
\[
\begin{array}{|c|l|}\hline
 \text{case}&\text{additional relations}\\ \hline
 2&\text{none}\\
 3&p_{ij}=q_{ij},\qquad v_i^s=v_j^s,\qquad v_i^k=1\\
 4&v_i=z\ \text{for all }i,\qquad z^k=1,\qquad [z^m,p_{ij}]=0\\ \hline
\end{array}
\]
In the last line $z$ denotes the common row sum.
\end{samepage}\end{cor}
\begin{proof}
All comparisons are automatic. In case $2$ the full and gap readings are trivial. In case $3$ put the common powers and the order relations on the diagonal generators. Every full reading then vanishes by successive removal of interval blocks, since a common power is central in the group of the generators. Conversely the positive $k$-block and the disjoint blocks of charges $s,-s$ give these relations whenever finite. Each open gap is a product of whole nested blocks and reads as a power of its end letter modulo $M$. The block $++--$ gives $a\in H_a$, so the only further condition is commutation of $v_i$ with $p_{ij}$, equivalent to $p=q$. In case $4$ we have exactly the full and gap conditions on the charge from the proof of Theorem~\ref{nclist}.
\end{proof}

At $s=k$ in case $3$ we obtain the usual quantum reflection groups. At $m=1$ in case $4$ the scalar commutes with the magic matrix, giving $\mathbb Z_k S_N^+$. At $m=0$ we have $k=\infty$ and a free unitary multiplying a magic matrix. In this way the same difference between a cycle and the integer line which appeared for pairs and singletons appears again for arbitrary blocks.

\phantomsection
\end{document}